\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\usepackage{pict2e}
\DeclareSourcemap{\maps[datatype=bibtex]{\map{\step[fieldsource=entrykey,notmatch=\regexp{\A(?:jb|js)\Z},final]\step[fieldsource=doi,final]\step[fieldset=url,null]}}}
\DeclareFieldFormat{url}{\href{#1}{\mkbibacro{URL}}}

\newcommand{\rev}{d3895f0c1e888ddc8e951b3c6321c386fb3443b0f69909535a36d0825ca2e68b}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}[1]{\mathbf 1[#1]}
\newcommand{\symd}{\mathbin{\triangle}}
\newcommand{\cl}[1]{\overline{#1}}

\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Perm}{Perm}
\DeclareMathOperator{\Free}{Free}
\DeclareMathOperator{\pr}{pr}

\DeclareMathOperator{\Frac}{Frac}

\newcommand{\Lp}{L^{+}}
\newcommand{\Lcl}{L}
\newcommand{\clT}{\mathcal T}
\newcommand{\clB}{\mathcal B}
\newcommand{\clC}{\mathcal C}
\newcommand{\clQ}{\mathcal Q}
\newcommand{\Mat}[3]{M_{#1,#2}(#3)}
\newcommand{\ltwo}[1]{\ell^2(#1)}
\newcommand{\conv}[1]{T_{#1}}
\newcommand{\proj}[1]{P_{#1}}
\newcommand{\vnr}[1]{r_{#1}}
\newcommand{\tauk}[1]{\tau_{#1}}
\newcommand{\dimG}[1]{d_{#1}}
\newcommand{\cdim}[1]{c_{#1}}
\newcommand{\cproj}{c}
\newcommand{\zG}[1]{z_{#1}}
\newcommand{\vecof}[1]{\mathrm{v}(#1)}
\newcommand{\Lam}[2]{\Lambda_{#1}(#2)}
\newcommand{\De}[2]{D_{#1}(#2)}
\newcommand{\CV}[2]{\mathrm{CV}_{#1}(#2)}
\newcommand{\Reg}{\mathrm{Reg}^{*}}
\newcommand{\tw}[2]{#1^{#2}}
\newcommand{\Lk}[1]{\mathfrak L_{#1}}
\newcommand{\Pk}[1]{\mathfrak P_{#1}}
\newcommand{\len}[2]{\ell_{#1}(#2)}
\newcommand{\dist}{\delta}
\newcommand{\Sel}[2]{P_{#1}#2}
\newcommand{\induce}[2]{#1^{#2}}
\newcommand{\dbl}{\Delta}
\newcommand{\Pre}[1]{P_{#1}}

\newcommand{\Hig}{\mathrm{Hig}}
\newcommand{\Stab}[2]{#1_{#2}}
\newcommand{\Vx}[1]{V(#1)}

\title{Maximal von Neumann ranks, Atiyah conjectures and approximation for graphs of groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Maximal von Neumann ranks for graphs of groups}

\hypersetup{
  pdftitle={Maximal von Neumann ranks, Atiyah conjectures and approximation for graphs of groups},
  pdfauthor={Yifeng Li},
  pdfsubject={Let L+ be the least isomorphism-closed class of groups containing the virtually locally indicable groups and closed under subgroups, directed unions, extensions with amenable quotient and actions without inversions on trees with vertex stabilisers in the class. We prove that the von Neumann rank on k[G] is maximal among Sylvester matrix ranks for every G in L+ and every subfield k of C. For a homomorphism q: F -> G with G in L+ we deduce that the von Neumann rank of the image under q of every matrix over C[F] is the limit of its ranks under homomorphisms p\_i of F with p\_i(x) = 1 iff q(x) = 1 eventually for every x, under commuting actions satisfying a condition on stabilisers, and under tracial representations satisfying a trace condition and a rank condition on relators. For a group G of the class T generated from the finite groups by isomorphisms, directed unions and tree actions, with finite least common multiple d of its finite subgroup orders, the von Neumann ranks over k[G] generate (1/d)Z for every k; the centre-valued Atiyah conjecture over k holds if k is closed under complex conjugation, if every nonidentity conjugacy class of G is infinite, or if every finite subgroup of G has exponent dividing two; and in a ring of affiliated fractions of C[G] carrying a rank that extends the von Neumann rank, the star-regular closure of k[G] is semisimple for every conjugation-stable k. If a normal subgroup K of G has integral von Neumann ranks over C[K] and G/K lies in the class Q generated from the trivial group by subgroups, directed unions, extensions with locally indicable quotient and tree actions, then the von Neumann ranks over C[G] are integral and the von Neumann rank on k[G] is maximal relative to K for every k. Twisting by pi: G -> GL\_b(C) multiplies von Neumann ranks and degreewise L2-Betti numbers by b in several cases, among them G in L+ and pi unitarisable on every vertex stabiliser of a tree action of G. These results are formalised in Lean 4.},
  pdfkeywords={von Neumann rank, Sylvester matrix rank, strong Atiyah conjecture, centre-valued Atiyah conjecture, Lück approximation, groups acting on trees, twisted L2-Betti numbers, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $\Lp$ be the least isomorphism-closed class of groups containing the virtually locally
indicable groups and closed under subgroups, directed unions, extensions with amenable quotient and
actions without inversions on trees with vertex stabilisers in the class. We prove that the von
Neumann rank on $k[G]$ is maximal among Sylvester matrix ranks for every $G\in\Lp$ and every
subfield $k\subseteq\C$. For a homomorphism $q\colon F\to G$ with $G\in\Lp$ we deduce that the von
Neumann rank of the image under $q$ of every matrix over $\C[F]$ is the limit of its ranks under
homomorphisms $p_i$ of $F$ with $p_i(x)=1\iff q(x)=1$ eventually for every $x$, under commuting
actions satisfying a condition on stabilisers, and under tracial representations satisfying a
trace condition and a rank condition on relators. For a group $G$ of the class $\clT$ generated
from the finite groups by isomorphisms, directed unions and tree actions, with finite least common
multiple $d$ of its finite subgroup orders, the von Neumann ranks over $k[G]$ generate $d^{-1}\Z$
for every $k$; the centre-valued Atiyah conjecture over $k$ holds if $k$ is closed under complex
conjugation, if every nonidentity conjugacy class of $G$ is infinite, or if every finite subgroup
of $G$ has exponent dividing two; and in a ring of affiliated fractions of $\C[G]$ carrying a rank
that extends the von Neumann rank, the star-regular closure of $k[G]$ is semisimple for every
conjugation-stable $k$. If a normal subgroup $K$ of $G$ has integral von Neumann ranks over
$\C[K]$ and $G/K$ lies in the class $\clQ$ generated from the trivial group by subgroups, directed
unions, extensions with locally indicable quotient and tree actions, then the von Neumann ranks
over $\C[G]$ are integral and the von Neumann rank on $k[G]$ is maximal relative to $K$ for every
$k$. Twisting by $\pi\colon G\to\GL_b(\C)$
multiplies von Neumann ranks and degreewise $L^2$-Betti numbers by $b$ in several cases, among them
$G\in\Lp$ and $\pi$ unitarisable on every vertex stabiliser of a tree action of $G$. These results
are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


Let $G$ be a group, $k\subseteq\C$ a subfield and $\tauk k$ the von Neumann rank on $k[G]$
(\cref{def:vn-rank}). We study the additive group of von Neumann ranks, the centre-valued dimensions
of kernels, maximality of the von Neumann rank in the pointwise order on Sylvester ranks, and
convergence of ranks under three types of approximation, for the classes of \cref{def:classes},
which are built by tree actions from the virtually locally indicable (VLI) groups and from the
finite groups. Locally indicable (LI) and VLI groups, amenability and tree actions are as in
\cref{def:groups}.

\begin{definition}\label{def:classes}
Each class of \cref{tab:classes} is the set of groups belonging to every predicate $P$ on groups
that contains the initial groups of its row and is closed under isomorphisms, under directed unions
(a group is in $P$ if it is the union of a set of subgroups in $P$ directed by inclusion), under
tree actions (a group is in $P$ if it has a tree action with all vertex stabilisers in $P$), under
subgroups if the row says so, and under extensions as the row says ($G\in P$ whenever $K\lhd G$,
$K\in P$ and $G/K$ is amenable or LI).
\end{definition}

\begin{table}[ht]
\centering
\caption{The six least classes.}\label{tab:classes}
\begin{tabular}{llll}
\toprule
Class & Initial groups & Subgroup closure imposed & Extensions with quotient\\
\midrule
$\clT$ & finite & no & none\\
$\Lcl$ & VLI & yes & none\\
$\Lp$ & VLI & yes & amenable\\
$\clB$ & trivial & yes & amenable\\
$\clC$ & torsion-free VLI with $\De1{\cdot}$ & yes & LI\\
$\clQ$ & trivial & yes & LI\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:T-subgroups}
Every subgroup of a group in $\clT$ lies in $\clT$.
\end{lemma}

\begin{proof}
The groups all of whose subgroups lie in $\clT$ form a predicate as in \cref{def:classes} for the row $\clT$, since a
subgroup $L$ of the directed union of subgroups $S_j$ is the directed union of the $L\cap S_j$, and $L$ acts on a tree
of $G$ with stabilisers $L\cap\Stab Gx$.
\end{proof}

\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
Let $G\in\Lp$ and let $k\subseteq\C$ be a subfield. Then $\tauk k$ is maximal on $k[G]$: every
Sylvester matrix rank $s$ on $k[G]$ with $\tauk k(A)\le s(A)$ for all $m,n$ and
$A\in\Mat mn{k[G]}$ satisfies $s(A)=\tauk k(A)$ for all $m,n$ and $A$.
\end{theorem}
\endgroup

The quantifier in \cref{thm:A} tests only ranks that dominate $\tauk k$ on every matrix, so
\cref{thm:A} does not make $\tauk k$ the greatest Sylvester rank. \Cref{thm:A} holds over every
subfield and needs no hypothesis on rank denominators. For an LI group $G$ and a subfield
$K\subseteq\C$, Jaikin-Zapirain and López-Álvarez showed that the division closure of $K[G]$ in the
$*$-regular closure $\mathcal R_{\C[G]}$ of $\C[G]$ in the ring of affiliated operators is a
Hughes-free epic division ring \cite[Corollary~6.3, p.~31]{jl}, and that the rank function of a
Hughes-free epic division ring of a crossed product $E*G$ is maximal among the integer-valued
Sylvester matrix rank functions \cite[Theorem~8.1, p.~43]{jl}; maximality of the Hughes-free rank
among all Sylvester matrix ranks for LI groups is claimed by Yin \cite[lines~16--35]{yin0814v1}.
Yin's claim C2497 states relative maximality over $\C$ for quotients in an iterated graph class of
finite and LI groups when the rank denominators of the group are bounded, with a tree variant
without a common bound \cite[(1), lines~14--35]{yin2497v1}.

\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
Let $G\in\clT$ and suppose the orders of the finite subgroups of $G$ have a least common multiple $d$.
\begin{enumerate}[label=(\arabic*)]
\item For every subfield $k\subseteq\C$, $d\,\tauk k(A)\in\Z$ for all $m,n$ and
$A\in\Mat mn{k[G]}$, and $\Lam kG=d^{-1}\Z$. Moreover $\CV kG$ holds if $k$ is
conjugation-stable, or if $\{hgh^{-1}:h\in G\}$ is infinite for every $g\ne1$, or if
$g^{-1}=g$ for every element $g$ of every finite subgroup of $G$.
\item There are a ring $U$ with involution in the universe of $G$, a ring homomorphism $\phi\colon\C[G]\to U$ and a
Sylvester matrix rank $\rho$ on $U$ such that $\phi$ is an affiliated model in the sense of
\cref{def:affiliated}, $\phi$ is injective, $\rho(\phi A)=\vnr G(A)$ for all matrices $A$ over
$\C[G]$, and for every conjugation-stable subfield $k$, with $S=\Reg(\phi(k[G]))$, every left
ideal $I$ of $S$ has a left ideal $J$ with $I\cap J=0$ and $I+J=S$, and $d\,\rho(A)\in\Z$ for
every matrix $A$ over $U$ with all entries in $S$.
\end{enumerate}
\end{theorem}
\endgroup

Sánchez-Peralta defines $\clT$ through graphs of groups \cite[Definition~1.5, p.~3]{sp}, proves the
conjecture below for countable groups that are VLI at every graph step \cite[Theorem~1.6,
pp.~3--4]{sp}, and asks that every group of $\clT$ with
finite least common multiple satisfy ``the strong, algebraic and center-valued Atiyah conjecture over
any subfield $K\subseteq\C$ closed under complex conjugation'' and that its regular closure be the
universal localisation of $K[G]$ at the matrices invertible over the ring $\mathcal U(G)$ of
affiliated operators \cite[Conjecture~7.2, p.~29]{sp}. \Cref{thm:B} gives the strong and
centre-valued parts in the formulation through tree actions, also for groups with nontrivial finite
normal subgroups, which are excluded where Knebusch, Linnell and Schick derive the centre-valued
conjecture from the strong one \cite[after Definition~1.9, pp.~662--663]{kl}. Meumertzheim (born
Henneke) proved the algebraic and centre-valued conjectures equivalent for finite least common
multiple and conjugation-stable $K$ \cite[Theorem~3.1.4, pp.~48--49]{he}, and, under the same
hypotheses, Knebusch, Linnell and Schick proved the centre-valued conjecture equivalent to the
division closure $\mathcal D(K[G])$ of $K[G]$ in $\mathcal U(G)$ being Atiyah-expected Artinian in
the sense of their Definition~3.6 \cite[Definition~3.6 and Theorem~3.7, p.~670]{kl}. Yin's claim
C1445 states, over $\C$ and for extensions with quotient in a class containing $\clT$, that the rank
group is the sum of those of the preimages of finite subgroups \cite[(1) and statement~1,
lines~18--57]{yin1445v1}, and his claim C399, version~4, states that the $*$-regular closure of any
unital $*$-subring $S$ of $\mathcal U(J)$, for a group $J$, has the same group of projection traces as the nullities
over $S$, and that the $*$-regular closure of $\C[J]$ is semisimple Artinian when the rank group of
$J$ is $d^{-1}\Z$ for an integer $d$ \cite[lines~129--162]{yin0399v4}. Mghirbi and Douglas proved
additivity of the rank groups for graphs of groups whose edge groups have finite index in the
incident vertex groups and whose vertex rank groups are discrete, over conjugation-stable $K$
\cite[Theorem~A]{md}, and showed for every group that ranks over the $*$-regular closure lie in the
rank group, the closure being semisimple Artinian when this group is discrete
\cite[Lemma~3.1]{md}. Wu and Peng compute the rank group over $\Q$ as the sum of the vertex
rank groups for commensurated co-amenable edge images when the vertex rank groups are discrete
\cite[Theorem~A, p.~1]{wg}, and, over $\C$, for countable graphs of virtually polycyclic groups with
arbitrary injective edge maps \cite[(12), p.~11]{wv}.

For a homomorphism $q\colon F\to G$ and a filter $l$, test~(X) asks of commuting actions that for
each finite $S\subseteq F$ the stabilisers of a proportion of the orbit representatives tending
to one along $l$ meet $S$ exactly in $S\cap\ker q$, and test~(Y) asks of tracial
representations that the coefficients $\ip{\xi_i}{\pi_i(g)\xi_i}$ tend to $1$ for $g\in\ker q$ and
to $0$ otherwise and that the ranks of $\pi_i(g)-1$ tend to $0$ for $g\in\ker q$
(\cref{def:commuting,def:tracial}).

\begingroup\lettered{C}
\begin{theorem}\label{thm:C}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item Let $G\in\Lp$ and let $f\colon H\to G$ be a homomorphism with LI kernel from a group $H$ in the
universe of $G$. Then $\vnr H$ is
maximal on $\C[H]$, every $\pi\colon H\to\GL_d(\C)$ satisfies both identities \eqref{eq:T}, and for
every group $F$, set $I$, family of groups $(Q_i)_{i\in I}$, homomorphisms $q\colon F\to H$ and
$p_i\colon F\to Q_i$ and filter $l$ on $I$ such that for every $x\in F$, eventually along $l$,
$p_i(x)=1\iff q(x)=1$, the $p_i$ converge in rank to $q$ along $l$. The universes of $F$, $I$ and
the family $(Q_i)$ may be chosen independently.
\item Let $F$ and $G$ be groups, $I$ a set, $q\colon F\to G$ a homomorphism, $l$ a
filter on $I$ and $(X_i)_{i\in I}$ commuting actions of $F$ satisfying test~(X) for $q$ along $l$,
where $F$, $I$ and the data of the $X_i$ lie in universes of their own and $G$ in a further one.
If $G\in\Lp$, then $(X_i)$ converges to $q$ along $l$. For every group $H\in\clB$ in the universe
of $G$ and every homomorphism $f\colon G\to H$, with $F_0=q^{-1}(\ker f)$ and $\iota\colon F_0\to F$
the inclusion, $(X_i)$ converges to $q$ along $l$ if and only if the restrictions of the $X_i$
along $\iota$ converge to $q\iota$ along $l$.
\item The assertions of (2) hold for tracial representations $(Y_i)_{i\in I}$ of $F$ satisfying
test~(Y) in place of commuting actions satisfying test~(X).
\end{enumerate}
\end{theorem}
\endgroup

\noindent If $l$ is the improper filter, the hypotheses on $l$ and the convergence conclusions of
\cref{thm:C} hold trivially.

Jaikin-Zapirain and López-Álvarez asked for convergence along marked groups with finitely generated
limit \cite[Conjecture~2, p.~3]{jl} and proved it for VLI limits \cite[Theorem~1.5, p.~4]{jl}.
Jaikin-Zapirain stated the corresponding conjectures for sequences of marked quotients and of
$(H_k,F)$-sets over a finitely generated free group $F$ \cite[Conjectures~2.5 and~2.6,
pp.~8--10]{js}, proved the second when every $H_k$ is sofic \cite[Theorem~10.1, p.~32]{js}, and
treated sofic approximations over every subfield \cite[Theorem~1.3 and Corollary~1.4, p.~5]{jb}.
Yin's claims state transfer from the point stabilisers of an amenable action, for finite markings
and sequences, over $\Q$ or $\C$ \cite[lines~16--52]{yin0811v1}, and tracial approximation for LI
groups \cite[lines~14--24]{yin0815v1}. \Cref{thm:C}(1) answers the marked questions when the limit
maps to a group of $\Lp$ with LI kernel, and (2) answers \cite[Conjecture~2.6]{js} for limits in
$\Lp$, with arbitrary acting groups. The equivalences in (2) and (3) are obtained from relative
maximality over $\C$ for quotients in $\clB$ by a limit-rank argument. Yin's claim C2497 states
tracial approximation through its iterated graph quotients under its denominator hypotheses
\cite[(2), lines~37--51]{yin2497v1}, and his claim C2578 states relative maximality over $\C$
without rank denominators for quotients in a class containing $\clB$ that is not shown to contain
the LI groups \cite[(1), lines~18--51]{yin2578v1}; it states no transfer of approximation.

\begingroup\lettered{D}
\begin{theorem}\label{thm:D}
Let $G$ be a group, $d\in\N$ and $\pi\colon G\to\GL_d(\C)$ a homomorphism. Then $\pi$ satisfies
both identities \eqref{eq:T} if one of the following holds.
\begin{enumerate}[label=(\alph*)]
\item $G$ has a tree action such that $\pi$ is unitarisable on every vertex stabiliser.
\item $G$ has a co-amenable subgroup $H$ such that $\pi$ is unitarisable on $H$ or the restriction
of $\pi$ to $H$ satisfies the matrix identity.
\item $G$ has a normal subgroup $K$ such that the restriction of $\pi$ to $K$ satisfies the matrix
identity, and either $G/K\in\clB$, or $\De1K$ and $G/K\in\clQ$.
\item $\pi(G)$ is amenable, or $\pi(G)\in\clB$, the class formed in the smallest universe, or
$G\in\Lp$.
\end{enumerate}
\end{theorem}
\endgroup

\noindent For $d=0$ both identities \eqref{eq:T} hold for every $\pi$.

Lück asked when twisting by a finite-dimensional representation multiplies the $L^2$-Betti numbers of
a based finite free complex by its dimension \cite[Question~0.1, p.~1]{lu}, and proved this for
unitary representations \cite[Theorem~4.1, p.~12]{lu} and amenable $G$ with $\C[G]$ a domain
\cite[Lemma~5.2, p.~14]{lu}. Kielak and Sun showed that for LI groups the twist by a
representation $\sigma\colon G\to\GL_n(\C)$ extends to a ring homomorphism from the Linnell skew
field to $n\times n$ matrices over it \cite[Theorem~4.3, p.~26]{ks} and proved the Betti identity
for $\Z[G]$-chain complexes \cite[Theorem~4.4, p.~27]{ks}. Boschheidgen and Jaikin-Zapirain
conjectured the matrix identity for all groups \cite[Conjecture~2, p.~1]{bj} and proved it for
sofic groups \cite[Theorem~1.1, p.~2]{bj}. Yin's claims state transfer across a graph under
agreement of filtrations at incidences \cite[(3), lines~16--71]{yin0933v1}, and equivalence of the
twisted identity on $G$ and on a normal subgroup with quotient in a class containing $\clB$, hence
the identity when the representation factors through such a quotient or is unitarisable on the
subgroup by an affiliated unit \cite[(3), lines~54--76]{yin0934v1}. The Betti identity is Lück's
degreewise identity for the two matrices adjacent to one degree, so \cref{thm:D}, \cref{thm:C}(1)
and \cref{thm:E}(3) give sufficient conditions for his question and for the conjecture of
\cite{bj}, among them the vertex criterion (a) with separate unitarising matrices, an integral
kernel of $\pi$ with image in $\clQ$ (\cref{thm:D}(c) with $K=\ker\pi$), and all of $\Lp$. \Cref{thm:D} assumes no soficity of $G$.

\begingroup\lettered{E}
\begin{theorem}\label{thm:E}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item Every group $G$ with $\De1G$ is torsion-free and satisfies $\CV kG$ for every subfield
$k\subseteq\C$.
\item If $G$ has a tree action with all vertex stabilisers LI, then $\De1G$.
\item If $G\in\clC$, then $\De1G$, $\vnr G$ is maximal on $\C[G]$, and every
$\pi\colon G\to\GL_d(\C)$ satisfies both identities \eqref{eq:T}.
\item If $K$ is a normal subgroup of $G$ with $\De1K$ and $G/K\in\clQ$, then $\De1G$, and
$\tauk k$ is relatively maximal over $K$ for every subfield $k\subseteq\C$.
\item If $K$ is a normal subgroup of $G$ with $K\in\clQ$ and $G/K\in\clQ$, then $G\in\clQ$.
\item If $n\in\N$ and $T_0,\dots,T_{n-1}$ are tree actions of $G$ such that
$\bigcap_{i<n}\Stab G{x_i}$ is LI for every tuple $(x_i)$ with $x_i\in\Vx{T_i}$, then $G\in\clQ$.
\end{enumerate}
\end{theorem}
\endgroup

Linear and projective groups in positive characteristic and the Higman group are treated in
\cref{cor:projective,cor:higman}. Jaikin-Zapirain and López-Álvarez proved the strong Atiyah
conjecture for LI groups \cite[Theorem~1.1, p.~2]{jl} and for extensions of a torsion-free group
satisfying it by an LI group \cite[Proposition~6.5, p.~31]{jl}. Yin's claims state integral complex
ranks on a class containing $\clC$, for extensions of a kernel with integral complex ranks by a
torsion-free quotient in a class containing $\clQ$, and for actions on finitely many trees with LI
stabilisers of vertex tuples \cite[conclusions~1--4, lines~49--72]{yin0399v2},
\cite[conclusion~1, lines~79--81]{yin0399v3}, \cite[statement~1, lines~18--57]{yin1445v1}, and
Peng and Wu prove integral complex ranks for graphs of LI groups and for the Higman group
\cite[Theorem~1.1, p.~1, and Corollary~1.3, p.~2]{pw}. In \cref{thm:E}, (4) holds over every
subfield and (3) combines three conclusions on one class.

\paragraph{Averaging and attaining a minimum.} Cutting an incidence operator yields an exact minimising
pair (\cref{prop:least-pair}; compare \cite[Theorem~2.1]{md}, \cite[(16), p.~14]{wv},
\cite[Theorem~3.1]{wo} and Yin's claim C981 \cite[(1)--(4), lines~14--84]{yin0981v1}, which gives the
kernel dimension of an incidence matrix on a finite tracial graph as a maximum attained by a least
and a greatest family), but its edge projections are analytic, and a rank on $k[G]$ need not see them. Two copies of one
system sharing their input measure how closely it is represented over the edge group
(\cref{prop:two-copies}), separating endomorphisms return its support there
(\cref{lem:induction-selection}), and averaging over orbits gives \cref{thm:A} without discreteness.
The scalar value of the minimum does not determine its centre-valued dimension: the projections
$(1\pm g)/2$ of a central involution $g\ne1$ have rank $1/2$ over every subfield and different
central dimensions (\cref{rem:involution}).
For \cref{thm:B}(1), discreteness of the ranks lets the minimum be attained, and we obtain its
centre-valued dimension by representing a minimising family by finite systems of equations.
\Cref{sec:base,sec:tree,sec:descent} prove \cref{thm:A}, \cref{sec:center,sec:ring} prove
\cref{thm:B} and \cref{thm:E}(1), \cref{sec:twist,sec:relative,sec:limits} prove \cref{thm:C,thm:D} and
\cref{thm:E}(2)--(4), and \cref{sec:groups} proves \cref{thm:E}(5)--(6) and the examples.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0194}{\texttt{B0194}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \texttt{R0525} comprises \cref{thm:B} and
\cref{thm:preimages}(a),(b), \texttt{R0526} comprises \cref{thm:E} and
\cref{cor:projective,cor:higman}, \texttt{R0527} comprises \cref{thm:A,thm:C}, and \texttt{R0528}
is \cref{thm:D}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0072/lean}{\texttt{papers/P0072/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Ranks, tree actions and twisting}\label{sec:defs}


Throughout, $\N=\{0,1,2,\dots\}$, and matrix sizes and representation dimensions range over $\N$. For a ring $R$, $\Mat mnR$ is the set of $m\times n$ matrices over $R$ with rows and
columns indexed by $\{0,\dots,m-1\}$ and $\{0,\dots,n-1\}$; other finite index sets are
reindexed by bijections. A subfield $k\subseteq\C$ carries its inclusion, $a(g)$ is
the coefficient at $g$ of $a\in k[G]$, and a homomorphism $f$ of groups or rings acts on matrices
entrywise, written $fA$. Unless a statement says otherwise, groups and the vertex sets of trees lie
in one fixed universe of sets, to which the classes of \cref{def:classes} refer.

\begin{definition}\label{def:rank}
A \emph{Sylvester matrix rank} $s$ on a ring $R$ assigns to every $A\in\Mat mnR$ a real number
$s(A)\ge0$ such that $s(0)=0$, $s(I_1)=1$, $s(AB)\le s(A)$,
$s(AB)\le s(B)$, $s(A\oplus B)=s(A)+s(B)$ and
$s\left(\begin{smallmatrix}A&C\\0&B\end{smallmatrix}\right)\ge s(A)+s(B)$. A function $f$ on all
matrices over $R$ is \emph{maximal} if every Sylvester matrix rank $s$ with $f(A)\le s(A)$ for all
$m,n,A$ satisfies $s(A)=f(A)$ for all $m,n,A$.
\end{definition}

\begin{definition}\label{def:vn-rank}
For finite sets $I,J$ and $A\in\C[G]^{I\times J}$ let $\delta_{i,g}$ be the coordinate vectors of
$\ltwo{I\times G}$ and
\[
(\conv Ax)_{i,g}=\sum_{j\in J}\sum_{h\in G}A_{ij}(h)\,x_{j,h^{-1}g}\qquad(x\in\ltwo{J\times G}).
\]
For a subspace $W\subseteq\ltwo{I\times G}$ let $\proj{\cl W}$ be the orthogonal projection onto
its closure and $\dimG G(W)=\sum_{i\in I}\nrm{\proj{\cl W}\delta_{i,1}}^2$. The \emph{von Neumann
rank} of $A$ is $\vnr G(A)=\dimG G(\conv A\ltwo{J\times G})$. For $A$ over $k[G]$,
$\tauk k(A)=\vnr G(A)$ with $A$ read over $\C$, and $\Lam kG$ is the additive subgroup of $\R$
generated by all $\tauk k(A)$. For $e\in\N$, $\De eG$ means $e\,\vnr G(A)\in\Z$ for all $m,n$ and
$A\in\Mat mn{\C[G]}$. A number $d>0$ is the \emph{least common multiple} of the finite subgroup
orders of $G$ if every such order divides $d$ and $d$ divides every $e\in\N$ that all of them
divide. For $K\le G$, $\tauk k$ is \emph{relatively maximal over $K$} if every Sylvester matrix rank
$s$ on $k[G]$ with $\tauk k\le s$ on all matrices and $s(\iota A)=\tauk k(\iota A)$ for all matrices
$A$ over $k[K]$, where $\iota\colon k[K]\to k[G]$ is the inclusion, satisfies $s=\tauk k$.
\end{definition}

\begin{definition}\label{def:central}
Let $\cproj$ be the orthogonal projection of $\ltwo G$ onto the closure of the subspace of vectors
$v$ with $v(gyg^{-1})=v(y)$ for all $g,y\in G$. For finite $I$ and $W\subseteq\ltwo{I\times G}$
put $\cdim G(W)=\sum_{i\in I}\cproj(w_i)$, where $w_i(g)$ is the coordinate $(i,g)$ of
$\proj{\cl W}\delta_{i,1}$, and put $\zG G=\cproj(\delta_1)$ and
$\vecof p=\sum_{g}p(g)\delta_g$ for $p\in\C[G]$. A subfield $k$ is \emph{conjugation-stable} if
$\bar k=k$. The \emph{centre-valued Atiyah conjecture} $\CV kG$ is the assertion
that for all $m,n$ and $A\in\Mat mn{k[G]}$
\[
m\,\zG G-\cdim G(\conv A\ltwo{\{0,\dots,n-1\}\times G})\in
\Bigl\langle \cproj(\vecof p) : F\le G\text{ finite},\ p\in k[G],\ \supp p\subseteq F,\ p^2=p,\
p(g^{-1})=\overline{p(g)}\ \forall g\Bigr\rangle_{\Z}.
\]
We use the cokernel form; under $\CV kG$ the central dimension $\cdim G(\ker\conv A)$ of the kernel lies
in the same subgroup for every $A\in\Mat mn{k[G]}$ (\cref{cor:kernels}).
\end{definition}

\begin{definition}\label{def:groups}
A group is \emph{locally indicable} (LI) if every nontrivial finitely generated subgroup has a
surjective homomorphism onto $\Z$, \emph{virtually locally indicable} (VLI) if it has an LI
subgroup of finite index, and \emph{torsion-free} if its only element of finite order is $1$. It is
\emph{amenable} if for every finite $S\subseteq G$ and $\eta>0$ there is a nonempty finite
$P\subseteq G$ with $\card{sP\symd P}\le\eta\card P$ for all $s\in S$; a subgroup $H$ is
\emph{co-amenable} if the same holds with $P$ a nonempty finite set of left cosets of $H$. A
\emph{tree action} of $G$ is an action on the vertex set $\Vx T$ of a tree $T$, a connected simple
graph without cycles, that preserves adjacency and has no inversions: if
$x,y$ are adjacent and $gx=y$ then $gy\ne x$. Stabilisers are $\Stab Gx$ and, for an edge $(x,y)$,
$\Stab Gx\cap\Stab Gy$.
\end{definition}

\begin{definition}\label{def:twist}
Let $\pi\colon G\to\GL_d(\C)$. For $A\in\Mat mn{\C[G]}$ the \emph{twist} $\tw A\pi$ is the matrix
with rows $\{0,\dots,m-1\}\times\{0,\dots,d-1\}$, columns $\{0,\dots,n-1\}\times\{0,\dots,d-1\}$ and
entries $\tw A\pi_{(i,a),(j,b)}=\sum_{g}A_{ij}(g)\,\pi(g)_{ab}\,g$. The representation $\pi$
satisfies the \emph{matrix identity} and the \emph{Betti identity} if, respectively, for all
$m,n,A$ and for all $a,b,c$, $X\in\Mat ab{\C[G]}$, $Y\in\Mat bc{\C[G]}$ with $XY=0$,
\begin{equation*}\label{eq:T}
\vnr G(\tw A\pi)=d\,\vnr G(A),\qquad
bd-\vnr G(\tw X\pi)-\vnr G(\tw Y\pi)=d\bigl(b-\vnr G(X)-\vnr G(Y)\bigr).\tag{T}
\end{equation*}
It is \emph{unitarisable on} $H\le G$ if some $B\in\GL_d(\C)$ makes $B\pi(h)B^{-1}$ unitary for
all $h\in H$.
\end{definition}

For finite $I$ and $h\in G$ the \emph{right translation} $\rho_h$ of $\ltwo{I\times G}$ is
$(\rho_hx)_{i,g}=x_{i,gh}$; a subspace is right-invariant if each $\rho_h$ preserves it. We use the
following background facts throughout.

\begin{lemma}\label{lem:facts}
Let $I,J,M$ be finite sets.
\begin{enumerate}[label=(\alph*)]
\item\label{facts:conv} For $A\in\C[G]^{I\times J}$, $\conv A$ is a bounded operator
$\ltwo{J\times G}\to\ltwo{I\times G}$ commuting with every $\rho_h$, and $\conv{AB}=\conv A\conv B$
for $B\in\C[G]^{J\times M}$.
\item\label{facts:nullity} For every bounded operator $T\colon\ltwo{J\times G}\to\ltwo{I\times G}$
commuting with every $\rho_h$, $\dimG G(\ran T)+\dimG G(\ker T)=\card J$.
\item\label{facts:modular} For closed right-invariant $X,Y\subseteq\ltwo{I\times G}$,
$\dimG G(X+Y)+\dimG G(X\cap Y)=\dimG G(X)+\dimG G(Y)$.
\item\label{facts:lattice} On the complete lattice of closed right-invariant subspaces of
$\ltwo{I\times G}$, $\dimG G$ is monotone and modular, $X\subseteq Y$ and
$\dimG G(Y)\le\dimG G(X)$ imply $X=Y$, and $\dimG G(X_n)$ tends to $\dimG G$ of the join of an
increasing sequence and to $\dimG G$ of the meet of a decreasing sequence $(X_n)$.
\item\label{facts:sylvester} $\vnr G$ is a Sylvester matrix rank on $\C[G]$, and $\tauk k$ is one on
$k[G]$ for every subfield $k$.
\item\label{facts:injective} For an injective homomorphism $f\colon H\to G$,
$\vnr G(fA)=\vnr H(A)$ for all matrices $A$ over $\C[H]$ and $\tauk k(fA)=\tauk k(A)$ for all
matrices $A$ over $k[H]$.
\end{enumerate}
\end{lemma}

\section{Rank comparison for amenable and indicable quotients}\label{sec:base}


\subsection{Co-amenable subgroups}

\begin{lemma}\label{lem:coamenable}
Let $H\le G$, let $c\colon G/H\to G$ satisfy $c(x)\in x$ for all $x$, let $A\in\Mat mn{\C[G]}$
have all supports in a finite set $S\subseteq G$, and let $P\subseteq G/H$ be finite. Put $SP=\{sx:s\in S,\ x\in P\}$ and $\partial P=\{y\in SP:s^{-1}y\notin P\text{ for some
}s\in S\}$, and let $C$ be the matrix over $\C[H]$ with rows $SP\times\{0,\dots,m-1\}$, columns
$P\times\{0,\dots,n-1\}$ and entries $C_{(y,i),(x,j)}=\sum_{s\in G,\,sx=y}A_{ij}(s)\,c(y)^{-1}sc(x)$.
\begin{enumerate}[label=(\alph*)]
\item\label{coam:window} $\card P\,\vnr G(A)\le\vnr H(C)\le\card P\,\vnr G(A)+m\card{\partial P}$ and
$\vnr H(C)\le\min\{\card{SP}\,\vnr G(A),\,n\card P\}$.
\item\label{coam:transfer} For every subfield $k\subseteq\C$, if $\tauk k$ is relatively maximal
over $H$ and maximal on $k[H]$, then $\tauk k$ is maximal on $k[G]$.
\item\label{coam:coamenable} If $H$ is co-amenable, then $\tauk k$ is relatively maximal over $H$ for
every subfield $k\subseteq\C$, and $\pi\colon G\to\GL_d(\C)$ satisfies the matrix
identity of \eqref{eq:T} if its restriction to $H$ does.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{coam:window} Extension by zero along $(x,j,h)\mapsto(j,c(x)h)$ maps $\ker\conv C$ into
$\ker\conv A$, and restriction maps $\ker\conv A$ into the kernel of the rows of $C$ outside
$\partial P$; comparing kernel projections at the representatives gives
$\dimG H(\ker\conv C)\le\card P\,\dimG G(\ker\conv A)\le\dimG H(\ker\conv C)+m\card{\partial P}$,
and rank--nullity gives the first two inequalities. The bound $n\card P$ is the number of columns. With $\mathcal E_P$ and
$\mathcal E_{SP}$ the extensions by zero along $(x,j,h)\mapsto(j,c(x)h)$ and $(y,i,h)\mapsto(i,c(y)h)$,
$\mathcal E_{SP}\conv C=\conv A\mathcal E_P$, so the restriction $\mathcal E_{SP}^*$ maps $\ker\conv A^*$ into
$\ker\conv C^*$, and comparing kernel projections at the representatives gives
$\card{SP}\,\dimG G(\ker\conv A^*)\le\dimG H(\ker\conv C^*)$; as $\dimG G(\ker\conv A^*)=m-\vnr G(A)$ and
$\dimG H(\ker\conv C^*)=\card{SP}\,m-\vnr H(C)$, this is $\vnr H(C)\le\card{SP}\,\vnr G(A)$. For nonempty $P$ we divide by $\card P$; for finite $G/H$ and $P=G/H$, $\partial P=\emptyset$ and
$\vnr H(C)=\card{G/H}\,\vnr G(A)$.

\ref{coam:transfer} Restrict a dominating rank to $k[H]$ (\cref{lem:facts}\ref{facts:injective}).

\ref{coam:coamenable} Let $A\in\Mat mn{k[G]}$, let $S$ contain $1$ and the supports of $A$, let $P\subseteq G/H$ be finite and nonempty, so that $C$ has entries
in $k[H]$, and let $\sigma$ be a Sylvester matrix rank on $k[G]$ with $\tauk k\le\sigma$ on all matrices and
$\sigma=\tauk k$ on matrices over $k[H]$. Let $V_P$ be the $n\times(P\times\{0,\dots,n-1\})$ matrix over $k[G]$
formed by the blocks $c(x)I_n$, $x\in P$, and $V_{SP}$ the $m\times(SP\times\{0,\dots,m-1\})$ matrix formed by the
blocks $c(y)I_m$, $y\in SP$. Reading $C$ over $k[G]$, we have $AV_P=V_{SP}C$, hence
\[
\begin{pmatrix}C&0\\V_P&I_n\\0&A\end{pmatrix}
=\begin{pmatrix}I&0\\0&I_n\\-V_{SP}&A\end{pmatrix}
\begin{pmatrix}C&0\\V_P&I_n\end{pmatrix}.
\]
The left side is block triangular with diagonal blocks $\binom C{V_P}$ and $A$, and the last factor has rank
$\sigma(C)+n$ after the column operation that clears $V_P$, so
\[
\sigma(A)+\sigma\tbinom C{V_P}\le\sigma(C)+n.
\]
Here $\sigma(C)=\vnr H(C)$ by agreement and \cref{lem:facts}\ref{facts:injective}, and
$\sigma\binom C{V_P}\ge\vnr G\binom C{V_P}$. We show
\[
\vnr G\tbinom C{V_P}-\vnr H(C)\ge\dimG H(\ker\conv C)/\card P,
\]
with $\ker\conv C$ taken over $H$. Let $Q$ be the projection onto the kernel of $C$ over $G$ and $W$ the closure of
the range of $\conv{V_P}Q$, a closed right-invariant subspace of $\ltwo{\{0,\dots,n-1\}\times G}$. The kernel of
$\conv{V_P}Q$ is the orthogonal sum of the orthogonal complement of $\ran Q$ and of $\ran Q\cap\ker\conv{V_P}$, the
kernel of $\binom C{V_P}$, so \cref{lem:facts}\ref{facts:nullity} gives
$\dimG G(W)=\vnr G\binom C{V_P}-\vnr G(C)$, and $\vnr G(C)=\vnr H(C)$. Let $\mathcal E$ be the isometry
$\ltwo{(P\times\{0,\dots,n-1\})\times H}\to\ltwo{\{0,\dots,n-1\}\times G}$ along $(x,j,h)\mapsto(j,c(x)h)$. For $y$ in
the kernel of $C$ over $H$, its extension by zero lies in the kernel of $C$ over $G$ and is mapped by $\conv{V_P}$ to
$\mathcal Ey$, so $\mathcal E$ maps $Y=\ker\conv C$ into $W$. For a coordinate vector $\delta=\delta_{(x,j),1}$,
\[
\nrm{\proj Y\delta}^2=\ip{\mathcal E\proj Y\delta}{\mathcal E\delta}=\ip{\mathcal E\proj Y\delta}{\proj W\mathcal E\delta}
\le\nrm{\proj Y\delta}\,\nrm{\proj W\delta_{j,c(x)}},
\]
and $\nrm{\proj W\delta_{j,c(x)}}=\nrm{\proj W\delta_{j,1}}$ by right invariance; summing over $(x,j)$ gives
$\dimG H(Y)\le\card P\,\dimG G(W)$, which is the claim. Hence
\[
\sigma(A)\le n+\vnr H(C)-\vnr G\tbinom C{V_P}\le n-\dimG H(\ker\conv C)/\card P.
\]
By rank--nullity and \ref{coam:window}, $\dimG H(\ker\conv C)=\card P\,n-\vnr H(C)\ge\card P\,(n-\vnr G(A))-m\card{\partial P}$,
so $\sigma(A)\le\tauk k(A)+m\card{\partial P}/\card P$. As $\card{\partial P}\le\sum_{s\in S}\card{sP\symd P}$ and $H$ is
co-amenable, $P$ can be chosen so that the last term is smaller than any $\epsilon>0$, and $\sigma(A)=\tauk k(A)$.
Compressing $\tw A\pi$ conjugates the twist of $C$ by $\pi|_H$, of rank $d\,\vnr H(C)$ by hypothesis, with invertible
scalar blocks $\pi(c(y))$, $\pi(c(x))^{-1}$, so \ref{coam:window} for $A$ and $\tw A\pi$ gives $\abs{\vnr G(\tw A\pi)-d\,\vnr G(A)}\le md\card{\partial P}/\card P$.
\end{proof}

\subsection{Realisation and inversion}

For a Sylvester matrix rank $p$ on a ring $R$ and matrices $A,B$ over $R$ with common rows and column
sets $\kappa,\mu$, the \emph{projected system} $V$ assigns to each left $R$-module $M$ in the universe
of $R$ the set of $x\in M^\kappa$ with $Ax+By=0$ for some $y\in M^\mu$; its \emph{length} is
$\len pV=\card\kappa-p(A\ B)+p(B)$. A \emph{positive primitive relation} between finite powers is a relation whose
graph is a projected system.

\begin{lemma}\label{lem:realization}
Let $p$ be a Sylvester matrix rank on a ring $R$. There are a ring $U$ in the universe above that of
$R$, a ring homomorphism $\phi\colon R\to U$ and a Sylvester matrix rank $q$ on $U$ such that
$q(\phi A)=p(A)$ for every matrix $A$ over $R$, every matrix $B$ over $U$ with $q(B)=0$ is zero,
every $B\in\Mat nnU$ with $q(B)=n$ is invertible, and for all $A\in\Mat mnR$, $E\in\Mat mmR$ and
$F\in\Mat nnR$ with $EA=A$, $AF=A$ and $p(E)=p(A)=p(F)$ there is $B\in\Mat nmU$ with $(\phi A)B=\phi E$
and $B(\phi A)=\phi F$.
\end{lemma}

\begin{proof}
If one projected system implies another in all modules, the generic solution factorises the rows,
which gives monotonicity, so length depends only on $V$. Moving coordinates among the
witnesses splits the length of a graph as domain plus fibre over $0$ and as image plus kernel; for
addition on $V\times W$ this is $\len p{V+W}+\len p{V\cap W}=\len pV+\len pW$. Positive primitive relations with
domain of full length and fibre over $0$ of length $0$, identified when they contain a common such relation,
form the ring $U$ on a one-point set, matrices being such relations between finite powers. Image length
$q$ satisfies \cref{def:rank} by splitting and vanishes only on $0$; a square relation of full image
length has kernel of length $0$, and its reverse is an inverse; $\phi(A)$ is the graph of $A$. For the
last assertion let $j$ be the relation of the pairs $(x,y)$ with $Ay=Ex$ and $y$ in the image of $F$. Its kernel is
the kernel of $E$ and its image is the image of $F$, so its domain has length $m-p(E)+p(F)=m$; its fibre over $0$ is
the intersection of the kernel of $A$ with the image of $F$, which has length $p(F)-p(AF)=0$. So $j$ is an element
$B$ of $\Mat nmU$, and its composites with the graph of $A$ in the two orders are the graphs of $E$ and $F$, since
$EA=A$ and $AF=A$.
\end{proof}

For a subring $T$ of a ring $U$, the \emph{division closure} $\mathcal D(T)$ is the intersection of the subrings $S$
of $U$ containing $T$ such that $x\in S$, $y\in U$ and $xy=yx=1$ imply $y\in S$; $q(x)$ is the rank
of the $1\times1$ matrix $(x)$, and $q$ is \emph{integral on} $T$ if $q(A)\in\Z$ for matrices $A$ over $T$.

\begin{lemma}\label{lem:integral-tests}
Let $q,\sigma$ be Sylvester matrix ranks on a ring $U$ and $T\subseteq U$ a subring.
\begin{enumerate}[label=(\alph*)]
\item\label{intt:units} If $q(x)=0$ only for $x=0$ and $q(x)=1$ only for units $x$, then $q$ is
integral on $T$ if and only if the nonzero elements of $\mathcal D(T)$ are units of $\mathcal D(T)$.
\item\label{intt:mean} If $q(B)+\sigma(B)\in2\Z$ for every matrix $B$, then $q=\sigma$ and $q$ is
integral on $U$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every Sylvester matrix rank, a matrix over $\mathcal D(T)$ has the rank of a matrix over $T$
minus a fixed $k\in\N$, by block sums, block triangular products and bordered blocks with Schur
complement $-x^{-1}$, so integrality passes from $T$ to $\mathcal D(T)$. In \ref{intt:units} a nonzero
$x\in\mathcal D(T)$ has $0<q(x)\le1$, so $q(x)=1$, $x^{-1}$ exists and lies in $\mathcal D(T)$; conversely $\mathcal D(T)$
is a division ring, where Sylvester matrix ranks are row ranks. In \ref{intt:mean} let $B$ have $n$ columns and
restrict $B$ to the columns in a set $J\subseteq\{0,\dots,n-1\}$. Adding one column to $J$ raises $q$ and $\sigma$ by
numbers in $[0,1]$; if $q$ and $\sigma$ agree before, then $q+\sigma$ is even before and after by hypothesis, so the pair of increments is
$(0,0)$ or $(1,1)$ and they agree after. By induction on $J$, $q(B)=\sigma(B)=(q(B)+\sigma(B))/2\in\Z$.
\end{proof}

\subsection{Locally indicable quotients}

Let $E$ be a division ring, $H\le G$ and $\chi\colon H\to\Z$ a homomorphism. For a finite group $C$ in the smallest
universe, a homomorphism $b\colon\Z\to C$, finite $T\subseteq H$ and $A(g)\in\Mat mnE$, the \emph{cyclic expansion}
is the matrix over $E[G]$ with rows $\{0,\dots,m-1\}\times C$ and columns $\{0,\dots,n-1\}\times C$,
reindexed by any bijections with $\{0,\dots,m\card C-1\}$ and $\{0,\dots,n\card C-1\}$, and entry $\sum_{g\in T,\,b(\chi(g))c'=c}A(g)_{ij}\,g$ at
$((i,c),(j,c'))$. A Sylvester matrix rank $r$ on $E[G]$ is \emph{cyclically invariant for $\chi$} if
every cyclic expansion has rank $\card C\,r\bigl(\sum_{g\in T}A(g)g\bigr)$.

\begin{proposition}\label{prop:relative-integrality}
Let $E$ be a division ring, $K\le G$ and $r$ a Sylvester matrix rank on $E[G]$.
\begin{enumerate}[label=(\alph*)]
\item\label{relint:integral} If $r$ is integral on the image of $E[K]$ and every finitely generated
$H\le G$ with $H\not\le K$ has a surjective homomorphism $\chi\colon H\to\Z$ for which $r$ is
cyclically invariant, then $r$ is integral on $E[G]$.
\item\label{relint:kernel} If $f\colon G\to Q$ is a homomorphism to an LI group and $\De1{\ker f}$
holds, then $\De1G$ holds.
\item\label{relint:twist} Under the hypotheses of \ref{relint:kernel}, $\pi\colon G\to\GL_d(\C)$ satisfies the matrix identity of \eqref{eq:T} if its restriction to $\ker f$
does.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode
\paragraph{The Laurent test.} Let $q$ be a Sylvester matrix rank on a ring $U$ for which square matrices of rank $0$
vanish and those of full rank are invertible, $\phi\colon E[G]\to U$ a ring homomorphism, $H\le G$, and
$\chi\colon H\to\Z$ a homomorphism for which $q\circ\phi$ is cyclically invariant. For $X\colon\Z\to U$ vanishing below
$-a$ and $Y\colon\Z\to U$ vanishing below $-b$ ($a,b\in\N$) put $(X*Y)_d=\sum_{-b\le l\le d+a}X_{d-l}Y_l$. The
\emph{Laurent evaluations} are the least set of pairs $(x,X)$, $x\in U$, $X\colon\Z\to U$, that contains
$(\phi(ag),X)$ with $X_{\chi(g)}=\phi(ag)$ and $X_i=0$ for $i\ne\chi(g)$ ($g\in H$, $a\in E$), contains $(x+y,X+Y)$
and $(xy,X*Y)$ for Laurent evaluations $(x,X)$, $(y,Y)$ with $X,Y$ bounded below as above, and contains $(y,Y)$
whenever $(x,X)$ is one, $xy=yx=1$, $X,Y$ vanish below $-a,-b$, and $(X*Y)_d$ is $1$ for $d=0$ and $0$ otherwise. We
show: if $X=0$ then $x=0$; if $X_i=0$ for $i<j$, then $q(X_j)\le q(x)$, and $x$ is invertible when $X_j$ is.

For $N\in\N$ let $c_N\colon E[H]\to\Mat{N+1}{N+1}U$ send $ag$ to the matrix with entry $\phi(ag)$ at $(i,i')$ when
$i\equiv i'+\chi(g)$ modulo $N+1$ and $0$ elsewhere. On $\Mat{N+1}{N+1}U$ the rank $q(\cdot)/(N+1)$, applied to the
matrix of blocks, vanishes only on $0$ and detects invertibility, and by cyclic invariance it agrees with $q\circ\phi$
on matrices over $E[H]$. Ranks agree in both coordinates on matrices over the division closure of the graph of
$(\phi,c_N)$, by the linearisation in the proof of \cref{lem:integral-tests}. As both ranks vanish only on $0$ and
detect invertibility, this closure is the graph of a function and its first projection is closed under inverses; so it
is the graph of a ring homomorphism $f_N\colon\mathcal D(\phi(E[H]))\to\Mat{N+1}{N+1}U$ extending
$c_N$, and $q(f_N(x))=(N+1)q(x)$.

Put $L_n(X)=(X_{i-i'})_{0\le i,i'<n}$. We claim that for every Laurent evaluation $(x,X)$, $x$ lies in
$\mathcal D(\phi(E[H]))$ and $q\bigl(L_{N+1}(X)-f_N(x)\bigr)$ is bounded independently of $N$. For $\phi(ag)$ the two
matrices differ only in the at most $\abs{\chi(g)}$ entries that wrap around. Sums add the bounds. For $X,Y$
vanishing below $-a,-b$,
\[
q\bigl(L_n(X*Y)-L_n(X)L_n(Y)\bigr)\le a+b,
\]
since the intermediate indices below $0$ missing in $L_n(X)L_n(Y)$ contribute only to the first $b$ columns and those
at least $n$ only to the last $a$ rows; with $f_N(xy)=f_N(x)f_N(y)$ this gives products. At an inverse step $y$ lies in
the division closure, $f_N(y)f_N(x)=1$ and $L_n(X*Y)=I_n$, so
\[
L_{N+1}(Y)-f_N(y)=f_N(y)\bigl((f_N(x)-L_{N+1}(X))L_{N+1}(Y)+(L_{N+1}(X)L_{N+1}(Y)-L_{N+1}(X*Y))\bigr)
\]
has rank at most the bound for $x$ plus $a+b$. If $X_i=0$ for $i<j$ and $n\ge\abs j$, the submatrix of $L_n(X)$ on
the rows $i$ and columns $i-j$ with $0\le i,i-j<n$ is triangular of size $n-\abs j$ with diagonal $X_j$ and zeros above
it, so
\[
(n-\abs j)\,q(X_j)\le q(L_n(X)).
\]
With $n=N+1$, $q(L_{N+1}(X))\le(N+1)q(x)+\beta$ for the bound $\beta$; dividing by $N+1$ and letting $N\to\infty$ gives
$q(X_j)\le q(x)$. If $X=0$, then $(N+1)q(x)\le \beta$ for all $N$, so $q(x)=0$ and $x=0$. If $X_j$ is invertible, then
$1=q(X_j)\le q(x)\le1$ and $x$ is invertible.

\paragraph{Rational expressions.} A \emph{weight} is a finite multiset of ordinals, ordered by the Dershowitz--Manna
order $<$, which is well founded. The height $\mathrm{ht}(a)$ of a weight is the supremum of the ordinal successors of
the heights of the weights below $a$, and $\deg a=\mathrm{ht}(a)+1$ is its ordinal successor; thus $b<a$ implies
$\deg b<\deg a$, and every element of $a$ is smaller than $\deg a$. For a ring homomorphism $\phi\colon E[G]\to U$,
\emph{rational expressions} are words or sums, each with a head $g\in G$, a finite support $S\subseteq G$, a weight
and a value in $U$, generated by the following rules.
\begin{enumerate}[label=(\roman*)]
\item For $g\in G$ and $0\ne a\in E$, $\phi(ag)$ is a word with head $g$, support $\emptyset$ and weight $\emptyset$.
\item If $x$ is a sum with head $1$, support $S$ and weight $c$, $xy=yx=1$, and $z$ is a word with head $g$, support
$T$ and weight $w$, then $yz$ is a word with head $g$, support $S\cup T$ and weight $\{\deg c\}+w$.
\item A word with head $g$, support $S$ and weight $w$ is a sum with head $g$, support $S\cup\{g\}$ and weight
$\{\deg w\}$.
\item If $x,x'$ are sums with heads $g,g'$, supports $S,S'$ and weights $c,c'$, then $x+x'$ is a sum with head $g$,
support $S\cup S'$ and weight $c+c'$.
\end{enumerate}
Values of rational expressions lie in $\mathcal D(\phi(E[G]))$, every nonzero element of $\mathcal D(\phi(E[G]))$ is
the value of a sum, the inverse of the value of a sum of weight $a$ is a word of weight $\{\deg a\}$, and multiplying
a sum on the right by $\phi(g^{-1})$, $g$ its head, gives a sum with head $1$ and the same weight. For a weight $a$
the \emph{lower sums} are $0$ and the values of sums of weight $b<a$, and the \emph{lower words} are the finite sums
of values of words of weight $b<a$; for an ordinal $o$ let $U_o$ be the subring of finite sums of words all of whose
weights have elements below $o$. Lower words of $a$ are lower sums of $\{\deg a\}$, and lower sums of $a$ lie in
$U_{\deg a}$.

\paragraph{The coefficient induction.} In the setting of the Laurent test let $f\colon G\to\Z$ extend $\chi$ by $0$.
A rational expression with head $g$, support $S$, weight $a$ and value $x$ and a series $X$ satisfy the
\emph{coefficient bound} if for every $d\in\Z$ either $X_d$ is a lower sum of $a$ (for a sum) or a lower word of $a$
(for a word), or $f(g)=d$, $X$ is $x$ at $d$ and $0$ elsewhere, and, if $d=0$, $f$ vanishes on $S$. Fix an ordinal
$o$ and assume that every nonzero value of a sum of degree below $o$ is invertible. We show that every rational
expression with head and support in $H$ and weight of degree at most $o$ has a Laurent evaluation $(x,X)$ satisfying
the coefficient bound. This is clear for (i), with $X$ concentrated at $\chi(g)$; for (iii) because lower words of $w$
are lower sums of $\{\deg w\}$; and for (iv) by adding the alternatives, a monomial alternative plus a lower sum being
a lower sum of the total weight. In (ii) let $(x,X)$ and $(z,Z)$ be given for $x$ and $z$; then $\deg c<o$, and
$X\ne0$ by the Laurent test as $x\ne0$. If every $X_d$ is a lower sum of $c$, let $X_j$ be the first nonzero
coefficient. It is the value of a sum of weight below $c$, of degree below $\deg c<o$, hence invertible, and its inverse
is a word of weight $\{\deg b\}$ with $\deg b<\deg c$, so all $X_d$ and $X_j^{-1}$ lie in $U_{\deg c}$. The recurrence
$Y_{-j}=X_j^{-1}$, $Y_{-j+l}=-X_j^{-1}\sum_{i=1}^{l}X_{j+i}Y_{-j+l-i}$ defines a series with $X*Y$ equal to $1$ at $0$
and $0$ elsewhere and with all coefficients in $U_{\deg c}$, so $(y,Y)$ is a Laurent evaluation. A product of words of weights $v,v'$ is a word of weight $v+v'$; every element
of $U_{\deg c}$ is a lower word of $\{\deg c\}$, as a weight all of whose elements lie below $\deg c$ is below
$\{\deg c\}$; and $v<\{\deg c\}$ together with $v'<w$ or $v'=w$ gives $v+v'<\{\deg c\}+w$. As each $Z_d$ is a lower
word of $w$ or equals $z$, the coefficients of $Y*Z$ are lower words of $\{\deg c\}+w$. Otherwise some $X_d$ is not a lower sum, so $X$ is $x$ at $d=f(1)=0$ and
$0$ elsewhere and $f$ vanishes on $S$; then $(y,Y)$ with $Y$ equal to $y$ at $0$ and $0$ elsewhere is a Laurent
evaluation, $(yz,yZ)$ is one, and the coefficient bound for $yz$ follows from that for $z$ since $y$ is a word of
weight $\{\deg c\}$ and $f$ vanishes on $S$.

\paragraph{Integrality.} For \ref{relint:integral} realise $r=q\circ\phi$ by \cref{lem:realization}. By
\cref{lem:integral-tests}\ref{intt:units} it suffices that every nonzero $x\in\mathcal D(\phi(E[G]))$ is invertible,
since the inverse then lies in $\mathcal D(\phi(E[G]))$; such $x$ is the value of a sum. We show by induction on the
ordinal $o$ that nonzero values of sums of degree $o$ are invertible. Multiplying by $\phi(g^{-1})$ we may assume
that the head is $1$; let $S$ be the support and $H=\langle S\rangle$, a finitely generated subgroup. If $H\le K$,
then $x\in\mathcal D(\phi(E[K]))$, and as $r$ is integral on the image of $E[K]$,
\cref{lem:integral-tests}\ref{intt:units} makes $x$ invertible. Otherwise take a surjective $\chi\colon H\to\Z$ for
which $r$ is cyclically invariant; the coefficient induction, with the induction hypothesis below $o$, gives a Laurent
evaluation $(x,X)$ with the coefficient bound. If $x$ were not invertible, the Laurent test would give a first nonzero
coefficient $X_j$ that is not invertible. It is not a lower sum, since a nonzero lower sum is a value of a sum of
degree below $o$; so $X$ is $x$ at $j=f(1)=0$ and $f$ vanishes on $S$, hence $\chi$ vanishes on $H$, against
surjectivity.

\paragraph{Indicable quotients.} For \ref{relint:kernel} let $K=\ker f$, on which $\vnr G$ is integral by
\cref{lem:facts}\ref{facts:injective}; for finitely generated $H\not\le\ker f$ compose $f$ with a
surjection $f(H)\to\Z$. $\vnr G$ is cyclically invariant for every $\chi$: a cyclic expansion is the twist by the
unitary permutation representation $b\circ\chi$, which multiplies $\vnr H$, and hence $\vnr G$ by
\cref{lem:facts}\ref{facts:injective}, by $\card C$.
In \ref{relint:twist} both sides vanish for $d=0$; for $d>0$ the rank $A\mapsto\vnr G(\tw A\pi)/d$ is
cyclically invariant and equals $\vnr G$ on $\ker f$, so its mean with $\vnr G$ is integral by
\ref{relint:integral}, and \cref{lem:integral-tests}\ref{intt:mean} applies.
\end{proof}

\begin{proposition}\label{prop:li-comparison}
\begin{enumerate}[label=(\alph*)]
\item\label{licomp:compare} Let $E$ be a division ring, $f\colon G\to Q$ a homomorphism to an LI group,
and $r,s$ Sylvester matrix ranks on $E[G]$ such that $r$ is integral on $E[G]$ and cyclically
invariant for every homomorphism from a subgroup of $G$ to $\Z$, $r\le s$ on all matrices, and
$s=r$ on matrices over the image of $E[\ker f]$. Then $s=r$.
\item\label{licomp:relative} If $f\colon G\to Q$ is a homomorphism to an LI group and $\De1{\ker f}$
holds, then $\tauk k$ is relatively maximal over $\ker f$ for every subfield $k\subseteq\C$.
\item\label{licomp:base} If $G$ is LI or VLI, then $\tauk k$ is maximal on $k[G]$ for every subfield
$k\subseteq\C$; if $G$ is VLI, every homomorphism $\pi\colon G\to\GL_d(\C)$ satisfies both
identities of \eqref{eq:T}.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode
\paragraph{Cyclic domination.} Let $\psi\colon E[G]\to U$ be a ring homomorphism, $q$ a Sylvester matrix rank on $U$,
$H\le G$ and $\chi\colon H\to\Z$ a homomorphism. For $N\in\N$ and a matrix $M$ over $E[H]$ let $M_N$ be the matrix of
blocks of size $N+1$ obtained by replacing each $ag$ by $\psi(ag)$ times the cyclic shift by $\chi(g)$ modulo $N+1$,
and put $r_N(M)=q(M_N)/(N+1)$, a Sylvester matrix rank on $E[H]$. Let $M=\sum_{g\in T}A(g)g$ with $A(g)\in\Mat mnE$ and
$\lambda\le\chi(g)\le\lambda+D$ on $T$ for some $\lambda\in\Z$ and $D\in\N$, and let $D\le N+1$. We show
\[
r_N(M)\ge q(\psi M)-\frac{D\,q(\psi M)}{N+1}.
\]
For $D=N+1$ there is nothing to prove. Otherwise let $l=N+1-D\ge1$ and let $M_t$, $0\le t<l$, be the block column of
$M_N$ at the position $t-\lambda$ modulo $N+1$. Its entries sit at the positions $t-\lambda+\chi(g)\in[t,D+t]\subseteq[0,N]$, so nothing wraps,
and $M_{t+1}$ is $M_t$ moved down by one position. With $B$ the matrix of cumulative sums over the positions within each
block row and $\Sigma$ the matrix summing the positions, $\Sigma M_t=\psi(M)$ for all $t$ and $B(M_t-M_{t+1})=M_t$ for
$t+1<l$. Replacing $M_t$ by $M_t-M_{t+1}$ for $t<l-1$, an invertible column operation, and multiplying on the left
by $\binom B\Sigma$ gives a block triangular matrix with diagonal blocks $(M_0\ \cdots\ M_{l-2})$ and $\psi(M)$, so
induction on $l$ gives $l\,q(\psi M)\le q\bigl((M_0\ \cdots\ M_{l-1})\bigr)\le q(M_N)$.

Let $N_i+1=(i+1)!$ and let $\omega$ be an ultrafilter on $\N$ containing the complements of finite sets. The limits
$r'(M)=\lim_\omega r_{N_i}(M)$ exist and form a Sylvester matrix rank on $E[H]$. By the bound, $r'\ge q\circ\psi$ on
matrices over $E[H]$. On matrices over $E[L]$ with $\chi(L)=0$ every $r_N$ equals $q\circ\psi$, since $M_N$ is then
$N+1$ diagonal copies of $\psi(M)$. And $r'$ is cyclically invariant for $\chi$ restricted to every subgroup of $H$: for
fixed $C$ and $b$ the order of $C$ eventually divides $N_i+1$, and translating the coordinate in $C$ by the window index
identifies the double expansion with $\card C$ copies of the single one.

\paragraph{Expression transfer.} Let $\phi\colon E[G]\to D$ and $\psi\colon E[G]\to U$ be ring homomorphisms, $q$ a
Sylvester matrix rank on $U$, $H\le G$, and $\rho\colon E[H]\to V$ a ring homomorphism with a Sylvester matrix rank
$q'$ on $V$ for which square matrices of full rank are invertible, such that $q\circ\psi\le q'\circ\rho$ on matrices
over $E[H]$. Then domination passes to the division closure of the graph of $(\psi|_{E[H]},\rho)$: $q(x)\le q'(y)$ for
$(x,y)$ in it, by the linearisation in the proof of \cref{lem:integral-tests}. By induction on the expression, every
rational expression over $(\phi,\psi)$ with head and support in $H$ and value $(x_1,x_2)$ has a $y\in V$ with $(x_2,y)$
in that division closure and a rational expression over $(\phi|_{E[H]},\rho)$ of the same kind, head, support and
weight with value $(x_1,y)$; at an inverse step the transferred value $y'$ of the inverted sum has $q'(y')\ge q(x')=1$
for the invertible second component $x'$, so $y'$ is invertible.

\paragraph{Proof of \ref{licomp:compare}.} By \cref{lem:realization,lem:integral-tests}, $r=\rho_D\circ\phi$ for a ring
homomorphism $\phi$ to a division ring $D$ with its rank $\rho_D$; let $\psi\colon E[G]\to U$ and $q$ realise $s$. The mean
$\bar q$ of $\rho_D$ and $q$ on $D\times U$ vanishes only on $0$ and detects invertibility. If every nonzero value of a
sum over $(\phi,\psi)$ is invertible, then $\bar q$ is integral on the image of $E[G]$ by
\cref{lem:integral-tests}\ref{intt:units}, so $(r+s)/2$ is integral and \cref{lem:integral-tests}\ref{intt:mean} gives
$s=r$. We prove by induction on the ordinal $o$, simultaneously for all groups $G'$ in the universe of $G$, all
homomorphisms $f'\colon G'\to Q$, all $\phi'\colon E[G']\to D$ for which $\rho_D\circ\phi'$ is cyclically invariant for
every homomorphism from a subgroup of $G'$ to $\Z$, and all $\psi'\colon E[G']\to U'$ with a Sylvester matrix rank $q'$
on $U'$ for which square matrices of rank $0$ vanish and those of full rank are invertible, $\rho_D\circ\phi'\le
q'\circ\psi'$ on all matrices and equality on matrices over the image of $E[\ker f']$, that every nonzero value of a sum
of degree $o$ over $(\phi',\psi')$ is invertible.

Let $x=(x_1,x_2)$ be such a value; we may assume that its head is $1$, and let $S$ be its support and
$H=\langle S\rangle$. If $x_1\ne0$, domination passes to the division closure of the graph of $(\phi',\psi')$, so
$1=\rho_D(x_1)\le q'(x_2)$ and $x$ is invertible. If $x_1=0$ and $H\le\ker f'$, then $\bar q$ is integral on the image of
$E[\ker f']$ by agreement, and \cref{lem:integral-tests}\ref{intt:units} makes $x$ invertible. Otherwise $x_1=0\ne x_2$
and $H\not\le\ker f'$. As $Q$ is LI, composing $f'|_H$ with a surjection of $f'(H)$ onto $\Z$ gives
$\chi\colon H\to\Z$ that vanishes on $H\cap\ker f'$ and is nonzero at some element of $S$. Cyclic domination for
$\psi'|_{E[H]}$, $q'$ and $\chi$ gives $r'$ on $E[H]$ with $r'\ge q'\circ\psi'$, equality on matrices over the image of
$E[H\cap\ker f']$, and cyclic invariance for $\chi$ on every subgroup of $H$; realise $r'$ by $\rho\colon E[H]\to V$ and
$q''$ (\cref{lem:realization}). Expression transfer gives a sum over $(\phi'|_{E[H]},\rho)$ of the same degree, head
$1$ and support $S$ with value $(0,y)$ and $q''(y)\ge q'(x_2)>0$, so $y\ne0$. The data $H$, $f'|_H$, $\phi'|_{E[H]}$,
$\rho$, $q''$ satisfy the hypotheses above, so by the induction hypothesis nonzero values of sums over
$(\phi'|_{E[H]},\rho)$ of degree below $o$ are invertible. The mean of $\rho_D$ and $q''$ is cyclically invariant for
$\chi$, and the argument of the integrality part of the proof of \cref{prop:relative-integrality}, with the coefficient
induction and the Laurent test for this mean and with the nonzero value of $\chi$ on $S$ in place of surjectivity, makes
$(0,y)$ invertible; this is impossible, as $0$ is not invertible in $D$.

\paragraph{Proof of \ref{licomp:relative} and \ref{licomp:base}.} \ref{licomp:relative} By
\cref{prop:relative-integrality}, $\tauk k$ is integral and cyclically invariant for every $\chi$; apply
\ref{licomp:compare} with $E=k$ and $r=\tauk k$.

\ref{licomp:base} For $G$ LI apply \ref{licomp:compare} with $E=k$, $f=\mathrm{id}_G$ and $r=\tauk k$:
$\tauk k$ is cyclically invariant as $\vnr G$ is, and integral by
\cref{prop:relative-integrality}\ref{relint:integral} with $K=\{1\}$, since every Sylvester matrix rank
on $k[\{1\}]=k$ is the ordinary rank, which also gives $s=\tauk k$ there. A finite-index LI subgroup $L$ of a VLI group is co-amenable
($P=G/L$); \cref{lem:coamenable} gives maximality and, with \cref{prop:relative-integrality}\ref{relint:twist}
for $\mathrm{id}_L$ (on the trivial kernel $\De1{\{1\}}$ holds by the same remark and $\pi$ is trivial), the matrix identity, and by substitution the Betti identity.
\end{proof}

\section{Cutting a tree and selecting subspaces}\label{sec:tree}


Fix a tree action of $G$ on $T$. \emph{Incidence data} are finite sets $\rho,\kappa,\varepsilon$ with maps
$\mathrm{row}\colon\rho\to\Vx T$, $\mathrm{loc}\colon\kappa\to\Vx T$ and $j\mapsto(e_j^-,e_j^+)$ on $\varepsilon$, $e_j^\pm$
adjacent. $L\in\C[G]^{\rho\times(\kappa\sqcup\varepsilon)}$ is an \emph{incidence matrix} if every $h\in\supp L_{ij}$
satisfies $h\,\mathrm{loc}(j)=\mathrm{row}(i)$ ($j\in\kappa$), respectively $he_j^-=\mathrm{row}(i)$ or $he_j^+=\mathrm{row}(i)$
($j\in\varepsilon$); over $k[G]$ the condition is read over $\C$. The output $(i,g)$ has the vertex $g^{-1}\mathrm{row}(i)$,
the input $(j,g)$ the vertex $g^{-1}\mathrm{loc}(j)$ if $j\in\kappa$ and the geometric edge $g^{-1}\{e_j^-,e_j^+\}$ if
$j\in\varepsilon$; it is \emph{incident} to an output whose vertex it equals or contains. A bounded
$M\colon\ltwo{(\kappa\sqcup\varepsilon)\times G}\to\ltwo{\rho\times G}$ commuting with all right translations is an
\emph{incidence operator} if $(Mx)_p=0$ whenever $x$ vanishes at the inputs incident to $p$. Write $x|_f$, $y|_w$ for the
restrictions to the inputs with edge $f$ and the outputs with vertex $w$. Closed right-invariant $(D,Y)$ is
\emph{admissible} if $D$ contains the vectors vanishing on $\varepsilon\times G$, $x|_f\in D$ and $y|_w\in Y$ for
$x\in D$, $y\in Y$ and all $f,w$, and $MD\subseteq Y$.

\begin{lemma}\label{lem:incidence}
Let $G$ act on a tree $T$, $o\in\Vx T$, $k\subseteq\C$ a subfield.
\begin{enumerate}[label=(\alph*)]
\item For $A\in\Mat mn{k[G]}$ there are a finite set $\nu$ and an incidence matrix $L$ over $k[G]$ with rows
$\{0,\dots,m-1\}\sqcup\nu$, local columns $\{0,\dots,n-1\}$ and edge columns $\nu$, the rows $\{0,\dots,m-1\}$ and the
local columns at $o$, with
$s(L)=s(A)+\card\nu$ for every Sylvester matrix rank $s$ on $k[G]$.
\item For $A\in\Mat mn{\C[G]}$ there are such $\nu$ and $L$ over $\C[G]$ with $\vnr G(L)=\vnr G(A)+\card\nu$ and
$\vnr G(\tw L\pi)=\vnr G(\tw A\pi)+d\card\nu$ for all $\pi\colon G\to\GL_d(\C)$.
\item If a Sylvester matrix rank $s$ on $k[G]$ has $s(L)\le\tauk k(L)$ for all incidence matrices $L$ over $k[G]$ with
$\rho,\varepsilon$ in the universe of $G$ and $\kappa$ in the smallest universe, then $s\le\tauk k$ on all matrices.
\end{enumerate}
\end{lemma}

\begin{proof}
For each monomial $cg$ of $A_{ij}$ choose a walk $o=v_0,v_1,\dots,v_l=g^{-1}o$; terms with $l=0$ stay in the local
block $A_0$. For $l\ge1$ add edge columns $z_0,\dots,z_{l-1}$ for the edges $\{v_t,v_{t+1}\}$, rows $z_0-x_j$ at $v_0$
and $z_t-z_{t-1}$ at $v_t$ for $0<t<l$, and the entry $cg$ at $(i,z_{l-1})$, which is incident as $gv_l=o$. On one walk
the new rows and columns give the blocks
\[
\begin{pmatrix}A_0&B\\C&U\end{pmatrix},\qquad
U=\begin{pmatrix}1&&&\\-1&1&&\\&\ddots&\ddots&\\&&-1&1\end{pmatrix},\qquad
U^{-1}=\begin{pmatrix}1&&&\\1&1&&\\\vdots&&\ddots&\\1&\cdots&1&1\end{pmatrix},
\]
where $C$ has the single entry $-1$ in the row at $v_0$ and column $j$, and $B$ the single entry $cg$ at $(i,z_{l-1})$, so
that $A_0-BU^{-1}C$ gains the term $cg$ at $(i,j)$. Over all walks $U$ is block diagonal, $\nu$ is the set of edge
columns, and $A_0-BU^{-1}C=A$. Block elimination gives
$s\left(\begin{smallmatrix}A_0&B\\C&U\end{smallmatrix}\right)=s(A)+\card\nu$, hence (a), and the same elimination
after twisting each block gives (b). For (c), $s(A)+\card\nu=s(L)\le\tauk k(L)=\tauk k(A)+\card\nu$ by (a) for $s$ and for
$\tauk k$ (\cref{lem:facts}\ref{facts:sylvester}).
\end{proof}

\begin{proposition}\label{prop:least-pair}
For an incidence matrix $L$, $\conv L$ is an incidence operator. Let $M$ be an incidence operator,
$N=\card\kappa+\card\varepsilon$, $D_M$ the space of $x$ with $x|_f\in\cl{\{z|_f:z\in\ker M\}}$ for all geometric edges
$f$, and $Y_M=\cl{MD_M}$. Then $(D_M,Y_M)$ is admissible and $\dimG G(\ran M)=N-\dimG G(D_M)+\dimG G(Y_M)$; every
admissible $(D,Y)$ has $\dimG G(\ran M)\le N-\dimG G(D)+\dimG G(Y)$, and at equality $\ker M\subseteq D$,
$Y=\cl{MD}$, $D_M\subseteq D$ and $Y_M\subseteq Y$.
\end{proposition}

\begin{proof}
If $h\in\supp L_{ij}$ then $(j,h^{-1}g)$ is incident to $(i,g)$, which with \cref{lem:facts}\ref{facts:conv} gives the
first assertion. For closed right-invariant $D$, \cref{lem:facts}\ref{facts:nullity} for $M\proj D$, with kernel
$D^\perp\oplus(\ker M\cap D)$, gives
\begin{equation}\label{eq:tree-nullity}
\dimG G(\cl{MD})+\dimG G(\ker M\cap D)=\dimG G(D).
\end{equation}
$D_M$ is closed, contains $\ker M$, and is right-invariant as the right translation by $h$ moves the inputs with edge $f$ to those with
edge $hf$; so $\dimG G(\ran M)=N-\dimG G(\ker M)$ and \eqref{eq:tree-nullity} give the formula. For admissible
$(D,Y)$, \eqref{eq:tree-nullity} and $MD\subseteq Y$ give
$\dimG G(\ran M)=N-\dimG G(\ker M)\le N-\dimG G(\ker M\cap D)\le N-\dimG G(D)+\dimG G(Y)$. At equality
$\ker M\subseteq D$ by \cref{lem:facts}\ref{facts:lattice}; each $x\in D_M$ is the norm-convergent sum of its local part,
in $D$, and of the $x|_f$, each in $\cl{\{z|_f:z\in\ker M\}}\subseteq D$, so $D_M\subseteq D$ and $Y_M\subseteq Y$.
Then \eqref{eq:tree-nullity} gives $\dimG G(\cl{MD})=\dimG G(D)-\dimG G(\ker M)=\dimG G(Y)$, and the closed
right-invariant $\cl{MD}\subseteq Y$ equals $Y$ by \cref{lem:facts}\ref{facts:lattice}.

Admissibility: only $y|_w\in Y_M$ for $y\in Y_M$ needs proof. For adjacent $u,w$ write $f_{uw}$ for the geometric
edge $\{u,w\}$, let $S$ be the vertices joined to $u$ by paths avoiding $w$, and let $x|_S$ be the restriction to the
inputs whose vertex lies in, or whose edge meets, $S$; $x|_{f_{uw}}$ is the restriction to the inputs with edge
$f_{uw}$. In the picture $S$ is the set of vertices inside the oval, and $x|_S$ keeps the inputs on $f_{uw}$, an edge
that meets $S$ without being contained in it.
\begin{center}
\setlength{\unitlength}{1cm}
\begin{picture}(8,3.2)(0,-0.1)
\put(2.4,1.5){\oval(4.4,3)}
\put(3,1.5){\line(1,0){2}}
\put(3,1.5){\line(-3,2){1.5}}
\put(3,1.5){\line(-3,-2){1.5}}
\put(5,1.5){\line(3,2){1.5}}
\put(5,1.5){\line(3,-2){1.5}}
\multiput(1.5,2.5)(0,-2){2}{\circle*{0.12}}
\multiput(6.5,2.5)(0,-2){2}{\circle*{0.12}}
\put(3,1.5){\circle*{0.12}}
\put(5,1.5){\circle*{0.12}}
\put(3,1.15){\makebox(0,0){$u$}}
\put(5,1.15){\makebox(0,0){$w$}}
\put(4,1.8){\makebox(0,0){$f_{uw}$}}
\put(0.7,2.6){\makebox(0,0){$S$}}
\end{picture}
\end{center}
Comparing incident inputs at each output,
\begin{equation}\label{eq:tree-cut}
M(x|_S)=(Mx)|_S+\bigl(M(x|_{f_{uw}})\bigr)|_w,
\end{equation}
since outputs at $w$ see only the edge $f_{uw}$ among these inputs and outputs outside $S\cup\{w\}$ see none. For
$x\in\ker M$, $x|_S\in D_M$, as each edge fibre is either retained in its entirety or discarded in its entirety; so
$(Mz)|_w\in Y_M$ for $z$ in $\cl{\{x|_{f_{uw}}:x\in\ker M\}}$. For $x\in D_M$ expand $x$ as above: the local part gives
$Mx'$ with $x'$ its local restriction at $w$, a vector of $D_M$; $x|_f$ gives $0$ unless $w\in f$, and an element of
$Y_M$ if $f=f_{uw}$. Hence $(Mx)|_w\in Y_M$, and continuity finishes.
\end{proof}

For the kernel restricted to induced subspaces, \cite[Theorem~3.1]{wo} states its dimension as a maximum over closed
right-invariant restrictions, attained by closures of restrictions of the kernel.

\begin{lemma}\label{lem:orbit-coordinates}
Let $G$ act on a set $V$, $\iota$ finite, $\mathrm{lab}\colon\iota\to V$.
\begin{enumerate}[label=(\alph*)]
\item There are finite sets $\mathcal A$ and $J_a$, a bijection $e\colon\bigsqcup_aJ_a\to\iota$, points $r_a\in V$ with
$gr_a=r_b$ only if $a=b$, and $t_a(i)\in G$ with $t_a(i)r_a=\mathrm{lab}(e(a,i))$; put $H_a=\Stab G{r_a}$.
\item For closed right-invariant $W_a\subseteq\ltwo{J_a\times H_a}$ let $\bigoplus W$ consist of the $x$ with
$(i,h)\mapsto x_{e(a,i),t_a(i)hg}$ in $W_a$ for all $a,g$; then $\dimG G(\bigoplus W)=\sum_a\dimG{H_a}(W_a)$, and every
closed right-invariant $X$ stable under restriction to each $\{(i,g):g^{-1}\mathrm{lab}(i)=v\}$ is some $\bigoplus W$.
\item An element mapping an edge $\{v,w\}$ of a tree to itself fixes $v$ and $w$. Let $M$ be an incidence operator,
give an input $j$ the position $\mathrm{pos}(j)=\mathrm{loc}(j)$, respectively $\{e_j^-,e_j^+\}$, and take coordinates
as in (a) for $\mathrm{pos}$, with stabilisers $H_a$, and for $\mathrm{row}$, with stabilisers $H_b$. Then $(Mx)_p=0$
whenever $x$ vanishes at the inputs $(j,g)$ with $\Stab G{g^{-1}\mathrm{pos}(j)}$ contained in the stabiliser of the
vertex of $p$. For $u\in G$ let $M^u_{ab}\colon\ltwo{J_a\times H_b}\to\ltwo{J_b\times H_b}$ place $x$ at the
coordinates $(e(a,i),t_a(i)uh)$ and read $Mx$ at $(e(b,j),t_b(j)h)$; if $M^u_{ab}\ne0$ then $u^{-1}H_au\subseteq H_b$.
Families $(W_a)$, $(Y_b)$ of closed right-invariant subspaces are \emph{carried} by $M$ if every $M^u_{ab}$ with
$u^{-1}H_au\subseteq H_b$ maps the space induced from $W_a$ along $h\mapsto u^{-1}hu$ into $Y_b$. Carried families
satisfy $M(\bigoplus W)\subseteq\bigoplus Y$ and $\dimG G(\ran M)\le N-\sum_a\dimG{H_a}(W_a)+\sum_b\dimG{H_b}(Y_b)$,
with equality for some carried families.
\item If $M=\conv L$ with $L$ over $k[G]$, every $M^u_{ab}$ is $\conv{L^u_{ab}}$ for a matrix $L^u_{ab}$ over $k[H_b]$,
and for each $a,b$ and every such family of matrices $(L^u_{ab})_{u\in G}$ there is a finite $S_{ab}\subseteq G$ with
$\bigl(t_b(j)^{-1}L_{e(b,j)e(a,i)}t_a(i)\bigr)_{j,i}=\sum_{u\in S_{ab}}L^u_{ab}\,u^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose orbit representatives and transporters. (b) The right translates of the fibres $e(a,\cdot)\times
t_a(\cdot)H_a$ split $\ltwo{\iota\times G}$ orthogonally and $\proj{\bigoplus W}$ acts on them as $\proj{W_a}$; for $X$
take $W_a$ the restrictions of $X$ at $g=1$.

(c) If $g\{v,w\}=\{v,w\}$ and $gv=w$, then $g$ would be an inversion; so the stabiliser of the position of an input
incident to $p$ fixes the vertex of $p$, which gives the vanishing condition, and at the inputs placed by $M^u_{ab}$ it
gives the inclusion. Let $(W_a)$, $(Y_b)$ be carried and $x\in\bigoplus W$. As $M$ commutes with right translations and
$\bigoplus W$ is right-invariant, it suffices that the restriction of $Mx$ to the outputs $(e(b,j),t_b(j)h)$, $h\in H_b$,
lies in $Y_b$; all these outputs have the vertex $r_b$. Write $x$ as the norm-convergent sum of its restrictions $x_v$ to
the fibres $\{(j,g):g^{-1}\mathrm{pos}(j)=v\}$, each in $\bigoplus W$, since at the coordinates $(e(a,i),t_a(i)hg)$, $h\in H_a$, of (b) the fibre condition reads $g^{-1}r_a=v$ and does not depend on $(i,h)$. If $\Stab Gv\not\subseteq H_b$, the
vanishing condition shows that $Mx_v$ is $0$ at these outputs. Otherwise pick $(e(a,i),g)$ in the fibre and put
$u=t_a(i)^{-1}g$, so that $v=u^{-1}r_a$ and $u^{-1}H_au=\Stab Gv\subseteq H_b$. Every coordinate $(e(a,i'),g')$ of the
fibre has $g'\in t_a(i')H_au\subseteq t_a(i')uH_b$, so $x_v$ is placed by $M^u_{ab}$ from a vector of the space induced
from $W_a$ along $h\mapsto u^{-1}hu$, and the restriction of $Mx_v$ lies in $Y_b$ because the families are carried.
Summing over the fibres in the closed space $Y_b$ gives $M(\bigoplus W)\subseteq\bigoplus Y$. By
\eqref{eq:tree-nullity} for $D=\bigoplus W$,
\[
\dimG G(\ran M)=N-\dimG G(\ker M)\le N-\dimG G(\ker M\cap D)=N-\dimG G(D)+\dimG G(\cl{MD})
\le N-\textstyle\sum_a\dimG{H_a}(W_a)+\sum_b\dimG{H_b}(Y_b),
\]
and by (b), $D_M$, $Y_M$ of \cref{prop:least-pair} are $\bigoplus W$, $\bigoplus Y$ for carried families attaining it.

(d) The part of
$t_b(j)^{-1}L_{e(b,j)e(a,i)}t_a(i)$ on the coset $H_bu^{-1}$ is $L^u_{ab}u^{-1}$, with coefficients in $k$.
\end{proof}

For finite $\iota$ and closed right-invariant $X,Y\subseteq\ltwo{\iota\times G}$ put
$\dist(X,Y)=\dimG G(X)+\dimG G(Y)-2\dimG G(X\cap Y)$. The \emph{projected kernel} $\langle A|B\rangle$ of
$A\in\C[G]^{\rho\times\iota}$, $B\in\C[G]^{\rho\times\mu}$ is the closure of $\{x:\conv Ax+\conv By=0\text{ for some }y\}$;
$\Pk k(G;\iota)$ is the set of these with $A,B$ over $k[G]$ and $\rho,\mu$ in the universe of $\iota$, and $\Lk k(G;\iota)$
the set of closed right-invariant $X\subseteq\ltwo{\iota\times G}$ with $\inf_{Y\in\Pk k(G;\iota)}\dist(X,Y)=0$. Put $M_*X=\cl{\conv MX}$,
$M^*Y=\conv M^{-1}Y$, and for injective $\phi\colon G\to H$ let $\induce XH$ be the set of $y\in\ltwo{\iota\times H}$
with $(i,g)\mapsto y_{i,\phi(g)h}$ in $X$ for every $h\in H$.

\begin{lemma}\label{lem:completion}
Let $k\subseteq\C$ be a subfield and $\iota$ finite.
\begin{enumerate}[label=(\alph*)]
\item For $A,B$ over $\C[G]$, $\langle A|B\rangle=\conv A^{-1}\cl{\ran\conv B}$ and
$\dimG G\langle A|B\rangle=\card\iota-\vnr G([A\ B])+\vnr G(B)$.
\item $\Pk k(G;\iota)$ contains $0$ and $\ltwo{\iota\times G}$ and is closed under $\cap$, $\vee$, $M_*$, $M^*$ for $M$
over $k[G]$, and $X\mapsto\induce XH$ maps $\Pk k(G;\iota)$ into $\Pk k(H;\iota)$ for injective $\phi$;
$\Lk k(G;\iota)\supseteq\Pk k(G;\iota)$ is closed under $M_*$, $M^*$ and under joins and meets of arbitrary subsets, so
it is a complete lattice with the order and binary operations of closed subspaces, and $X\mapsto\induce XH$ maps it
into $\Lk k(H;\iota)$. For closed right-invariant $X,Y,Z$,
\[
\dist(X\cap Z,Y\cap Z)\le\dist(X,Y),\quad\dist(X\vee Z,Y\vee Z)\le\dist(X,Y),\quad
\dist(M_*X,M_*Y)\le\dist(X,Y),\quad\dist(M^*X,M^*Y)\le\dist(X,Y),
\]
and $\dist(\induce XH,\induce YH)=\dist(X,Y)$.
\item If $\De eG$ holds for some $e>0$, then $\Lk k(G;\iota)=\Pk k(G;\iota)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \Cref{eq:tree-nullity} for the projection to $x$ on $\ker\conv{[A\ B]}$, with kernel $0\oplus\ker\conv B$ there,
gives the dimension. For $T$ commuting with right translations, \cref{lem:facts}\ref{facts:nullity} for
$\proj{Y^\perp}T$ on $X$ gives
\begin{equation}\label{eq:tree-pair}
\dimG G(X\cap T^{-1}Y)+\dimG G(Y\vee\cl{TX})=\dimG G(X)+\dimG G(Y);
\end{equation}
for $T=\conv A$, $X$ the whole space and $Y=\cl{\ran\conv B}$ the inclusion $\subseteq$ is one of equal dimensions,
hence an equality by \cref{lem:facts}\ref{facts:lattice}.

(b) By (a), meets, $M^*$, $M_*$ and induction of projected kernels are the projected kernels of the stacked system, of
$(AM,B)$, of the system $x+\conv Mx'=0=\conv Ax'+\conv By$ in the unknowns $x',y$, and of $(\phi A,\phi B)$, and
$X\vee Y=(1\ 1)_*((1\ 0)^*X\cap(0\ 1)^*Y)$. Each map $f$ among $X\mapsto X\cap Z$, $X\vee Z$, $M_*X$, $M^*X$ is monotone and
has $\dimG G(f(Y))-\dimG G(f(X))\le\dimG G(Y)-\dimG G(X)$ for $X\subseteq Y$: for $\cap Z$ and $\vee Z$ by modularity,
for $M_*$ and $M^*$ by \eqref{eq:tree-pair} with $Y=0$, respectively with $X$ the whole space. As
$f(X\cap Y)\subseteq f(X)\cap f(Y)$,
\[
\dist(f(X),f(Y))\le\bigl(\dimG G(X)-\dimG G(X\cap Y)\bigr)+\bigl(\dimG G(Y)-\dimG G(X\cap Y)\bigr)=\dist(X,Y),
\]
and induction preserves dimensions and meets. By modularity $\dist$ satisfies the triangle inequality. So if
$\dist(X,X')<\epsilon$ and $\dist(Y,Y')<\epsilon$ with $X',Y'\in\Pk k(G;\iota)$, then
$\dist(X\cap Y,X'\cap Y')\le\dist(X\cap Y,X'\cap Y)+\dist(X'\cap Y,X'\cap Y')<2\epsilon$, and likewise for $\vee$; the
unary operations and induction pass to $\Lk k(G;\iota)$ directly. For a subset of $\Lk k(G;\iota)$, the join $Z$ of an
increasing sequence of finite joins with dimensions tending to their supremum lies in $\Lk k(G;\iota)$, by the limit of
\cref{lem:facts}\ref{facts:lattice}, and contains every member $X$, as $\dimG G(X\vee Z)\le\dimG G(Z)$; meets are dual.

(c) Dimensions of members of $\Pk k(G;\iota)$ and of their meets lie in $e^{-1}\Z$, so distinct members are at distance at
least $1/e$. For $X\in\Lk k(G;\iota)$ choose $Y\in\Pk k(G;\iota)$ at distance strictly less than $1/(2e)$. If
$\dist(X,Y)>0$, a member $Z$ at distance less than $\min\{1/(2e),\dist(X,Y)\}$ from $X$ differs from $Y$ and has
$\dist(Y,Z)<1/e$, which is impossible; so $\dist(X,Y)=0$ and $X=Y\in\Pk k(G;\iota)$ by \cref{lem:facts}\ref{facts:lattice}.
\end{proof}

\begin{proposition}\label{prop:selection}
Let $k\subseteq\C$ be a subfield, $\iota$ finite, $W\subseteq\ltwo{\iota\times G}$ closed right-invariant, $t\in\R$, and
$o_t(X)=\dimG G(W\cap X)-t\dimG G(X)$. There is $\Sel tW\in\Lk k(G;\iota)$ maximising $o_t$ on $\Lk k(G;\iota)$ and
containing every maximiser in $\Lk k(G;\iota)$. Moreover:
\begin{enumerate}[label=(\alph*)]
\item $\Sel tW\subseteq\Sel sW$ for $s\le t$;
\item if $M\in k[G]^{\kappa\times\iota}$ and $V\subseteq\ltwo{\kappa\times G}$ is closed right-invariant with
$\conv MW\subseteq V$, then $\conv M\Sel tW\subseteq\Sel tV$;
\item for $n\ge1$, $\frac1n\sum_{j<n}\dimG G(\Sel{(j+1)/n}W)\le\dimG G(W)\le\frac1n\sum_{j<n}\dimG G(\Sel{j/n}W)$, and the
right-hand side tends to $\dimG G(W)$; the right-hand side minus the left-hand side equals
$\bigl(\dimG G(\Sel0W)-\dimG G(\Sel1W)\bigr)/n$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\phi(X)=\dimG G(W\cap X)$; \cref{lem:facts}\ref{facts:lattice} holds on $\Lk k(G;\iota)$ by
\cref{lem:completion}(b). The function $\phi$ is monotone, has $\phi(Y)-\phi(X)\le\dimG G(Y)-\dimG G(X)$ for
$X\subseteq Y$, and is supermodular, $\phi(X)+\phi(Y)\le\phi(X\vee Y)+\phi(X\cap Y)$, since
$(W\cap X)\vee(W\cap Y)\subseteq W\cap(X\vee Y)$. So $o_t$ is bounded and supermodular, and the deficit
$\sigma-o_t$, $\sigma=\sup o_t$, is subadditive under joins. Choose $Z_j$ of deficit below $2^{-j}$; by induction the
join of $Z_m,\dots,Z_{m+n}$ has deficit at most $2^{1-m}-2^{-m-n}$, and by the monotone limits (which pass to $\phi$
through the bound on $\phi(Y)-\phi(X)$) the join $U_m$ of all $Z_j$, $j\ge m$, has deficit at most $2^{1-m}$; the
decreasing meet of the $U_m$ is a maximiser. Maximisers are closed under finite joins, as
$o_t(X\vee Y)\ge o_t(X)+o_t(Y)-o_t(X\cap Y)$, and under increasing joins; let $\Sel tW$ be the join of maximisers with
dimensions tending to their supremum. For a maximiser $X$, $X\vee\Sel tW$ is a maximiser of dimension at most
$\dimG G(\Sel tW)$, so $X\subseteq\Sel tW$.

(a) For $X=\Sel sW$, $Y=\Sel tW$: supermodularity of $o_s$, $o_t(X\cap Y)\le o_t(Y)$ and
$(t-s)\dimG G(X\cap Y)\le(t-s)\dimG G(Y)$ give $o_s(X)\le o_s(X\vee Y)$, so $Y\subseteq X$.

(b) Let $X=\Sel tW$, $Y=\Sel tV$, $T=\conv M$, $X'=X\cap T^{-1}Y$, $Y'=Y\vee\cl{TX}$, with
$X,X'\in\Lk k(G;\iota)$ and $Y,Y'\in\Lk k(G;\kappa)$ by \cref{lem:completion}(b). By
\eqref{eq:tree-pair}, $\dimG G(X')+\dimG G(Y')=\dimG G(X)+\dimG G(Y)$. With $U=W\cap X$ and $B=\cl{TU}\subseteq V\cap\cl{TX}$,
\eqref{eq:tree-pair} for $U,Y$ and modularity for $Y,B$ and for $V\cap Y,B$ give
$\dimG G(W\cap X)+\dimG G(V\cap Y)\le\dimG G(W\cap X')+\dimG G(V\cap Y')$, hence
$o_t(X)+o^V_t(Y)\le o_t(X')+o^V_t(Y')$, where $o^V_t$ is the objective of $V$. As $o_t(X')\le o_t(X)$, $Y'$
maximises $o^V_t$, so $\cl{TX}\subseteq Y$.

(c) With $a(t)=o_t(\Sel tW)$, maximality of each greatest maximiser against the other gives
$(t-s)\dimG G(\Sel tW)\le a(s)-a(t)\le(t-s)\dimG G(\Sel sW)$ for $s<t$, while $a(0)=\dimG G(W)$ and $a(1)=0$ by the bound
on $\phi(Y)-\phi(X)$. Telescoping over $s=j/n$, $t=(j+1)/n$ gives the inequalities, and the two sums telescope to
$\dimG G(\Sel0W)-\dimG G(\Sel1W)\le\card\iota$.
\end{proof}

\section{Descent to an edge subgroup and the proof of \texorpdfstring{\cref{thm:A}}{Theorem A}}\label{sec:descent}


For a ring $R$, a Sylvester matrix rank $p$ on $R$ and matrices $A\in R^{\iota\times\kappa}$,
$B\in R^{\iota\times\mu}$ over finite sets, write $\len p{A,B}$ for the length of the projected
system $\exists y\colon Ax+By=0$. For a second system $Cx+Dz=0$ with
$C\in R^{\alpha\times\kappa}$, $D\in R^{\alpha\times\beta}$ put
$\len p{A,B;C,D}=\len p{\binom AC,\left(\begin{smallmatrix}B&0\\0&D\end{smallmatrix}\right)}$, the
length of the intersection of the two systems. By the definition of length and $p(B\oplus D)=p(B)+p(D)$ (\cref{def:rank}),
\begin{equation}\label{eq:length-intersection}
\len p{A,B;C,D}=\card\kappa-p\begin{pmatrix}A&B&0\\C&0&D\end{pmatrix}+p(B)+p(D).
\end{equation}
In \cref{prop:two-copies} the index sets are finite sets of the smallest universe and $S,T,R$ lie in one universe $u$.

\subsection{Two compatible copies}\label{subsec:descent-copies}

\begin{proposition}\label{prop:two-copies}
Let $f\colon S\to T$ be a ring homomorphism and let $p,q$ be Sylvester matrix ranks on $S,T$ with
$q(fA)=p(A)$ for all matrices $A$ over $S$.
\begin{enumerate}[label=(\alph*)]
\item There are a ring $U$ in the universe $u+1$, a Sylvester matrix rank $r$ on $U$ and ring
homomorphisms $g,h\colon T\to U$ with $gf=hf$ and $r(gX)=q(X)=r(hX)$ for all matrices $X$ over $T$,
such that for all $A\in T^{\iota\times\kappa}$ and $B\in T^{\iota\times\mu}$ the number
$d=\len r{gA,gB;hA,hB}$ satisfies
\begin{equation}\label{eq:double-sup}
d=\sup\bigl\{\,2\len q{fC,fD;A,B}-\len p{C,D}\ :\ C\in S^{\alpha\times\kappa},\ D\in S^{\alpha\times\beta}\,\bigr\},
\end{equation}
the least upper bound of this set, and such that $d\le\len s{aA,aB;bA,bB}$ for every ring $V$ (in
any universe), every Sylvester matrix rank $s$ on $V$ and all ring homomorphisms $a,b\colon T\to V$
with $af=bf$ and $s(aX)=q(X)=s(bX)$ for all $X$.
\item Let $a,b\colon T\to R$ be ring homomorphisms with $af=bf$ such that $a(T)\cup b(T)$ generates
$R$ as a ring and such that for every ring $U$ in the universe $u+1$ and all ring homomorphisms
$g,h\colon T\to U$ with $gf=hf$ there is a ring homomorphism $L\colon R\to U$ with $La=g$ and
$Lb=h$. Then for every Sylvester matrix rank $q$ on $T$ there is a Sylvester matrix rank $r$ on $R$
with $r(aX)=q(X)=r(bX)$ for all $X$ such that $s(Y)\le r(Y)$ for every matrix $Y$ over $R$ and
every Sylvester matrix rank $s$ on $R$ with $s(aX)=q(X)=s(bX)$ for all $X$.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode
\paragraph{A triangular rank.} Let $\Lambda$ be the ring of quadruples
$x=(x_S,x_T,x_0,x_1)\in S\times T\times T\times T$ with componentwise addition and the product
$(xy)_S=x_Sy_S$, $(xy)_T=x_Ty_T$, $(xy)_i=x_Ty_i+x_if(y_S)$ for $i=0,1$. We retain $x_S$ and $x_T$
as coordinates and represent the two arrow components by the triangular matrices
$\left(\begin{smallmatrix}x_T&x_i\\0&f(x_S)\end{smallmatrix}\right)$, $i=0,1$, whose products give the
rule for $(xy)_i$; the coordinate $x_S$ is needed because $f$ need not be injective. For
$X\in\Lambda^{\mu\times\kappa}$ a \emph{bound} is a pair of systems, $P$
over $S$ in $\kappa$ variables and $Q$ over $T$ in $\mu$ variables, such that $X_Sx=0$ on $P$, $Q$
contains $X_Tx$ for every $x$, and $X_i$ maps $P$ (read over $T$ along $f$) into $Q$, all on every
test module. Its cost is $\card\kappa-\len pP+\len qQ$, and $v(X)$ is the infimum of the costs.
By $(XY)_i=X_TY_i+X_if(Y_S)$, pulling $P$ back along $Y_S$ and keeping $Q$ gives
$v(XY)\le v(X)$, and keeping $P$ and pushing $Q$ forward along $X_T$ gives $v(XY)\le v(Y)$. For
$\left(\begin{smallmatrix}X&Z\\0&Y\end{smallmatrix}\right)$, the fibre of a bound over second
coordinate zero and its projection to the second coordinates bound $X$ and $Y$, with costs adding
up by the length calculus in the proof of \cref{lem:realization}; products of bounds give
additivity on direct sums. A bound satisfies $\len pP\le\card\kappa-p(X_S)$ and
$\len qQ\ge q(X_T)$, so $v(X)\ge p(X_S)+q(X_T)$, with equality when $X_0=X_1=0$ (take the kernel
and the image). Hence $v(I_1)=2$, and $r_\Lambda=v/2$ is a Sylvester matrix rank.

\paragraph{Corners and copies.} Let $E$, $\phi\colon\Lambda\to E$ and the rank $\rho$ on $E$ be given by
\cref{lem:realization} for $r_\Lambda$, so that $\rho\circ\phi=r_\Lambda$. Let $e,w,\alpha_i\in E$ be the images of $(1,0,0,0)$, $(0,1,0,0)$ and of the arrow with $x_i=1$, other
entries $0$. Then $\rho(e)=\rho(w)=1/2$, and $\rho(\alpha_i)=1/2$ because a bound has
$Q\supseteq\alpha_iP$, so $\len qQ\ge\len pP$ and the cost is at least $1$. In $\Lambda$ the arrow is
fixed by $(0,1,0,0)$ on the left and by $(1,0,0,0)$ on the right, so the last assertion of \cref{lem:realization} gives $\beta_i$ with
$\alpha_i\beta_i=w$ and $\beta_i\alpha_i=e$; replacing $\beta_i$ by $e\beta_iw$ keeps both identities,
so we may assume $\beta_i=e\beta_iw$. Put $U=eEe$, $r=2\rho$ and
$g,h\colon t\mapsto\beta_i(0,t,0,0)\alpha_i$ for $i=0,1$; conjugation by the inverse pair gives
$r(gX)=q(X)=r(hX)$, and $(0,f(s),0,0)\alpha_i=\alpha_i(s,0,0,0)$ gives $gf=hf$.

\paragraph{The two copies of one system.} Multiplying the rows of the two copies on the left by
$\alpha_0$, $\alpha_1$ and their private columns on the right by $\beta_0$, $\beta_1$ identifies the
stack $\left(\begin{smallmatrix}gA&gB&0\\hA&0&hB\end{smallmatrix}\right)$ with the image of the matrix
$X_{A,B}$ over $\Lambda$ with rows $\iota\sqcup\iota$ and columns $\kappa\sqcup\mu\sqcup\mu$ whose edge
component is $0$, whose vertex component is, after reindexing,
\[
\begin{bmatrix}0_{2\card\iota\times\card\kappa}&B\oplus B\end{bmatrix},
\]
and whose two arrow components are $\binom A0$ and $\binom0A$, supported on the shared columns
$\kappa$. So $r$ of the stack is $v(X_{A,B})$, and \eqref{eq:length-intersection} with
$r(gB)=r(hB)=q(B)$ gives $d=\card\kappa-v(X_{A,B})+2q(B)$.

For a ring $V$, a rank $s$ and $a,b$ as in (a), and for $C,D$ over $S$, let $X_a$, $X_b$ be the
systems $aA,aB$ and $bA,bB$, and $W$ the common system $afC,afD=bfC,bfD$. Modularity of length gives
$\len s{W\cap X_a}+\len s{W\cap X_b}\le\len sW+\len s{X_a\cap X_b}$, and the compatibility of $a,b$
with $q$ and of $q$ with $p$ turns this into
\begin{equation}\label{eq:descent-star}
2\len q{fC,fD;A,B}-\len p{C,D}\le\len s{aA,aB;bA,bB}.
\end{equation}
With $(V,s,a,b)=(U,r,g,h)$ every element of the set in \eqref{eq:double-sup} is at most $d$.

Conversely let $t$ be an upper bound of that set and $(P,Q)$ a bound of $X_{A,B}$, with
$\card\kappa+2\card\mu$ input variables. Let $Y$ be the projection of $P$ to the shared variables; it is
the projected system of some $C,D$ over $S$, and $\len pP\le\len pY+2\card\mu$. The output $Q$ contains
$(Bx,By)$ for all $x,y$ and $(Ax,0)$, $(0,Ax)$ for $x$ in $fY$, the system $Y$ read over $T$ along $f$.
Hence $Q$ contains two independent copies of $\ran B+A(fY)$, each of length
$\len q{fY}+q(B)-\len q{fY\cap X}$ with $X$ the system $A,B$, and $\len q{fY}=\len pY$. So the cost of
$(P,Q)$ satisfies
\[
\card\kappa+2\card\mu-\len pP+\len qQ\ge\card\kappa+2q(B)-\bigl(2\len q{fY\cap X}-\len pY\bigr)
\ge\card\kappa+2q(B)-t,
\]
hence $v(X_{A,B})\ge\card\kappa+2q(B)-t$ and $d\le t$. This proves \eqref{eq:double-sup}, and with
$t=\len s{aA,aB;bA,bB}$, an upper bound by \eqref{eq:descent-star}, the last assertion of (a).

\paragraph{Greatest rank.} In (b) let $p$ be the rank $A\mapsto q(fA)$ on $S$, take $(U,r,g,h)$ from (a),
let $L$ lift $(g,h)$ and put $r_R=r\circ L$, which is compatible on both copies. Let $s$ be a Sylvester
matrix rank on $R$ with $s(aX)=q(X)=s(bX)$ for all $X$.

First we reduce to stacks. Let $\Sigma=a(T)\cup b(T)$, and let $\mathcal V$ be the family of sets
$V\supseteq\Sigma$ such that for every matrix $M$ with entries in $V$ there are a matrix $X$ with
entries in $\Sigma$ and $n\in\N$ with $\sigma(X)=\sigma(M)+n$ for every Sylvester matrix rank $\sigma$
on $R$. Then $\Sigma\in\mathcal V$. If $V\in\mathcal V$ and $x,y,z\in V$, then
$V\cup\{x-yz\}\in\mathcal V$: let $M$ have entries in $V\cup\{x-yz\}$, let $\Omega$ be the set of
positions where the entry is $x-yz$, let $A$ be $M$ with these entries replaced by $x$, and let
$Y'$, $Z'$ be the matrices with entries $y$ at the places $(i,(i,j))$ and $z$ at the places
$((i,j),j)$ for $(i,j)\in\Omega$ and $0$ elsewhere; then $M=A-Y'Z'$ is the Schur complement of the
identity block in $N=\left(\begin{smallmatrix}A&Y'\\Z'&I_\Omega\end{smallmatrix}\right)$, so
$\sigma(N)=\sigma(M)+\card\Omega$ for every $\sigma$, and $N$ has entries in $V$. Call $x\in R$
reachable if every $V\in\mathcal V$ lies in some $V'\in\mathcal V$ containing $x$. Elements of $\Sigma$
are reachable, and if $x,y,z$ are reachable, so is $x-yz$, by enlarging a given $V$ three times and
then adding $x-yz$. As $0,1\in\Sigma$, the reachable elements form a subring containing $\Sigma$, which
is $R$. Hence every matrix $M$ over $R$ has $X$ with entries in $\Sigma$ and $n$ as above. Write
$X=a(C')-b(D')$ entrywise, with $a(c)=a(c)-b(0)$ and $b(c)=a(0)-b(-c)$. Then
$\left(\begin{smallmatrix}a(C')&I\\b(D')&I\end{smallmatrix}\right)=\binom{aC}{bD}$ with $C=[C'\ I]$ and
$D=[D'\ I]$, and subtracting its second block row from its first shows that its $\sigma$-rank is
$\sigma(X)$ plus the number of rows of $X$, for every $\sigma$. So it suffices to prove
$s\binom{aC}{bD}\le r_R\binom{aC}{bD}$ for matrices $C,D$ over $T$ with the same columns $\kappa$.

Here $r_R\binom{aC}{bD}$ is $v$ of the matrix over $\Lambda$ with the arrow components $\binom C0$ and
$\binom0D$ and all other components $0$, as in the identification of the two copies above. For a bound
$(P,Q)$ of it, the first arrow maps $P$ into the fibre of $Q$ over second block zero and the second
arrow maps $P$ into the projection of $Q$ to the second block. In $s$ the stack therefore maps $P$,
read along $af=bf$, into the product of these two systems, whose length is at most $\len qQ$, while
$P$ keeps its length $\len pP$; so $s\binom{aC}{bD}\le\card\kappa-\len pP+\len qQ$, and $s\le r_R$.
\end{proof}

A greatest compatible rank on a coproduct over an arbitrary ring, with a supremum formula for the
nullity of stacks of factor blocks, is stated by Yin \cite[lines 14--58]{yin0982v1}.

\subsection{Reflection into the edge group}\label{subsec:descent-reflection}

For injective $i\colon H\to G$ let $\dbl=G*_HG$, with inclusions $\iota_0,\iota_1\colon G\to\dbl$. For a closed
right-invariant $X\subseteq\ltwo{\kappa\times G}$ write $X_j$ for its induced subspace along
$\iota_j$, and $W^G$ for the induced subspace along $i$ of $W\subseteq\ltwo{\kappa\times H}$
(\cref{lem:completion}).

\begin{lemma}\label{lem:reflection}
Let $k\subseteq\C$ be a subfield and $J\le\iota_0(G)$ a subgroup such that $\tauk k$ on $k[\dbl]$ is
relatively maximal over $J$, and let $\kappa$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item For every $X\in\Lk k(G;\kappa)$, the greatest lower bound of
$\{\dist(X,Y^G):Y\in\Pk k(H;\kappa)\}$ is $\dimG G(X)-\dimG\dbl(X_0\cap X_1)$.
\item A closed right-invariant $W\subseteq\ltwo{\kappa\times H}$ satisfies $W^G\in\Lk k(G;\kappa)$ if and
only if $W\in\Lk k(H;\kappa)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $e(X)=\dimG G(X)-\dimG\dbl(X_0\cap X_1)$; since induction preserves dimension,
$2e(X)=\dist(X_0,X_1)$, so the triangle inequality gives $e(X)-e(X')\le\dist(X,X')$. For
$Y$ over $H$ the copies of $Y^G$ coincide, as $\iota_0i=\iota_1i$, so $e(Y^G)=0$ and
$e(X)\le\dist(X,Y^G)$: $e(X)$ is a lower bound.

Let $X$ be the closed projection of $\{x:\exists y,\ Ax+By=0\}$ for $A,B$ over $k[G]$. Put $p=\tauk k$
on $k[H]$ and $q=\tauk k$ on $k[G]$, compatible by \cref{lem:facts}\ref{facts:injective}. The two
copies $k[G]\to k[\dbl]$ agree on $k[H]$, generate $k[\dbl]$, and every pair of homomorphisms from
$k[G]$ agreeing on $k[H]$ factors through $k[\dbl]$; \cref{prop:two-copies}(b) gives a greatest
compatible rank $r$ on $k[\dbl]$. Its intersection length for the copies of $A,B$ is $d$ of
\eqref{eq:double-sup}: at least $d$ by \cref{prop:two-copies}(a), and at most the length for
$r_U\circ L\le r$, where $L$ lifts $(g,h)$ of (a), as by \eqref{eq:length-intersection} each length is
$\card\kappa$ minus the stack rank plus $2\tauk k(B)$. Now $\tauk k$ on $\dbl$ is compatible
(\cref{lem:facts}\ref{facts:injective}), so $\tauk k\le r$, and both restrict to $\tauk k$ of $G$ on
$J\le\iota_0(G)$; relative maximality gives $r=\tauk k$. By \cref{lem:completion}(a), lengths in
$\tauk k$ are dimensions of the spaces $\langle A|B\rangle$, which turn intersections of systems into
intersections and copies into induced spaces, so $d=\dimG\dbl(X_0\cap X_1)$, and the element of
\eqref{eq:double-sup} for the projection $Y$ of $Cx+Dz=0$ is
$2\dimG G(X\cap Y^G)-\dimG H(Y)=\dimG G(X)-\dist(X,Y^G)$. If $\dist(X,Y^G)\ge e(X)+\epsilon$ for all
$Y\in\Pk k(H;\kappa)$, the least upper bound property would give $d\le d-\epsilon$. For
$X\in\Lk k(G;\kappa)$ approximate by a projected $X'$ within $\epsilon/3$ and use both Lipschitz bounds.
This proves (a).

For (b), if $W\in\Lk k(H;\kappa)$ then $W^G\in\Lk k(G;\kappa)$ by \cref{lem:completion}. Conversely (a)
applied to $X=W^G$, where $e(W^G)=0$, gives $Y\in\Pk k(H;\kappa)$ with $\dist(W^G,Y^G)<\epsilon$, and
$\dist(W^G,Y^G)=\dist(W,Y)$.
\end{proof}

\subsection{Induction of the greatest choice}\label{subsec:descent-induction}

For a subfield $k\subseteq\C$ and a group $G$, $\Pre k(G)$ means: for every group $F$ and every
homomorphism $f\colon F\to G$ with locally indicable kernel, $\tauk k$ is maximal on $k[F]$. For
$H\le G$, \emph{selection over $k$ commutes with induction from $H$} if for every group $K$, every
injective homomorphism $i\colon K\to G$ with $i(K)=H$, every finite set $\kappa$ in the universe of $G$, every closed
right-invariant $X\subseteq\ltwo{\kappa\times K}$ and every $t\in\R$,
$\Sel t{(\induce XG)}=\induce{(\Sel tX)}G$, with $\Sel t{}$ the greatest maximiser of
\cref{prop:selection} over $k$.

\begin{lemma}\label{lem:induction-selection}
Let $k\subseteq\C$ be a subfield and $G$ a group with $\Pre k(G)$. Then selection over $k$ commutes
with induction from every subgroup of $G$.
\end{lemma}

\begin{proof}\leavevmode
\paragraph{Kernels.} If $\ker f$ and $Q$ are locally indicable for $f\colon G\to Q$, so is $G$: a nontrivial finitely
generated subgroup maps onto $\Z$ through its image if that is nontrivial, and lies in $\ker f$
otherwise. Hence $\Pre k$ passes along maps with locally indicable kernel. Let $E=\Z^G\rtimes G$, with
$(ga)(x)=a(g^{-1}x)$, projection $\pi$ and section $j(g)=(0,g)$. An element $a\ne0$ of a nontrivial
finitely generated subgroup of $\ker\pi$ has $a(x)\ne0$ for some $x$, and evaluation at $x$ maps the
subgroup onto a copy of $\Z$; so $\Pre k(E)$ holds. For $K\le E$ let $\phi\colon\dbl=E*_KE\to E$ be the
fold. With $\Free$ the free group on $E/K$, on which $E$ acts by $x\cdot\ell_{yK}=\ell_{xyK}$, the maps
$x\mapsto(1,x)$ and $x\mapsto(\ell_K\ell_{xK}^{-1},x)$ into $\Free\rtimes E$ agree on $K$ and define
$\theta\colon\dbl\to\Free\rtimes E$ with second component $\phi$. The map $\epsilon\colon\Free\to\dbl$,
$\ell_{xK}\mapsto\iota_0(x)\iota_1(x)^{-1}$, is well defined, and checking on both copies gives
$\epsilon(x\cdot w)=\iota_0(x)\,y\,\iota_0(x\phi(y))^{-1}$ for $\theta(y)=(w,\phi(y))$. At $x=1$ this
shows that $\theta$ is injective on all of $\dbl$: $\theta(y)=(1,1)$ gives $w=1$ and $\phi(y)=1$, hence
$y=\epsilon(1)=1$. In particular $\ker\phi$ embeds in $\Free$, which is locally indicable since its
subgroups are free and a basis coordinate maps onto $\Z$. So $\tauk k$ is maximal, hence relatively
maximal over $1$, on $k[\dbl]$.

\paragraph{Support.} For $n\ne0$ and $b\colon G\to\Z$, $\psi(a,g)=(na+b-gb,g)$ is an injective
endomorphism of $E$ fixing $(0,g)$ when $gb=b$. Let $i\colon K'\to G$ be injective with image $H$,
$K=ji(K')$ and $x=(a,g)\notin K$. If $a(y)\ne0$, take $b=0$, $n=\abs{a(y)}+1$; if $a=0$ and
$g\notin H$, take $n=2$, $b=\ind{\cdot\in H}$ and look at the coordinate $1$. Then $x\notin\psi(E)$
and $\psi$ fixes $K$. For $V=\induce WE$, induced along $ji$, the space induced from $\Sel tV$ along
$\psi$ lies in $\Lk k(E;\kappa)$ with the same objective and dimension, as $\psi$ fixes $V$, so it is
$\Sel tV$ by greatestness and \cref{lem:facts}\ref{facts:lattice}. Projections onto it of the
vectors $\delta_{c,1}$ vanish off $\psi(E)$, hence off $K$. A right-equivariant projection whose
identity columns are supported on $K$ preserves the summands on all right cosets of $K$, and on each
summand it is a translate of its restriction to $K$; consequently its range is induced. So
$\Sel tV=\induce ZE$ for the restriction $Z$ of $\Sel tV$ to $K'$, and $Z\in\Lk k(K';\kappa)$ by
\cref{lem:reflection}(b) with $J=1$.

\paragraph{Comparison.} If $Z\in\Lk k(K';\kappa)$ and $\induce ZE=\Sel t{(\induce WE)}$, then $Z=\Sel tW$:
induction preserves dimensions and intersections, so $Z$ and $\Sel tW$ have equal objectives, hence
$Z\le\Sel tW$, while $\induce{(\Sel tW)}E$ is a maximiser in $\Lk k(E;\kappa)$, hence lies in
$\induce ZE$, and $\Sel tW\le Z$. Since $\induce{(\induce ZG)}E=\Sel t{(\induce WE)}$
and $\induce ZG\in\Lk k(G;\kappa)$, the same comparison along $j$, applied to $\induce WG$, gives
$\Sel t{(\induce WG)}=\induce ZG=\induce{(\Sel tW)}G$.
\end{proof}

\subsection{Comparison at a tree and the proof of \texorpdfstring{\cref{thm:A}}{Theorem A}}\label{subsec:descent-tree}

For a Sylvester matrix rank $p$ on a ring $R$ and matrices $X\in R^{\alpha\times\kappa}$,
$D\in R^{\gamma\times\delta}$, $Y\in R^{\gamma\times\kappa}$ the \emph{relative rank} is
\[
p(X;D,Y)=p\begin{pmatrix}D&Y\\0&X\end{pmatrix}-p(D)-p(X),
\]
which is nonnegative by \cref{def:rank}.

\begin{lemma}\label{lem:relative-rank}
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a Sylvester matrix rank on a ring $R$, let $\mathcal A$, $\mathcal B$ be finite sets
and $J_a$ ($a\in\mathcal A$), $J_b$ ($b\in\mathcal B$) finite sets, and let $A_a\in R^{\iota_a\times J_a}$,
$B_a\in R^{\iota_a\times\mu_a}$, $E_b\in R^{\gamma_b\times J_b}$ and $D_b\in R^{\gamma_b\times\delta_b}$
over finite sets. Let $N$, with rows $\bigsqcup_bJ_b$ and columns $J=\bigsqcup_aJ_a$, be the sum over
a finite set $\Theta$ of the matrices that carry $M_\theta\in R^{J_{b(\theta)}\times J_{a(\theta)}}$ in
the block $(b(\theta),a(\theta))$ and vanish elsewhere. Then
\[
p(N)\le\card J-\sum_a\len p{A_a,B_a}+\sum_b\len p{E_b,D_b}
+\sum_{\theta\in\Theta}p\bigl([A_{a(\theta)}\ B_{a(\theta)}];D_{b(\theta)},[E_{b(\theta)}M_\theta\ 0]\bigr).
\]
\item Let $k\subseteq\C$ be a subfield, let $G$ act on sets $V$ and $V'$, let $\mathrm{lab}\colon\iota\to V$
and $\mathrm{row}\colon\rho\to V'$ with $\iota,\rho$ finite, and take coordinates as in
\cref{lem:orbit-coordinates}(a) for both, with stabilisers $H_a$, $H_b$, bijections $e$ and
transporters $t_a(i)$, $t_b(j)$. Let $M\in k[G]^{\rho\times\iota}$ be such that $(\conv Mx)_{(j,g)}=0$
whenever $x$ vanishes at every $(i,h)$ with
$\Stab G{h^{-1}\mathrm{lab}(i)}\subseteq\Stab G{g^{-1}\mathrm{row}(j)}$, for $u\in G$ let
$M^u_{ab}\colon\ltwo{J_a\times H_b}\to\ltwo{J_b\times H_b}$ place $x$ at the coordinates
$(e(a,i),t_a(i)uh)$ and read $\conv Mx$ at $(e(b,j),t_b(j)h)$, and put
$M_{ab}=\bigl(t_b(j)^{-1}M_{e(b,j)e(a,i)}t_a(i)\bigr)_{j\in J_b,\,i\in J_a}$. Fix $a$, $b$, closed
right-invariant $W\subseteq\ltwo{J_a\times H_a}$ and $Y\subseteq\ltwo{J_b\times H_b}$ such that every
$M^u_{ab}$ with $u^{-1}H_au\subseteq H_b$ maps the space induced from $W$ along $h\mapsto u^{-1}hu$
into $Y$, and a Sylvester matrix rank $p$ on $k[G]$ with $p(A)=\tauk k(A)$ for all matrices $A$ over
$k[H_b]$. Then there is $c\in\N$ such that for all matrices $A,B$ over $k[H_a]$ and $E,D$ over $k[H_b]$,
with $J_a$ the columns of $A$ and $J_b$ those of $E$,
\[
p\bigl([A\ B];D,[EM_{ab}\ 0]\bigr)\le c\,\bigl(\dist(\langle A|B\rangle,W)+\dist(\langle E|D\rangle,Y)\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Two monotonicity properties come first. If $XP=QX'$ for matrices $P$, $Q$, then
$p(X';D,YP)\le p(X;D,Y)$: the matrix
$\left(\begin{smallmatrix}D&Y&0\\0&X&0\\0&0&X'\end{smallmatrix}\right)$ has rank
$p\left(\begin{smallmatrix}D&Y\\0&X\end{smallmatrix}\right)+p(X')$; adding its middle columns times
$P$ to its last ones and subtracting $Q$ times its last rows from its middle ones gives
$\left(\begin{smallmatrix}D&Y&YP\\0&X&0\\0&0&X'\end{smallmatrix}\right)$, which after a permutation is
block triangular with diagonal blocks $\left(\begin{smallmatrix}D&YP\\0&X'\end{smallmatrix}\right)$ and
$X$, so \cref{def:rank} gives the claim. Dually, if $PD=D'Q$, then $p(X;D',PY)\le p(X;D,Y)$. Since
relative ranks add on block diagonal matrices and $Y+Y'=\begin{bmatrix}I&I\end{bmatrix}
\left(\begin{smallmatrix}Y&0\\0&Y'\end{smallmatrix}\right)\binom II$, with
$(X\oplus X)\binom II=\binom II X$ and $\begin{bmatrix}I&I\end{bmatrix}(D\oplus D)=D\begin{bmatrix}I&I\end{bmatrix}$,
the relative rank is subadditive in its last argument.

(a) For $A\in R^{\iota\times\kappa}$, $B$, $E\in R^{\gamma\times\nu}$, $D$ and $M\in R^{\nu\times\kappa}$,
let $P$ be the system $A,B$ and $Q$ the system $E,D$. By \eqref{eq:length-intersection},
$p([A\ B];D,[EM\ 0])=\len pP-\len p{P\cap M^{-1}Q}$, and $P\cap M^{-1}Q$ is mapped by $M$ into $Q$ with
kernel inside that of $M$, so splitting its graph as image plus kernel
(\cref{lem:realization}) gives $\len p{P\cap M^{-1}Q}\le\card\kappa-p(M)+\len pQ$. Hence
\begin{equation}\label{eq:relative-rank-one}
p(M)\le\card\kappa-\len p{A,B}+\len p{E,D}+p([A\ B];D,[EM\ 0]).
\end{equation}
Apply \eqref{eq:relative-rank-one} to $N$ with the block diagonal matrices of the $A_a$, $B_a$, $E_b$, $D_b$, whose lengths add.
The last term is the relative rank of a sum over $\Theta$; by subadditivity it is at most the sum of
the relative ranks of the summands, and each summand is $I_{b(\theta)}M_\theta P_{a(\theta)}$ with the
inclusion $I_b$ of the block $b$ and the projection $P_a$ to the block $a$, which intertwine the block
diagonal matrices with $D_b$ and $[A_a\ B_a]$; the two monotonicity properties bound it by the term of
$\theta$.

(b) By \cref{lem:orbit-coordinates}(c),(d) every $M^u_{ab}$ is $\conv{L^u}$ for a matrix $L^u$ over
$k[H_b]$, and there is a finite $S\subseteq G$ with $M_{ab}=\sum_{u\in S}L^u\,u^{-1}$, where $u^{-1}$
stands for the scalar diagonal matrix. Put $c=\card S$. By subadditivity it suffices to bound each
$p([A\ B];D,[EL^uu^{-1}\ 0])$ by $\dist(\langle A|B\rangle,W)+\dist(\langle E|D\rangle,Y)$. If
$M^u_{ab}=0$, then $L^u=0$ and the term is $0$. Otherwise $u^{-1}H_au\subseteq H_b$: with $r_a$, $r_b$
the points of \cref{lem:orbit-coordinates}(a) for $\mathrm{lab}$ and $\mathrm{row}$, if some $t\in H_a$
had $v=u^{-1}tu\notin H_b$, then for $h,k\in H_b$ the input $(e(a,i),t_a(i)uk)$ has the point
$k^{-1}u^{-1}r_a$, whose stabiliser contains $k^{-1}vk\notin H_b$, while the output $(e(b,j),t_b(j)h)$ has
the point $h^{-1}r_b=r_b$ with stabiliser $H_b$, so the vanishing condition would give $M^u_{ab}=0$. Let $A',B'$ be the images of $A,B$ under $h\mapsto u^{-1}hu$, matrices
over $k[H_b]$; then $[A'\ B']\,u^{-1}=u^{-1}[A\ B]$, and monotonicity gives
$p([A\ B];D,[EL^uu^{-1}\ 0])\le p([A'\ B'];D,[EL^u\ 0])$. All matrices in the latter are over $k[H_b]$,
where $p$ agrees with $\tauk k$ and hence with $\vnr{H_b}$, and by \cref{lem:completion}(a) and
\eqref{eq:length-intersection} it equals $\dimG{H_b}(X)-\dimG{H_b}(X\cap\conv{L^u}^{-1}Z)$ for
$X=\langle A'|B'\rangle$, the space induced from $\langle A|B\rangle$ along $h\mapsto u^{-1}hu$, and
$Z=\langle E|D\rangle$. Let $W'$ be the space induced from $W$, so that $W'\subseteq\conv{L^u}^{-1}Y$.
Then $\dimG{H_b}(X)-\dimG{H_b}(X\cap W')\le\dist(X,W')$, and the estimates of
\cref{lem:completion}(b) for meets and inverse images give
$\dimG{H_b}(X\cap\conv{L^u}^{-1}Y)-\dimG{H_b}(X\cap\conv{L^u}^{-1}Z)\le\dist(Y,Z)$. As
$X\cap W'\subseteq X\cap\conv{L^u}^{-1}Y$, adding the two inequalities gives
$\dimG{H_b}(X)-\dimG{H_b}(X\cap\conv{L^u}^{-1}Z)\le\dist(X,W')+\dist(Z,Y)$, and
$\dist(X,W')=\dist(\langle A|B\rangle,W)$ since induction preserves $\dist$.
\end{proof}

\begin{theorem}\label{thm:tree-comparison}
Let $k\subseteq\C$ be a subfield.
\begin{enumerate}[label=(\arabic*)]
\item Let $G$ have a tree action such that for all adjacent vertices $x,y$ selection over $k$ in
$\Stab Gx$ commutes with induction from $\Stab Gx\cap\Stab Gy$. If a Sylvester matrix rank $p$ on
$k[G]$ satisfies $p(A)=\tauk k(A)$ for every vertex $x$ and every matrix $A$ over $k[\Stab Gx]$, read
over $k[G]$, then $p(A)\le\tauk k(A)$ for all matrices $A$ over $k[G]$. If $\tauk k$ is maximal on
$k[\Stab Gx]$ for every vertex $x$, then it is maximal on $k[G]$.
\item Every $G\in\Lp$ satisfies $\Pre k(G)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By \cref{lem:incidence} it suffices to prove $p(M)\le\vnr G(M)$ for an incidence matrix $M$
over $k[G]$ with $N$ columns. By \cref{prop:least-pair,lem:orbit-coordinates} there are closed
invariant spaces $W_a$ over the stabilisers $H_a$ of the input label orbits and $Y_b$ over those
$H_b$ of the output orbits such that every block $M^u_{ab}$ with $u^{-1}H_au\subseteq H_b$ carries the
space induced from $W_a$ into $Y_b$ and $\vnr G(M)=N-\sum_ad(W_a)+\sum_bd(Y_b)$, where $d$ stands for $\dimG{H_a}$ on spaces over $H_a$
and for $\dimG{H_b}$ on spaces over $H_b$. These stabilisers are
vertex stabilisers or edge stabilisers inside an endpoint stabiliser, so $p$ agrees with $\tauk k$ on
each, and each nonzero block is induced along an inclusion onto a vertex stabiliser or of an edge
stabiliser into an endpoint stabiliser; selection commutes with both (the second by hypothesis), so by
\cref{prop:selection} the families $\Sel t{W_a}$, $\Sel t{Y_b}$ keep the mapping property.

We show that every family $(W_a,Y_b)$ in the completed lattices with the mapping property satisfies
\begin{equation}\label{eq:descent-agree-bound}
p(M)\le N-\textstyle\sum_ad(W_a)+\sum_bd(Y_b).
\end{equation}
Let $\epsilon>0$ and choose projected spaces $X_a=\langle A_a|B_a\rangle$ with $A_a,B_a$ over
$k[H_a]$ and $Z_b=\langle E_b|D_b\rangle$ with $E_b,D_b$ over $k[H_b]$ within distance $\epsilon$ of
$W_a$, $Y_b$. The matrix $M'=\bigl(t_b(j)^{-1}M_{e(b,j)e(a,i)}t_a(i)\bigr)$ differs from $M$ by invertible
diagonal factors, so $p(M')=p(M)$, and its block $(b,a)$ is the matrix $M_{ab}$ of
\cref{lem:relative-rank}(b) for $\mathrm{lab}=\mathrm{pos}$, whose vanishing condition $\conv M$ satisfies by
\cref{lem:orbit-coordinates}(c). \Cref{lem:relative-rank}(a), with one summand for each pair $(a,b)$, gives
\[
p(M)\le N-\textstyle\sum_a\len p{A_a,B_a}+\sum_b\len p{E_b,D_b}
+\sum_{(a,b)}p\bigl([A_a\ B_a];D_b,[E_bM_{ab}\ 0]\bigr).
\]
Agreement on the stabilisers and \cref{lem:completion}(a) give $\len p{A_a,B_a}=d(X_a)\ge d(W_a)-\epsilon$
and $\len p{E_b,D_b}=d(Z_b)\le d(Y_b)+\epsilon$. By \cref{lem:relative-rank}(b) there are $c_{ab}\in\N$
with $p([A_a\ B_a];D_b,[E_bM_{ab}\ 0])\le c_{ab}(\dist(X_a,W_a)+\dist(Z_b,Y_b))\le2c_{ab}\epsilon$; they do
not depend on $\epsilon$. Altogether
$p(M)\le N-\sum_ad(W_a)+\sum_bd(Y_b)+(\card{\mathcal A}+\card{\mathcal B}+2\sum_{(a,b)}c_{ab})\epsilon$, with
$\mathcal A$, $\mathcal B$ the index sets of the input and output orbits, and
\eqref{eq:descent-agree-bound} follows.

Averaging \eqref{eq:descent-agree-bound} for the selected families over $t=j/n$, $0\le j<n$, and letting
$n\to\infty$ by \cref{prop:selection} gives $p(M)\le\vnr G(M)$. If $\tauk k$ is maximal on the vertex
groups, a rank $s\ge\tauk k$ agrees with $\tauk k$ there, so $s\le\tauk k$.

(2) The class $\mathcal P$ of groups with $\Pre k$ contains the VLI groups, since preimages of VLI
groups under maps with locally indicable kernel are VLI (pull back a locally indicable subgroup of
finite index and apply the kernel argument in the proof of \cref{lem:induction-selection}) and VLI
groups have maximal $\tauk k$ (\cref{prop:li-comparison}\ref{licomp:base}).
It is closed under isomorphisms and subgroups by composition. Let $f\colon F\to G$ have locally
indicable kernel. If $G$ is a directed union of members, a matrix over $k[F]$ lives over the preimage
of one member, where $\tauk k$ is maximal and a dominating rank restricts to a dominating rank. If
$K\lhd G$, $K\in\mathcal P$ and $G/K$ is amenable, the image of $F$ in $G/K$ is amenable, so
$f^{-1}(K)$ is co-amenable in $F$, and \cref{lem:coamenable} with maximality on $k[f^{-1}(K)]$ gives
maximality on $k[F]$. For a tree action with stabilisers in $\mathcal P$, the pulled-back action of
$F$ has stabilisers $f^{-1}(\Stab Gx)$ with $\Pre k$, so \cref{lem:induction-selection} and part (1)
apply. Hence $\Lp\subseteq\mathcal P$.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}]
Apply \cref{thm:tree-comparison}(2) to $G\in\Lp$ and the identity homomorphism of $G$, whose
kernel is trivial.
\end{proof}

By \cref{thm:tree-comparison}(2), for $G\in\Lp$, every $f\colon H\to G$ with locally indicable
kernel and every subfield $k$, $\tauk k$ is maximal on $k[H]$; this strengthens the maximality in
\cref{thm:C}(1) to every subfield, while its twist and approximation assertions stay over $\C$.

\paragraph{Complex coefficients.} With $\Pre\C$ defined by maximality of $\vnr F$ on $\C[F]$,
\cref{thm:tree-comparison}(2) for $k=\C$, where $\tauk\C=\vnr F$, shows that every group of $\Lp$, in
particular every group of $\Lcl$, satisfies $\Pre\C$; and $\clT\subseteq\Lcl$, since finite groups are VLI
(their trivial subgroup is LI of finite index), so every predicate as in \cref{def:classes} for the row
$\Lcl$ is one for the row $\clT$.

\section{A discrete minimum and the centre-valued trace}\label{sec:center}


Let $\Gamma_k(G)\subseteq\ltwo G$ be the group
on the right in \cref{def:central}; as $\zG G\in\Gamma_k(G)$, $\CV kG$ says
$\cdim G(\ran\conv A)\in\Gamma_k(G)$ for all $A$ over $k[G]$.

\begin{lemma}\label{lem:central-dimension}
Let $I,J$ be finite and $T\colon\ltwo{J\times G}\to\ltwo{I\times G}$ bounded and commuting with
every $\rho_h$.
\begin{enumerate}[label=(\alph*)]
\item $\cdim G(\ran T)+\cdim G(\ker T)=\card J\,\zG G$.
\item If $D\subseteq\ltwo{J\times G}$ is closed, right-invariant and contains $\ker T$, then
$\cdim G(\ran T)=\card J\,\zG G-\cdim G(D)+\cdim G(TD)$.
\item If closed right-invariant $D\subseteq\ltwo{J\times G}$, $Y\subseteq\ltwo{I\times G}$ satisfy
$TD\subseteq Y$ and $\dimG G(\ran T)=\card J-\dimG G(D)+\dimG G(Y)$, then
$\cdim G(\ran T)=\card J\,\zG G-\cdim G(D)+\cdim G(Y)$.
\item For an injective homomorphism $f\colon H\to G$ and every matrix $A$ over $\C[H]$,
$\cdim G(\ran\conv{fA})=\cproj E_f\,\cdim H(\ran\conv A)$, and $\cproj E_f\Gamma_k(H)\subseteq\Gamma_k(G)$
for every subfield $k$, with $E_f\colon\ltwo H\to\ltwo G$ extension by zero.
\end{enumerate}
\end{lemma}

\begin{proof}
For a finite conjugation-stable $S\subseteq G$ put $Z_S=\sum_{s\in S}\rho_s$, which commutes with every
$\rho_h$, and for a finite set $K$ and $X\colon\ltwo{K\times G}\to\ltwo{K\times G}$ bounded and
commuting with every $\rho_h$ put $t_S(X)=\sum_{j\in K}\ip{\delta_{j,1}}{Z_SX\delta_{j,1}}$; summed over $S$, the coordinates of
$\cdim G(W)$ give $t_S(\proj{\cl W})$. If $X\colon\ltwo{J\times G}\to\ltwo{I\times G}$ and
$Y\colon\ltwo{I\times G}\to\ltwo{J\times G}$ commute with every $\rho_h$, then
$t_S(YX)=t_S(XY)$: expanding in the coordinates by Parseval and moving the group variable of each
matrix coefficient by right invariance exchanges the two sums. With $R_n=(TT^*+1/n)^{-1}$ we have
$T^*R_nT=T^*T(T^*T+1/n)^{-1}$, so $t_S(TT^*R_n)=t_S(T^*T(T^*T+1/n)^{-1})$ by this trace property for $X=T$ and $Y=T^*R_n$. As $n\to\infty$,
$TT^*R_n$ and $T^*T(T^*T+1/n)^{-1}$ converge strongly to the projections onto
$\cl{\ran T}=(\ker T^*)^\perp$ and onto $(\ker T)^\perp$; as $t_S$ is continuous for strong convergence,
it takes the same value on these two projections. A conjugation-invariant vector of $\ltwo G$ whose sums over all finite conjugation-stable
$S$ vanish is zero, its nonzero level sets being finite; hence
$\cdim G(\ran T)=\cdim G((\ker T)^\perp)=\card J\,\zG G-\cdim G(\ker T)$. For (b) apply (a) to
$T\proj D$; in (c) the scalar equality and \cref{lem:facts}\ref{facts:nullity},\ref{facts:lattice} for
$T$ and $T\proj D$ force $\ker T\subseteq D$ and $\cl{TD}=Y$. In (d), $E_f$ intertwines the projections
onto the closed ranges, $\cproj E_f\cproj=\cproj E_f$ and $E_f\vecof p=\vecof{fp}$.
\end{proof}

\begin{lemma}\label{lem:finite-groups}
Let $k\subseteq\C$ be a subfield.
\begin{enumerate}[label=(\alph*)]
\item If $G$ is finite, $\De eG$ holds for every $e>0$ divisible by every finite subgroup order.
\item If $G$ is finite and $k$ is conjugation-stable, then $\CV kG$.
\item If $p\in\C[G]$, $p^2=p$ and $p(g^{-1})=\overline{p(g)}$ for all $g$, then $\vnr G(p)=p(1)$ for
$p$ as a $1\times1$ matrix; if moreover $G$ is finite, $p(1)\in k$.
\item For a finite subgroup $F$, $a_F=\sum_{f\in F}\card F^{-1}f\in k[G]$ has $\tauk k(a_F)=1/\card F$.
\item If $\De1G$, then for every matrix $A$ over $\C[G]$ there is $n\in\N$ with $\vnr G(A)=n$ and
$\cdim G(\ran\conv A)=n\,\zG G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By translation invariance $\card G\,\vnr G(A)$ is the trace of a finite projection matrix, and $\card G\mid e$. (b) Splitting off one column $a$ at
a time, $\cdim G(\ran\conv{[a\ B]})=\cdim G(X^\perp)+\cdim G(\ran\conv B)$, where $X$ is the closure of
the first coordinates of the solutions of $ax+By=0$. Over the stable field the projection onto
$X^\perp$ has entries in $k$ (choose a basis over $k$ and invert its Gram matrix); being
right-equivariant on $\ltwo{\{0\}\times G}$, it is $\conv p$ for a self-adjoint idempotent
$p\in k[G]$, and $\cdim G(X^\perp)=\cproj(\vecof p)$. (c) $\conv p$ projects $\delta_1$ to $\vecof p$,
so $\vnr G(p)=p(1)$, rational by (a) when $G$ is finite. (d) The projection of $\delta_1$ is the uniform vector on $F$.
(e) A column outside the current closed range raises the integral rank by one; so $n=\vnr G(A)$
columns $B$ of $A$ have the closed range of $\conv A$ and $\ker\conv B=0$
(\cref{lem:facts}\ref{facts:nullity},\ref{facts:lattice}); apply \cref{lem:central-dimension}(a).
\end{proof}

\begin{proof}[Proof of \cref{thm:E}(1)]
For $g$ of finite order, \cref{lem:finite-groups}(d) with $F=\langle g\rangle$ and $\De1G$ give
$1/\card F\in\Z$, so $g=1$. For $A$ over $k[G]$, \cref{lem:finite-groups}(e) gives
$\cdim G(\ran\conv A)=n\,\zG G\in\Gamma_k(G)$.
\end{proof}

\begin{remark}\label{rem:involution}
For central $g\ne1$ with $g^2=1$ and every subfield $k$, $p_\pm=(1\pm g)/2\in k[G]$ are self-adjoint
idempotents with $p_++p_-=1$, $\tauk k(p_\pm)=1/2$ and $\cdim G(\ran\conv{p_\pm})(g)=\pm1/2$.
\end{remark}

\begin{proof}
By \cref{lem:finite-groups}(c), $\tauk k(p_\pm)=p_\pm(1)=1/2$. Since $\{g\}$ is a conjugacy class and
$\conv{p_\pm}$ projects $\delta_1$ to $\vecof{p_\pm}$, $\cdim G(\ran\conv{p_\pm})(g)=p_\pm(g)=\pm1/2$.
\end{proof}

Selection over $k$ \emph{commutes with induction} along an injective $f\colon H\to K$, with $H$ in the universe of $K$, if
$\Sel t{(\induce WK)}=\induce{(\Sel tW)}K$ for all finite sets $I$ in the universe of $K$, closed right-invariant
$W\subseteq\ltwo{I\times H}$ and $t\in\R$; $\Sel t{}$ is from \cref{prop:selection}, with $k=\C$ for selection over $\C$.

\begin{proposition}\label{prop:discrete-tree}
Let $G$ act on a tree $T$ and let $k\subseteq\C$ be a subfield.
\begin{enumerate}[label=(\alph*)]
\item If $e>0$ and every $\Stab Gx$ satisfies $\De e{\Stab Gx}$ and selection over $\C$ commutes with
induction along every injective homomorphism into $\Stab Gx$, then $\De eG$.
\item If every $\Stab Gx$ satisfies $\CV k{\Stab Gx}$ and $\De{e_x}{\Stab Gx}$ for some $e_x>0$, and for
adjacent $x,y$ selection over $k$ commutes with induction along every injective $f\colon H\to\Stab Gx$ with
$f(H)=\Stab Gx\cap\Stab Gy$, then $\CV kG$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{lem:incidence} it suffices that $e\,\vnr G(M)\in\Z$ for incidence matrices $M$ with $N$
columns. In the orbit coordinates of \cref{lem:orbit-coordinates} the column orbits $a$ have
stabilisers $H_a$ inside vertex stabilisers, there being no inversions, and the row orbits $b$ have
vertex stabilisers $H_b$; all satisfy $\De e{\cdot}$ by \cref{lem:facts}\ref{facts:injective}. By
\cref{prop:least-pair,lem:orbit-coordinates} there are closed right-invariant $W_a$, $Y_b$ such that
$\conv M$ maps the space assembled from $(W_a)$ into that assembled from $(Y_b)$ and
\begin{equation}\label{eq:center-incidence}
\vnr G(M)=N-\textstyle\sum_a\dimG{H_a}(W_a)+\sum_b\dimG{H_b}(Y_b),
\end{equation}
while every carried family gives an upper bound of this form. For each $t$ the families
$(\Sel t{W_a})$, $(\Sel t{Y_b})$ are again carried: each block of $M$ is a translate of a matrix over
$\C[H_b]$ applied after induction along an injective $H_a\to H_b$, with which selection commutes, and
\cref{prop:selection} applies. By \cref{lem:completion} the selected spaces are projected systems, so
$\gamma(t)=\sum_b\dimG{H_b}(\Sel t{Y_b})-\sum_a\dimG{H_a}(\Sel t{W_a})$ is a bounded element of $e^{-1}\Z$
and takes finitely many values. A minimiser $t_0$ satisfies
$\gamma(t_0)\le\sum_b\dimG{H_b}(Y_b)-\sum_a\dimG{H_a}(W_a)$, as the averages
$n^{-1}\sum_{j<n}\gamma(j/n)$ converge to the right side by \cref{prop:selection}. With the upper bound,
\eqref{eq:center-incidence} holds for the selected families, and its right side lies in $e^{-1}\Z$.

(b) Let $Z=\left(\begin{smallmatrix}A&B\\C&U\end{smallmatrix}\right)$ with $U$ of size $s$ invertible
with inverse $V$, and write $Z=[L\ R]$ with $L=\binom AC$ and $R=\binom BU$. As $U$ is invertible,
$\conv R$ is injective, so $\cdim G(\ran\conv R)=s\,\zG G$ by \cref{lem:central-dimension}(a). The
splitting identity in the proof of \cref{lem:finite-groups}(b), which holds for a block of columns in
the same way, gives $\cdim G(\ran\conv Z)=\cdim G(X_Z^\perp)+\cdim G(\ran\conv R)$, where $X_Z$ is the closure
of the first coordinates of the solutions of $Lx+Ry=0$. These are the solutions with $y=-VCx$ and
$(A-BVC)x=0$, so $X_Z=\ker\conv{(A-BVC)}$ and $\cdim G(X_Z^\perp)=\cdim G(\ran\conv{(A-BVC)})$ by
\cref{lem:central-dimension}(a). Hence
\[
\cdim G(\ran\conv Z)=\cdim G(\ran\conv{(A-BVC)})+s\,\zG G,
\]
and the elimination in the proof of \cref{lem:incidence}, with $A_0-BVC=A$ over $k[G]$, and
$\zG G\in\Gamma_k(G)$ reduce (b) to incidence
matrices $M$ over $k[G]$. Repeat
(a) with selection over $k$ and with $e$ the product of the $e_x$ over the vertices of the rows and the columns of
$M$, which is a common denominator of their stabilisers: a nonzero block is over $k[H_b]$ and either maps $H_a$ onto a vertex
stabiliser, where selection commutes with induction by greatestness, or identifies $H_a$ with an edge
stabiliser in $H_b$. By \cref{lem:central-dimension}(c), $\cdim G(\ran\conv M)$ is $N\,\zG G$ minus the
central dimension of the space assembled from $(\Sel{t_0}{W_a})$ plus that of the space assembled from
$(\Sel{t_0}{Y_b})$. The diagonal component of the projection column at $e(a,i)$ of an assembled space is
the extension of the corresponding fibre component followed by conjugation by $t_a(i)$. Projection
onto conjugation-invariant vectors removes this conjugation. Summing over $a,i$ and using
$\cproj E_a\cproj=\cproj E_a$ gives
\[
\cdim G(\ran\conv M)=N\,\zG G-\textstyle\sum_a\cproj E_a\cdim{H_a}(\Sel{t_0}{W_a})
+\sum_b\cproj E_b\cdim{H_b}(\Sel{t_0}{Y_b}),
\]
with $E_a,E_b$ extension by zero. A selected space $X$ is the closure of the first coordinates of the
solutions of $A_1x+B_1y=0$ over $k[H]$, with $x$ indexed by a finite set $J$ and $H$ inside a vertex stabiliser $K$, and as in the proof of
\cref{lem:finite-groups}(b),
$\cdim H(X)=\card{J}\,\zG H-\cdim H(\ran\conv{[A_1\ B_1]})+\cdim H(\ran\conv{B_1})$; inducing to $K$, $\CV kK$ and \cref{lem:central-dimension}(d) put $\cproj E\cdim H(X)$ in
$\Gamma_k(G)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}(1)]
With $G$, $d$ as in \cref{thm:B}, let $P$ be the class of $H\in\clT$ with $\De dH$
whenever every finite subgroup order of $H$ divides $d$. It contains the finite groups
(\cref{lem:finite-groups}(a)) and is closed under isomorphisms and directed unions
(\cref{lem:facts}\ref{facts:injective}). If $H$ acts on a tree with
stabilisers in $P$, then $H\in\clT$; if its finite subgroup orders divide $d$, the stabilisers satisfy $\De d{\cdot}$ and lie in $\clT\subseteq\Lcl$ (finite groups are
VLI), so selection over $\C$ commutes with induction into them (\cref{lem:induction-selection} over $\C$, through $H'\cong f(H')$), and \cref{prop:discrete-tree}(a)
applies. As $\clT$ is least, $\De dG$; so $d\,\tauk k(A)\in\Z$ and $\Lam kG\subseteq d^{-1}\Z$.
Conversely, let $\Phi\subseteq\R$ be generated by the $1/\card F$; $\Phi\subseteq\Lam kG$ as $\tauk k(a_F)=1/\card F$. The ideal $\{z\in\Z:z/d\in\Phi\}$ contains each $d/\card F$; its generator $a>0$ divides each $d/\card F$, so each $\card F$ divides
$d/a$, and leastness of $d$ forces $a=1$. Hence $\Lam kG=\Phi=d^{-1}\Z$.

For conjugation-stable $k$ the same induction proves $\CV kG$, by \cref{lem:finite-groups}(b),
\cref{lem:central-dimension}(d) at unions, and at trees $\De d{\cdot}$ from the first part, selection
over $k$ from \cref{thm:tree-comparison} ($\clT\subseteq\Lp$) and \cref{lem:induction-selection}, and
\cref{prop:discrete-tree}(b); with \cref{prop:discrete-tree}(b) for $k=\C$ it proves $\CV\C G$.

If all nonidentity
conjugacy classes are infinite, $\cdim G(\ran\conv A)$ and $\vnr G(A)\,\zG G$ vanish off $1$, as in
the proof of \cref{lem:central-dimension}, and agree at $1$; since $\vnr G(A)\in\Phi$ and $\card F^{-1}\zG G=\cproj(\vecof{a_F})$,
$\cdim G(\ran\conv A)\in\Gamma_k(G)$.

If $h^{-1}=h$ in every finite subgroup, it suffices that $\Gamma_\C(G)\subseteq\Gamma_k(G)$. Let $p$ be
a self-adjoint idempotent supported on a finite $F$ and $g\in F$. Then $F$ is abelian and $p$ is real,
so $q=(1+g)p/2$ is a self-adjoint idempotent with $q(1)=(p(1)+p(g))/2$, and $p(1),q(1)\in k$ by
\cref{lem:finite-groups}(c) on $F$ give $p(g)\in k$.
\end{proof}

\begin{corollary}\label{cor:kernels}
If $\CV kG$ holds, then $\cdim G(\ker\conv A)\in\Gamma_k(G)$ for all $m,n$ and $A\in\Mat mn{k[G]}$; in
particular this holds when $G\in\clT$, the orders of the finite subgroups of $G$ have a least common
multiple, and $k$ is conjugation-stable, or $\{hgh^{-1}:h\in G\}$ is infinite for every $g\ne1$, or
$g^{-1}=g$ for every element $g$ of every finite subgroup of $G$; and it holds under $\De1G$ for every $k$.
\end{corollary}

\begin{proof}
Under $\CV kG$, \cref{lem:central-dimension}(a) gives
$\cdim G(\ker\conv A)=(m\,\zG G-\cdim G(\ran\conv A))+(n-m)\,\zG G\in\Gamma_k(G)$; \cref{thm:B}(1) and
\cref{thm:E}(1) give $\CV kG$ in the two cases.
\end{proof}

\section{Affiliated fractions and complements of left ideals}\label{sec:ring}


This section proves \cref{thm:B}(2). A ring with involution
is a ring $R$ with an additive map $x\mapsto x^*$ such that $(xy)^*=y^*x^*$ and $x^{**}=x$; on
matrices $A^*$ is the conjugate transpose, on bounded operators the Hilbert adjoint.

\begin{definition}\label{def:affiliated}
Let $G$ be a group, $U$ a ring with involution and $\phi\colon\C[G]\to U$ a ring homomorphism.
Then $(U,\phi)$ is an \emph{affiliated model} of $G$ if there are a subring $N$ of the bounded
operators on $\ltwo{\{0\}\times G}$, an injective ring homomorphism $i\colon N\to U$ and a ring
homomorphism $j\colon\C[G]\to N$ such that
\begin{enumerate}[label=(\roman*)]
\item $T\in N$ if and only if, for all $g\in G$ and all $x,y$ with $y(0,h)=x(0,hg)$ for every
$h$, one has $(Ty)(0,h)=(Tx)(0,hg)$ for every $h$;
\item for every $A\in N$ the adjoint $A^*$ lies in $N$ and $i(A^*)=i(A)^*$;
\item for $A\in N$, $i(A)$ is a unit of $U$ if and only if $A$ is injective;
\item for every $x\in U$ there are $S,A\in N$ with $S$ injective and $i(S)x=i(A)$;
\item $j(a)x=\conv{(a)}x$ for $a\in\C[G]$, with $(a)$ the $1\times1$ matrix $a$,
and $i\circ j=\phi$.
\end{enumerate}
For a subring $T$ of a ring $R$ with involution, the \emph{star-regular closure} $\Reg(T)$ is
the intersection of all subrings $S\supseteq T$ with $x^*\in S$ for $x\in S$ and such that every
$x\in S$ has some $y\in S$ with $xyx=x$. A \emph{Moore--Penrose inverse} of $A\in\Mat mnR$ is a
$B\in\Mat nmR$ with $ABA=A$, $BAB=B$, $(AB)^*=AB$ and $(BA)^*=BA$.
\end{definition}

\begin{proof}[Proof of \cref{thm:B}(2)]\leavevmode
\paragraph{The fraction model.} For every group $G$ there are an affiliated model $(U_G,\phi)$
with $\phi$ injective and a Sylvester matrix rank $\rho$ on $U_G$ with $\rho(\phi A)=\vnr G(A)$
for all matrices $A$ over $\C[G]$, $\rho(A)=0$ only for $A=0$, square matrices invertible exactly
at full rank, $xyx=x$ solvable for every $x$, $\sum_kx_kx_k^*=0$ only for $x_k=0$, and a unique
Moore--Penrose inverse for every matrix. The construction is as follows. Let $N$ be the ring of bounded
operators on $\ltwo{\{0\}\times G}$ commuting with all right translations. An injective $A\in N$ has
$\dimG G(\ran A)=1$ by \cref{lem:facts}\ref{facts:nullity}, hence injective adjoint, and a
non-injective $A$ has $A\proj{\ker A}=0$; so the non-zero-divisors of $N$ are its injective elements.
For $A\in N$ and injective $S$, the operators $T'=FF^*$ and $B=\pr_2\proj{\ker M}F^*$ with
$M=A\pr_1-S\pr_2$ and $F=\pr_1\proj{\ker M}$ satisfy $AT'=SB$, and $T'$ is injective since
$\ker\pr_1\cap\ker M=0$ gives $\dimG G(\ran F)\ge1$; with adjoints this is Ore's condition. Let $U_G$ be
the Ore localisation of $N$ at its injective elements, $i$ the numerator map, $j(a)=\conv{(a)}$,
$\phi=ij$, with the involution extending $A\mapsto i(A^*)$. The operator rank on matrices over $N$ is a
Sylvester matrix rank; its realisation of \cref{lem:realization} makes injective elements units, so it
factors through $U_G$ and gives $\rho$, computed on a matrix $A$ over $U_G$ as the operator rank of $B$
where $(SI)A=i(B)$ for a common left denominator $S$ of the entries. Hence $\rho$ is faithful, and
$\sum_kx_kx_k^*=0$ with $i(S)x_k=i(A_k)$ gives $\sum_kA_kA_k^*=0$, so $\sum_k\|A_k^*v\|^2=0$ for all $v$.

For $A\in N$ an inner inverse of $i(A)$ is $V\,i(A^*)$ with $V$ the inverse of the injective
$A^*A+\proj{\ker A}$; if $y$ is one for $i(A)$, then $y\,i(S)$ is one for $x$ with $i(S)x=i(A)$. Inner
inverses pass from entries to matrices: if $X$ is an inner inverse of $A$ and $Y$ one of $B(1-XA)$,
then $\bigl[\,X-(1-XA)YBX\quad(1-XA)Y\,\bigr]$ is one of $\binom AB$, and the transposed formula adjoins
columns. For a square $A$ of size $n$ with $\rho(A)=n$ and an inner inverse $B$, the idempotents $AB$
and $BA$ have rank $n$, as $\rho(A)=\rho(ABA)$; since $\rho(e)+\rho(1-e)=n$ for an idempotent $e$ of size $n$, $1-AB$ and $1-BA$ have rank $0$ and vanish by faithfulness: $A$ is
invertible. Finally $Z^*AX$ with $X=(A^*A)^-A^*$, $Z=(AA^*)^-A$, for inner inverses $(\cdot)^-$, is a
Moore--Penrose inverse of $A$, unique as $\sum_kx_kx_k^*=0$ only for $x_k=0$.

\paragraph{Ranks in the closure.} With $(U_G,\phi,\rho)$ the fraction model, fix a
conjugation-stable $k$ and let $T=\phi(k[G])$ and $L=\Lam kG$. Since $\phi(cg)^*=\phi(\bar cg^{-1})$, $T$ is closed under
${}^*$, and a matrix with entries in $T$ is $\phi A$ with $A$ over $k[G]$, of rank $\tauk k(A)\in L$.
If $BVD=B$ and $DVC=C$ for square $D,V$, the invertible matrices
$\left(\begin{smallmatrix}1&-BV\\0&1\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}1&0\\-VC&1\end{smallmatrix}\right)$ turn
$\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)$ into
$\left(\begin{smallmatrix}A-BVC&0\\0&D\end{smallmatrix}\right)$, so its rank is
$\rho(A-BVC)+\rho(D)$. Call $W\subseteq U_G$ admissible if $T\subseteq W$ and all matrices with
entries in $W$ have rank in $L$. If $W$ is admissible, $0,a,b,c,d\in W$, $bvd=b$ and $dvc=c$, then
$W\cup\{a-bvc\}$ is admissible: a matrix $M$ over it is $A-B(vI)(cI)$, where $A$ has the entries
of $M$ lying in $W$ and $a$ elsewhere and $B$ has $0$ and $b$ correspondingly, and the rank of
$\left(\begin{smallmatrix}A&B\\cI&dI\end{smallmatrix}\right)$ is $\rho(M)+\rho(dI)$, with $I$ the
identity matrix of the size of the column set of $M$. Call $x$
reachable if every admissible $W$ lies in an admissible $W'\ni x$. Elements of $T$ are reachable;
for reachable $x,y$ so are $x-y$ ($a=x$, $b=y$, $c=d=v=1$) and $xy$ ($a=0$, $b=x$, $c=y$,
$d=v=-1$). If $x$ and $x^*$ are reachable and $y$ is the Moore--Penrose inverse of $x$, the four
equations give $y=x^*(y^*yy^*)x^*$, $bvd=b$ and $dvc=c$ for $a=0$, $b=-x^*$, $c=x^*$,
$d=x^*xx^*$, $v=y^*yy^*$, so $y$ is reachable. Hence the elements $x$ with $x,x^*$ reachable form
a subring containing $T$, closed under ${}^*$, containing with $x$ its Moore--Penrose inverse $y$
($y^*$ is that of $x^*$); it contains $\Reg(T)$. Adjoining the entries of a matrix over
$\Reg(T)$ one by one to $W=T$ puts its rank in $L=d^{-1}\Z$ (\cref{thm:B}(1)).

\paragraph{Complements.} Let $S=\Reg(T)$. Each subring of the family defining $S$ is regular
and inherits the sum condition, so by the construction above it contains a Moore--Penrose inverse
of each $x\in S$, by uniqueness that of $U_G$; so $S$ is regular. Let $I$ be a
left ideal of $S$ and $e\in I$ with $e^2=e$. If $ae=a$ for all $a\in I$, then
$J=\{a\in S:ae=0\}$ is a complement, as $a=ae+(a-ae)$. Otherwise take $a\in I$ with
$b=a-ae\ne0$, $c$ with $bcb=b$, and $g=(1-e)cb\in I$. Then $eg=ge=0$, $g^2=g$ and $bg=b\ne0$, so
$\rho(g)>0$ by faithfulness and $d\rho(g)\ge1$; and
$\left(\begin{smallmatrix}e\\g\end{smallmatrix}\right)(e+g)\,(e\ g)
=\left(\begin{smallmatrix}e&0\\0&g\end{smallmatrix}\right)$ gives $\rho(e+g)\ge\rho(e)+\rho(g)$, with $e+g\in I$ idempotent.
If $I$ had no complement, $d+1$ such steps from $e=0$ would give $d+1\le d\rho(e)\le d$.
\end{proof}

\begin{corollary}\label{cor:integral-closure}
For every group $G$ there is an affiliated model $(U,\phi)$ of $G$, with $U$ in the universe of $G$ and $\phi$
injective, such that for every conjugation-stable $k$, with $T=\phi(k[G])$, $\tauk k(A)\in\Z$ for all matrices $A$
over $k[G]$ if and only if every nonzero element of $\Reg(T)$ is a unit of $\Reg(T)$, and if so,
$\Reg(T)=\mathcal D(T)$. If $G\in\clT$ and $1$ is the least common multiple of its finite subgroup orders, there is
such a model in which every nonzero element of $\Reg(T)$ is a unit of $\Reg(T)$ and $\Reg(T)=\mathcal D(T)$ for
every conjugation-stable $k$.
\end{corollary}

\begin{proof}
The fraction model is one: by
\cref{lem:integral-tests}\ref{intt:units}, which applies as $\rho$ is faithful and invertible at full rank, integrality of $\tauk k=\rho\circ\phi$ on $T$ means that the
nonzero elements of $\mathcal D(T)$ are units of $\mathcal D(T)$; then $\mathcal D(T)$ is closed under
${}^*$ and regular, so it contains $\Reg(T)$, and $\Reg(T)\supseteq\mathcal D(T)$ because an inner inverse
of a unit is its inverse; so the two are equal. Conversely, if every nonzero element of $\Reg(T)$ is a
unit there, a nonzero $x\in\mathcal D(T)\subseteq\Reg(T)$ is a unit of $U$, its inverse lies in
$\mathcal D(T)$, and \cref{lem:integral-tests}\ref{intt:units} gives integrality. If $G\in\clT$ and $1$
is the least common multiple of its finite subgroup orders, \cref{thm:B}(1) gives integrality, and the
first assertion applies.
\end{proof}

\section{Twisting in both directions}\label{sec:twist}


Substituting the matrix identity for $X$ and for $Y$ into \eqref{eq:T} shows that the matrix identity implies the
Betti identity. Both directions of the matrix identity rest on
one selection principle for maps of subspace lattices that scale dimension. For a group $H$ and a
finite set $\iota$ let $\mathcal S_H(\iota)$ be the set of closed right-invariant subspaces of
$\ltwo{\iota\times H}$. For $d\in\N$, a map $F\colon\mathcal S_H(\iota)\to\mathcal S_H(\iota')$ is a
\emph{$d$-scaling meet homomorphism} if it is monotone, preserves meets and satisfies
$\dimG H(FZ)=d\,\dimG H(Z)$ for every $Z$.

\begin{lemma}\label{lem:twisted-selection}
Let $H$ be a group, $d\in\N$ and $\iota,\iota',\kappa,\kappa'$ finite sets.
\begin{enumerate}[label=(\alph*)]
\item Let $F\colon\mathcal S_H(\iota)\to\mathcal S_H(\iota')$ be a $d$-scaling meet homomorphism and
$W\in\mathcal S_H(\iota')$. Then $\phi(Z)=\dimG H(W\cap FZ)/d$, read as $0$ if $d=0$, is monotone and
supermodular on $\mathcal S_H(\iota)$ and satisfies $\phi(Z')-\phi(Z)\le\dimG H(Z')-\dimG H(Z)$ for
$Z\subseteq Z'$; for every $t\in\R$ the function $\phi-t\dimG H$ has a greatest maximiser $S^F_tW$ on
$\mathcal S_H(\iota)$.
\item Let $F_1\colon\mathcal S_H(\iota)\to\mathcal S_H(\iota')$ and
$F_2\colon\mathcal S_H(\kappa)\to\mathcal S_H(\kappa')$ be $d$-scaling meet homomorphisms, and let
$T\colon\ltwo{\iota\times H}\to\ltwo{\kappa\times H}$ and
$T'\colon\ltwo{\iota'\times H}\to\ltwo{\kappa'\times H}$ be bounded operators commuting with right
translations such that $TZ\subseteq Y$ implies $T'F_1Z\subseteq F_2Y$, and such that
$x\in F_1(\ltwo{\iota\times H})$ and $T'x\in F_2Y$ imply $x\in F_1(T^{-1}Y)$. If
$W\in\mathcal S_H(\iota')$, $W'\in\mathcal S_H(\kappa')$ and $T'W\subseteq W'$, then
$T(S^{F_1}_tW)\subseteq S^{F_2}_tW'$ for every $t\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Monotonicity follows from that of $F$. As $(W\cap FZ)\vee(W\cap FZ')\subseteq W\cap F(Z\vee Z')$ and
$(W\cap FZ)\cap(W\cap FZ')=W\cap F(Z\cap Z')$, modularity
(\cref{lem:facts}\ref{facts:modular}) gives supermodularity. For $Z\subseteq Z'$ the spaces
$W\cap FZ'$ and $FZ$ have meet $W\cap FZ$ and join inside $FZ'$, so modularity gives
$\dimG H(W\cap FZ')-\dimG H(W\cap FZ)\le\dimG H(FZ')-\dimG H(FZ)=d(\dimG H(Z')-\dimG H(Z))$. The proof of
\cref{prop:selection}, which uses only these three properties and \cref{lem:facts}\ref{facts:lattice},
gives the greatest maximiser.

(b) Let $Z=S^{F_1}_tW$, $Z'=S^{F_2}_tW'$, $Z_1=Z\cap T^{-1}Z'$ and $Z_2=Z'\vee\cl{TZ}$; by
\eqref{eq:tree-pair}, $\dimG H(Z_1)+\dimG H(Z_2)=\dimG H(Z)+\dimG H(Z')$. We prove the twisted overlap
inequality
\begin{equation}\label{eq:twisted-overlap}
\dimG H(W\cap F_1Z)+\dimG H(W'\cap F_2Z')\le\dimG H(W\cap F_1Z_1)+\dimG H(W'\cap F_2Z_2).
\end{equation}
Put $U=W\cap F_1Z$, $V=W'\cap F_2Z'$ and $B=\cl{T'U}$. Then $B\subseteq W'$ as $T'W\subseteq W'$, and
$B\subseteq F_2Z_2$ by the first hypothesis, as $TZ\subseteq Z_2$; so $V\vee B\subseteq W'\cap F_2Z_2$. By
the second hypothesis and since $F_1$ preserves meets, $U\cap T'^{-1}(F_2Z')\subseteq W\cap F_1Z_1$. Now
\eqref{eq:tree-pair} for $T'$, $U$ and $F_2Z'$ gives
\[
\dimG H(U\cap T'^{-1}F_2Z')+\dimG H(F_2Z'\vee B)=\dimG H(U)+\dimG H(F_2Z'),
\]
and modularity for $F_2Z',B$ and for $V,B$, with $V\cap B=F_2Z'\cap B$ as $B\subseteq W'$, gives
\[
\dimG H(F_2Z'\vee B)-\dimG H(F_2Z')=\dimG H(B)-\dimG H(F_2Z'\cap B)=\dimG H(V\vee B)-\dimG H(V).
\]
Hence $\dimG H(U)+\dimG H(V)=\dimG H(U\cap T'^{-1}F_2Z')+\dimG H(V\vee B)$, which is at most the right side
of \eqref{eq:twisted-overlap}.

For $d>0$ dividing \eqref{eq:twisted-overlap} by $d$, and for $d=0$ trivially, the objectives
$o_1=\phi_1-t\dimG H$ of $W$ and $o_2=\phi_2-t\dimG H$ of $W'$ satisfy
$o_1(Z)+o_2(Z')\le o_1(Z_1)+o_2(Z_2)$, by the exact equality of the two dimension sums. As
$o_1(Z_1)\le o_1(Z)$, the space $Z_2$ maximises $o_2$, so $Z_2\subseteq Z'$ and $\cl{TZ}\subseteq Z'$.
\end{proof}

\paragraph{Orbit families.} Let $L$ be an incidence matrix with $N$ columns, with stabilisers $H_a$, $H_b$,
transporters $t_a(i)$, $t_b(j)$, blocks $L^u_{ab}$ and carried families $W=(W_a)$, $Y=(Y_b)$ as in
\cref{lem:orbit-coordinates}(c),(d) for $\conv L$; put $\abs W=\sum_a\dimG{H_a}(W_a)$. By \cref{lem:orbit-coordinates}(c)
\begin{equation}\label{eq:twist-carried-bound}
\vnr G(L)\le N-\abs W+\abs Y\quad\text{for carried families},
\end{equation}
with equality for some carried families. The twist $\tw L\pi$ is again an incidence
matrix, with orbit sets $J_a\times\{0,\dots,d-1\}$ and the same stabilisers, since
$\supp(\tw L\pi)_{(i,r),(j,s)}\subseteq\supp L_{ij}$ for all $r,s<d$ by \cref{def:twist}. For $d>0$, if $W',Y'$ attain equality
in \eqref{eq:twist-carried-bound} for $\tw L\pi$ and families $W(t),Y(t)$ carried by $L$ satisfy
$\frac1n\sum_{j<n}\abs{W(j/n)}\to\abs{W'}/d$ and likewise for $Y$, averaging gives
$\vnr G(L)\le N-\abs{W'}/d+\abs{Y'}/d$, that is
\begin{equation}\label{eq:twist-lower}
d\,\vnr G(L)\le\vnr G(\tw L\pi),
\end{equation}
and for $d=0$ both sides vanish.

\begin{lemma}\label{lem:separate-unitarizers}
Let $\pi\colon G\to\GL_d(\C)$.
\begin{enumerate}[label=(\alph*)]
\item If $G$ has a tree action such that $\pi$ is unitarisable on $\Stab Gx$ for every vertex $x$,
then $\pi$ satisfies both identities of \eqref{eq:T}.
\item If $H\le G$ is co-amenable and $\pi$ is unitarisable on $H$, then $\pi$ satisfies both
identities of \eqref{eq:T}.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) Let $U=B\pi B^{-1}$ be unitary on $H$. The unitary $\Phi$ of
$\ltwo{(\iota\times\{0,\dots,d-1\})\times H}$ multiplying the vector $x_{i,h}\in\C^d$ of the
coordinates $((i,c),h)$ by $U(h)$ fixes every $\delta_{(i,c),1}$ and, as $U(h)U(h^{-1}g)=U(g)$,
satisfies $\conv{\tw AU}\Phi=\Phi\conv{A'}$ for $A'$ block diagonal with $d$ copies of $A$. So
$\vnr H(\tw AU)=d\vnr H(A)$; $\tw A\pi$ differs from $\tw AU$ by constant invertible factors, and
\cref{lem:coamenable}\ref{coam:coamenable} passes the matrix identity from $H$ to $G$.

(a) By \cref{lem:incidence}(b) it suffices to treat an incidence matrix $L$. Every $H_a$ and $H_b$
fixes a vertex (\cref{lem:orbit-coordinates}(c)); choose $B_a$ with $U_a=B_a\pi B_a^{-1}$ unitary on
$H_a$. For $Z\in\mathcal S_{H_a}(J_a)$ let $\mathcal J_aZ$ be the set of $x$ with
$x_{i,h}=\pi(t_a(i)h)B_a^{-1}y_{i,h}$ for some $y$ whose components $(y_{(i,c),h})_{i,h}$, $c<d$, all lie
in $Z$. On these fibres the multipliers $\pi(t_a(i)h)B_a^{-1}=\pi(t_a(i))B_a^{-1}U_a(h)$ are bounded with
bounded inverses: $y\mapsto x$ is $\Phi$ for $U_a$ followed by a constant invertible matrix at each
coordinate $i$, which carries the transporter. Hence $\mathcal J_aZ$ is closed. It is right-invariant:
$x_{i,hh_0}=\pi(t_a(i))B_a^{-1}U_a(h)\,U_a(h_0)y_{i,hh_0}$, and the vector with entries
$U_a(h_0)y_{i,hh_0}$ is the right translate of $y$ followed by the constant matrix $U_a(h_0)$ acting on
the index $c$, so its components again lie in $Z$. As $y\mapsto x$ is bijective, $\mathcal J_a$ is
monotone and preserves meets and the whole space, and
$\dimG{H_a}(\mathcal J_aZ)=d\dimG{H_a}(Z)$, as the projection acts componentwise, $\Phi$ fixes the
identity coordinates and \cref{lem:facts}\ref{facts:nullity} applies to the constant matrices. So
$\mathcal J_a$ is a $d$-scaling meet homomorphism. Another unitariser changes the matrices by a constant
right factor, which preserves the condition on the components, so $\mathcal J_a$ does not depend on
$B_a$. At a block, the matrices $\pi(t_a(i)uk)B_b^{-1}$ on $H_b$ restrict along $h\mapsto u^{-1}hu$ to
$\pi(t_a(i)h)B_a^{-1}\cdot B_a\pi(u)B_b^{-1}$, so they transport induced spaces as $\mathcal J_a$
followed by induction. On the input and output fibres the respective multipliers are bounded with
bounded inverses; computing on finitely supported vectors in these fibres with
$\pi(h)\pi(h^{-1}g)=\pi(g)$ and extending by continuity, $x_{i,g}=\pi(g)B_b^{-1}y_{i,g}$ implies
\begin{equation}\label{eq:twist-componentwise}
(\conv{\tw L\pi}x)_{j,g}=\pi(g)B_b^{-1}(\conv Ly)_{j,g}
\end{equation}
componentwise. So $\mathcal J$ maps families carried by $L$ to families carried by $\tw L\pi$, and
carried families of $L$ attaining equality give $\vnr G(\tw L\pi)\le d\vnr G(L)$ by
\eqref{eq:twist-carried-bound}.

Conversely let $d>0$, and for $W'\in\mathcal S_{H_a}(J_a\times\{0,\dots,d-1\})$ let
$S_tW'=S^{\mathcal J_a}_tW'$ be the greatest maximiser of
$\dimG{H_a}(W'\cap\mathcal J_aX)/d-t\dimG{H_a}(X)$ over all $X\in\mathcal S_{H_a}(J_a)$, given by
\cref{lem:twisted-selection}(a). It does not depend on $B_a$, and as $\mathcal J_a$ preserves the whole
space, the proof of \cref{prop:selection}(c) shows that its averages over $t=j/n$ tend to
$\dimG{H_a}(W')/d$. By \eqref{eq:twist-componentwise} and the bijectivity of $y\mapsto x$, the block
operators $T=L^u_{ab}$ and $T'=(\tw L\pi)^u_{ab}$ satisfy both hypotheses of
\cref{lem:twisted-selection}(b) for the transformations of the space induced to $H_b$ and of the
output fibre; so if $(\tw L\pi)^u_{ab}$ maps the induced space of $W'$ into $Y'$, then $L^u_{ab}$ maps the
selection of the induced space into $S_tY'$. Moreover $S_t$ commutes with induction along an injective
$\phi\colon K\to H$, for a unitary representation of $H$: pulled back to $E=\Z^H\rtimes H$, the
representation is preserved by the separating endomorphisms of the proof of
\cref{lem:induction-selection}, which fix $\phi(K)$; so they fix $S_t$ of a space induced from $K$,
whose projection columns thus vanish outside $\phi(K)$; its restriction is admissible, every closed
right-invariant subspace being so, and the comparison step of that proof applies. Hence for $W',Y'$
attaining equality in \eqref{eq:twist-carried-bound} for $\tw L\pi$ the families $S_tW'_a$, $S_tY'_b$
are carried by $L$, and \eqref{eq:twist-lower} holds.
\end{proof}

For $\pi\colon V\to\GL_d(\C)$, a closed right-invariant $Y\subseteq\ltwo{(\iota\times\{0,\dots,d-1\})
\times V}$ is a \emph{twist} of $X\in\Lk\C(V;\iota)$ if $\dist(\langle A_n|B_n\rangle,X)\to0$ and
$\dist(\langle\tw{A_n}\pi|\tw{B_n}\pi\rangle,Y)\to0$ for some matrices $A_n,B_n$ over $\C[V]$.

\begin{lemma}\label{lem:tree-transfer}
\begin{enumerate}[label=(\alph*)]
\item If $\pi\colon V\to\GL_d(\C)$ satisfies the matrix identity, every $X\in\Lk\C(V;\iota)$ has exactly
one twist $\tw X\pi$, $\dimG V(\tw X\pi)=d\dimG V(X)$ and $\dist(\tw X\pi,\tw{{X'}}\pi)=d\dist(X,X')$; and
for closed right-invariant $W\subseteq\ltwo{(\iota\times\{0,\dots,d-1\})\times V}$ and $t\in\R$,
$X\mapsto\dimG V(W\cap\tw X\pi)/d-t\dimG V(X)$ (read as $-t\dimG V(X)$ if $d=0$) has a greatest maximiser $P^\pi_tW$ on $\Lk\C(V;\iota)$.
\item Let $G$ have a tree action, $\pi\colon G\to\GL_d(\C)$ and $K\le\Stab Gx$ for every vertex $x$.
Suppose that the restriction $\pi_x$ of $\pi$ to $\Stab Gx$ satisfies the matrix identity, that
$P^{\pi_x}_t(\induce W{\Stab Gx})=\induce{(P^{\pi_xi}_tW)}{\Stab Gx}$ for every injective
$i\colon F\to\Stab Gx$ with $K\le i(F)$ and $\pi_xi$ satisfying the matrix identity, and that for
adjacent $x,y$ selection over $\C$ in $\Stab Gx$ commutes with induction from $\Stab Gx\cap\Stab Gy$.
Then $\pi$ satisfies the matrix identity.
\item If $G$ has a tree action such that for every vertex $x$ and every $f\colon F\to\Stab Gx$ with
locally indicable kernel, $\vnr F$ is maximal on $\C[F]$ and every homomorphism $F\to\GL_e(\C)$
satisfies the matrix identity, then every $\pi\colon G\to\GL_d(\C)$ satisfies it.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:completion}(a),(b) and the matrix identity, twisting a system multiplies by $d$ the
dimension of its projected kernel and of the intersection with another one, hence distances. For
$\dist(\langle A_n|B_n\rangle,X)<2^{-n}$ the twisted kernels $Y_n$ satisfy
$\dist(Y_n,Y_{n+1})\le2d\,2^{-n}$; by modularity the join of $Y_n$, $n\ge m$, exceeds $Y_m$ in
dimension by at most $4d\,2^{-m}$, and the meet of these joins is a limit of $(Y_n)$ by
\cref{lem:facts}\ref{facts:lattice}. Limits give the formulas and uniqueness. On projected systems the
inverse image under $\conv M$ is obtained by replacing $A$ by $AM$, as
$\conv M^{-1}\langle A|B\rangle=\langle AM|B\rangle$; this commutes with twisting, since
$\tw{(AM)}\pi=\tw A\pi\tw M\pi$, and the nonexpansion estimate of \cref{lem:completion}(b) for inverse
images passes the identity $\tw{(\conv M^{-1}X)}\pi=\conv{\tw M\pi}^{-1}\tw X\pi$ to limits. The same
argument shows that, for induction along an injective $i$ with $\pi i$ satisfying the matrix identity,
the twist of an induced space is the space induced from the twist by $\pi i$, and meets are preserved because the meet of two projected
kernels is the projected kernel of the stacked system and the stacked systems converge
simultaneously. Hence $X\mapsto\tw X\pi$ is monotone, preserves meets, joins (by the dimension formula
and modularity), $0$ and the whole space, and turns $\conv MX\subseteq X'$ into
$\conv{\tw M\pi}\tw X\pi\subseteq\tw{{X'}}\pi$. If $d=0$ every twist is $0$, the objective is
$-t\dimG V(X)$, its greatest maximiser is the whole space for $t\le0$ and $0$ for $t>0$, and its
averages over $t=j/n$ equal $\card\iota/n$, which tend to $0$. For $d>0$ the proof of
\cref{lem:twisted-selection} on $\Lk\C(V;\iota)$ in place of all closed right-invariant subspaces, with
$F(X)=\tw X\pi$, gives $P^\pi_tW$, with averages tending to $\dimG V(W)/d$ and
$\conv MP^\pi_tW\subseteq P^\pi_tW'$ whenever $\conv{\tw M\pi}W\subseteq W'$: the first hypothesis of
\cref{lem:twisted-selection}(b) is the last property above, and the second follows from
$\tw{(\conv M^{-1}Y)}\pi=\conv{\tw M\pi}^{-1}\tw Y\pi$.

(b) For $d>0$, $A\mapsto\vnr G(\tw A\pi)/d$ is a Sylvester matrix rank, twisting being a ring
homomorphism into $d\times d$ matrices, and agrees with $\vnr G$ on every $\C[\Stab Gx]$; the complex
case of \cref{thm:tree-comparison}(1) gives $\vnr G(\tw A\pi)\le d\vnr G(A)$, and for $d=0$ both sides
vanish. Conversely let $W',Y'$ attain equality in \eqref{eq:twist-carried-bound} for $\tw L\pi$, $L$ an
incidence matrix (\cref{lem:incidence}(b)). As $H_a$ lies in a vertex stabiliser, $\pi$ satisfies the
matrix identity on it; put $W_a(t)=P^\pi_t(D_a^{-1}W'_a)$, with $D_a$ multiplying coordinate $i$ by
$\pi(t_a(i))$, and likewise $Y_b(t)$. A nonzero block has $u^{-1}H_au\subseteq H_b$
(\cref{lem:orbit-coordinates}(c)), and $K\subseteq u^{-1}H_au$: since $K$ fixes every vertex, it lies in
the conjugate $u^{-1}H_au$ of a vertex or edge stabiliser.
For $j(h)=u^{-1}hu$ the restricted output representation is $\pi(u)^{-1}\pi(h)\pi(u)$. Thus the
normalisation of the induced input fibre uses the multipliers
$\pi(t_a(i)u)^{-1}=\pi(u)^{-1}\pi(t_a(i))^{-1}$. Conjugacy invariance of twisted selection, followed by
the assumed induction identity, identifies the induced space of $W_a(t)$ with a twisted selection in
$H_b$, which $L^u_{ab}$ maps into $Y_b(t)$ by (a) and \eqref{eq:twist-componentwise}. So $W(t),Y(t)$
are carried by $L$, and \eqref{eq:twist-lower} holds.

(c) Take $K=1$. The identity map gives the matrix identity on $\Stab Gx$, and $\Pre\C(\Stab Gx)$
with the complex case of \cref{lem:induction-selection} the condition on edges. For an injective
$i\colon F\to V=\Stab Gx$, $E=\Z^V\rtimes V$ inherits the hypothesis, since groups mapping to $E$ with
locally indicable kernel map so to $V$. The separating endomorphisms of $E$ fix $i(F)$ and preserve
$\pi_x$ after the projection, so they fix the twisted selection of a space induced from $F$,
which is thus induced from its restriction $Z$; and $Z\in\Lk\C(F;\iota)$, since a member of
$\Lk\C(E;\iota)$ is its own selection at $t=1$ and selection in $E$ commutes with induction. Comparing
objectives through $E$ and $V$ gives the condition of (b).
\end{proof}

\begin{proof}[Proof of the first two assertions of \cref{thm:C}(1)]\leavevmode
\paragraph{Preimages of $\Lp$.} Let $\mathcal P'$ be the class of $V$ such that every
$f\colon F\to V$ with locally indicable kernel has $\vnr F$ maximal and the matrix identity for every
representation of $F$. Maximality passes through the rules of $\Lp$ as in
\cref{thm:tree-comparison}(2) over $\C$; the matrix identity holds if $V$ is VLI,
as $F$ is then VLI (\cref{prop:li-comparison}\ref{licomp:base}), passes to isomorphic groups and subgroups by composing $f$ with the inclusion, to directed unions by
finite supports, to amenable quotients by \cref{lem:coamenable}\ref{coam:coamenable} for the
co-amenable $f^{-1}(K)$, and to tree actions by \cref{lem:tree-transfer}(c) for the pulled-back action.
So $\Lp\subseteq\mathcal P'$, which gives the assertions and the $\Lp$ case of \cref{thm:D}.
\end{proof}

\begin{proof}[Proof of \cref{thm:E}(2)]
LI groups $H$ satisfy $\De1H$ (\cref{prop:relative-integrality}\ref{relint:kernel} for the identity,
$\De1{\{1\}}$ holding as $\vnr{\{1\}}$ is the ordinary rank), and, as $H\in\Lcl$ satisfies $\Pre\C$, selection over $\C$
commutes with induction into them (\cref{lem:induction-selection} over $\C$), so
\cref{prop:discrete-tree}(a) with $e=1$ applies.
\end{proof}

\section{Keeping a normal subgroup fixed}\label{sec:relative}


\Cref{prop:relative-induction} completes \cref{thm:D} and \cref{thm:E}(4),
gives \cref{thm:preimages}, and is the relative comparison used for $\clB$
in \cref{thm:C}(2) and (3). \Cref{subsec:proof-E3} proves \cref{thm:E}(3).

Let $k\subseteq\C$ be a subfield and $\iota$ the inclusion of a subgroup $K\le G$. The subgroup
$K$ is a \emph{transfer subgroup} of $G$ if every Sylvester matrix rank $s$ on $\C[G]$ with
$\vnr G\le s$ and $s(\iota A)=\vnr K(A)$ for all matrices $A$ over $\C[K]$ equals $\vnr G$, and
every $\pi\colon G\to\GL_d(\C)$ for which $\pi\iota$ satisfies the matrix identity of \eqref{eq:T}
satisfies it. Let $p\colon G\to Q$ be a homomorphism and $K\lhd G$ with $K\le\ker p$. In the
following scheme $K$ has the name in the first column if it satisfies the hypothesis in the second
for all groups $L$ and homomorphisms $r\colon L\to G$ with $pr=1$:
\begin{center}
\begin{tabular}{@{}p{0.2\linewidth}p{0.4\linewidth}p{0.32\linewidth}@{}}
name of $K$ & hypothesis on $K$ & conclusion\\[2pt]
$p$-relative & $r^{-1}(K)$ is a transfer subgroup of $L$ &
  (R1) $K$ is a transfer subgroup of $G$\\[2pt]
$(p,k)$-relative & $\tauk k$ on $k[L]$ is relatively maximal over $r^{-1}(K)$ &
  (R2) $\tauk k$ on $k[G]$ is relatively maximal over $K$\\[2pt]
integrally $p$-relative & $K$ is $p$-relative, $\De1K$ holds, and $\De1{r^{-1}(K)}$ implies $\De1L$ &
  (R3) (R1) holds, $\De1G$ holds, and (R2) holds if $K$ is also $(p,k)$-relative
\end{tabular}
\end{center}
The group $Q$ \emph{transfers}, \emph{transfers over $k$} or \emph{transfers integrally over $k$}
if for all groups $G$ and homomorphisms $p\colon G\to Q$ every $K$ with the name of the first,
second or third line satisfies the conclusion (R1), (R2) or (R3) of that
line.

\begin{proposition}\label{prop:relative-induction}
Let $Q$ be a group.
\begin{enumerate}[label=(\alph*)]
\item If $Q\in\clB$, then $Q$ transfers, and $Q$ transfers over $k$ for every subfield
$k\subseteq\C$.
\item If $Q\in\clQ$, then $Q$ transfers integrally over $k$ for every subfield $k\subseteq\C$.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode
\paragraph{Transfer subgroups.} (i) $G$ is a transfer subgroup of $G$. (ii) If $L$ is one of
$G$ and $K\cap L$ one of $L$, then $K$ is one of $G$: the restriction of $s$ to $\C[L]$ dominates
$\vnr L$ and agrees with $\vnr{K\cap L}$ on $\C[K\cap L]$ by \cref{lem:facts}\ref{facts:injective},
so it equals $\vnr L$ and $s=\vnr G$; the matrix identity passes from $K$ to $K\cap L$, to $L$ and
to $G$. (iii) Co-amenable subgroups are transfer subgroups by \cref{lem:coamenable}, in particular
kernels of homomorphisms with amenable image. (iv) For $q\colon G\to\Free(\alpha)$, $\ker q$ is
one: through $q$, $G$ acts on the Cayley tree of $\Free(\alpha)$ with all stabilisers equal to
$\ker q$, and \cref{thm:tree-comparison} and \cref{lem:tree-transfer} apply. (v) If every finite subset of $G$ lies in a subgroup $L$
with $K\cap L$ a transfer subgroup of $L$, then $K$ is one of $G$, by the argument of (ii) applied to an $L$
containing the supports of a given matrix. All this holds for $\tauk k$ and relative maximality.

\paragraph{Quotient steps.} For trivial $Q$ take $r=\mathrm{id}_G$, which integrally also gives
$\De1G$. If $i\colon H\to Q$ is injective and $Q$ transfers, so does $H$, as $p$-relative
implies $ip$-relative. For a directed union and for $L\lhd Q$ with $Q/L$ amenable
argue as in the proof of \cref{thm:tree-comparison}: $K$ is relative for the restriction
$p^{-1}(L)\to L$, which settles unions by (v), and in the extension
$p^{-1}(L)=\ker(G\to Q/L)$ is co-amenable, so (iii) and (ii) apply. The same holds over $k$.
Integrally, $\De1{\cdot}$ passes to directed unions, and for $Q/L$ LI \cref{prop:relative-integrality}
gives $\De1G$ from $\De1{p^{-1}(L)}$, while \cref{prop:li-comparison}\ref{licomp:relative} and
\cref{prop:relative-integrality}\ref{relint:twist} make $p^{-1}(L)$ a transfer subgroup over which $\tauk k$ is relatively maximal.

In each construction below we assume the hypothesis on $K$ of the line of the scheme in question:
$p$-relativity for (R1), $(p,k)$-relativity for (R2), and integral $p$-relativity for (R3); for the
conclusion (R2) contained in (R3) we assume both of the latter two.

\paragraph{Lifting the tests.} Let $K$ be $p$-relative, $a\colon F\to G$ a homomorphism,
$J\lhd F$ with $J\le a^{-1}(K)$, and suppose that $s^{-1}(J)$ is a transfer subgroup of $L$ for
every $s\colon L\to F$ with $as(L)\subseteq K$. Then $J$ is $pa$-relative: for $pas=1$,
$(as)^{-1}(K)$ is a transfer subgroup of $L$ meeting $s^{-1}(J)$ in a transfer subgroup of it, by
the hypothesis for the restriction of $s$, and (ii) applies. The same holds over $k$ when $K$ is
$(p,k)$-relative and the hypothesis on $J$ is relative maximality of $\tauk k$. If $K$ is integrally
$p$-relative, $\De1J$ holds and $\De1{s^{-1}(J)}$ implies $\De1L$ for every $s$ with
$as(L)\subseteq K$, then $J$ is integrally $pa$-relative: for $pas=1$ with $\De1{s^{-1}(J)}$ put
$L_0=(as)^{-1}(K)$; the assumption applied to the restriction of $s$ to $L_0$, whose preimage of $J$
is $L_0\cap s^{-1}(J)$, which satisfies $\De1{L_0\cap s^{-1}(J)}$ by \cref{lem:facts}\ref{facts:injective}, gives
$\De1{L_0}$, and integral $p$-relativity of $K$ gives $\De1L$.

\paragraph{The shift extension.} Let $E=\Z^{G/K}\rtimes G$, the functions $G/K\to\Z$ with $G$
acting by left translation through $G/K$, with projection $\varpi\colon E\to G$, section $\sigma$
and $K_E=\{(0,g):g\in K\}$, the kernel of $E\to\Z^{G/K}\rtimes(G/K)$. If $s\colon L\to E$ has
$\varpi s(L)\subseteq K$, the first coordinate of $s$ is a homomorphism $L\to\Z^{G/K}$, because
$K$ acts trivially on $G/K$, and its kernel is $s^{-1}(K_E)$. Abelian groups are amenable: for
finite $S$ and integers $n\ge1$ let $P_n$ be the set of products $\prod_{t\in S}t^{e_t}$ with
$0\le e_t<n$; then $0<\card{P_n}\le n^{\card S}$, so some $n\ge1$ has
$\card{P_{n+1}}\le(1+\eta/2)\card{P_n}$, and
$P_n\cup tP_n\subseteq P_{n+1}$ gives $\card{tP_n\symd P_n}\le2(\card{P_{n+1}}-\card{P_n})\le
\eta\card{P_n}$ for $t\in S$. By (iii), $K_E$ is $p\varpi$-relative and $(p\varpi,k)$-relative.
Integrally, $K_E\cong K$, and $\Z^{G/K}$ is LI, since a nontrivial finitely generated subgroup has
a coordinate on which evaluation is a nonzero homomorphism to $\Z$; so
\cref{prop:relative-integrality} turns $\De1{s^{-1}(K_E)}$ into $\De1L$.

\paragraph{The double.} Let $i\colon F\to G$ be injective with $K\le i(F)$, let $\dbl=G*_FG$ with
inclusions $i_0,i_1$ and fold $\phi$, and put $K_0=i_0(K)$; as $K\lhd G$ and $i_0,i_1$ agree on
$K$, both copies normalise $K_0$, so $K_0\lhd\dbl$. Under the free-letter map
$\dbl\to\Free(G/i(F))\rtimes G$ of the proof of \cref{lem:induction-selection}, an element whose
fold lies in $K$ acts trivially on $G/i(F)$, as $y^{-1}gy\in K\le i(F)$ for $g\in K$. So for
$s\colon L\to\dbl$ with $\phi s(L)\subseteq K$ the free component of $s$ is a homomorphism, with
kernel $s^{-1}(K_0)$, since an element with trivial free component is the first copy of its fold.
By (iv), $K_0$ is $p\phi$-relative and $(p\phi,k)$-relative; integrally, $K_0\cong K$ and free
groups are LI.

\paragraph{The vertex step.} Suppose that $Q$ transfers, $K$ is $p$-relative and $K\le i(F)$ for an
injective $i\colon F\to G$. The hypothesis on $Q$ for the double makes $K_0$ a transfer subgroup
of $\dbl$, so $\vnr\dbl$ is relatively maximal over $K_0$, and \cref{lem:reflection}
applies. This holds in particular for $\sigma i$ and $K_E\le\sigma i(F)$; the endomorphisms of
\cref{lem:induction-selection} for $\Z^{G/K}\rtimes(G/K)$ lift to injective endomorphisms of $E$
fixing $\sigma i(F)$, preserving the coordinate in $G$ and missing a given $x\notin\sigma i(F)$.
With these two inputs the argument of \cref{lem:induction-selection} gives
$\Sel t{\induce WG}=\induce{(\Sel tW)}G$ for all $W$ and $t$. If $\pi$ has the matrix identity on
$G$ and on $F$, so does $\pi\varpi$ on $E$, as $K_E$ is a transfer subgroup; the twisted greatest
choice of \cref{lem:tree-transfer} for $\induce WE$ is fixed by the separating endomorphisms, hence
induced from its restriction to $F$, which reflection puts in the completed lattice, and twisted
selection commutes with induction from $F$ to $G$. Over $k$,
\cref{lem:reflection} uses the relative maximality of $\tauk k$ on $\dbl$ over $K_0$; integrally,
the integral tests for $K_E$ and $K_0$.

\paragraph{The tree step.} Let $Q$ act on a tree with every $\Stab Qv$ transferring and let $G$
act through $p$, so $\Stab Gv=p^{-1}(\Stab Qv)\supseteq K$. Then $K$ is relative for
$\Stab Gv\to\Stab Qv$, hence a transfer subgroup of $\Stab Gv$, and the vertex step for
$\Stab Qv$ gives ordinary and twisted selection commuting with induction from subgroups of
$\Stab Gv$ containing $K$, in particular from edge stabilisers. A rank $s$ dominating $\vnr G$
and agreeing on $\C[K]$ agrees on every $\C[\Stab Gv]$ by the argument of (ii), and
\cref{thm:tree-comparison}(1) gives $s\le\vnr G$; a $\pi$ with the matrix identity on $K$ has it on
every $\Stab Gv$, and \cref{lem:tree-transfer}(b), whose hypothesis on twisted selection is the
twisted part of the vertex step, gives it on $G$. For the comparison over $k$, where every $\Stab Qv$ transfers over $k$, the vertex step is
run with $(p\varpi,k)$-relativity of $K_E$, $(p\phi,k)$-relativity of $K_0$ and
\cref{lem:reflection} over $k$, which gives selection over $k$ commuting with induction from edge
stabilisers, and \cref{thm:tree-comparison}(1) over $k$ concludes. Integrally, $\De1G$ follows from $\De1{\Stab Gv}$ by the
proof of \cref{prop:discrete-tree}(a) with $e=1$, which uses selection only along edge inclusions.

Hence each of the three properties defines a class satisfying the closure rules of $\clB$ (of
$\clQ$ for the third), and (a) and (b) follow by minimality.
\end{proof}

\begin{corollary}\label{cor:B-extension}
Let $G$ lie in the universe $\max(u,v)$, $H\in\clB$ in the universe $v$, and let $f\colon G\to H$ have
$\ker f\in\clB$. Then $G\in\clB$.
\end{corollary}

\begin{proof}
For trivial $H$, $G\cong\ker f$, and unions, tree actions and amenable quotients of $H$ pull back along
$f$ to the same operations on preimages.
\end{proof}

\begin{proof}[Proof of \cref{thm:D} and \cref{thm:E}(4)]
For $K\lhd G$ with quotient map $q$, every $r$ with $qr=1$ has $r^{-1}(K)=L$, so $K$ is
$q$-relative, $(q,k)$-relative and, if $\De1K$, integrally $q$-relative. By
\cref{prop:relative-induction}, $K$ is a transfer subgroup if $G/K\in\clB$, or if $G/K\in\clQ$ and
$\De1K$, in which case also $\De1G$ and $\tauk k$ is relatively maximal over $K$ for every $k$:
this is \cref{thm:E}(4). As $\pi$ is trivial on $\ker\pi$, it suffices that $\ker\pi$ is a transfer
subgroup: by \cref{lem:coamenable}\ref{coam:coamenable} if $\pi(G)$ is amenable, and if $\pi(G)\in\clB$ because \cref{cor:B-extension} for the injective map $G/\ker\pi\to\pi(G)$, whose kernel is trivial, gives $G/\ker\pi\in\clB$. The remaining alternatives are \cref{lem:separate-unitarizers},
\cref{lem:coamenable} and the proof of \cref{thm:C}(1). Substituting the matrix identity for $X$
and $Y$ into the Betti identity gives its right side.
\end{proof}

\begin{theorem}\label{thm:preimages}
Let $H$ and $Q$ be groups with $Q\in\clT$, let $p\colon H\to Q$ be a homomorphism and let $e>0$ be
an integer.
\begin{enumerate}[label=(\alph*)]
\item $\De eH$ holds if and only if $\De e{p^{-1}(F)}$ holds for every finite subgroup $F\le Q$.
\item If $Q$ is torsion-free, then $\De eH$ holds if and only if $\De e{\ker p}$ holds.
\item If $\De e{p^{-1}(F)}$ and $\CV\C{p^{-1}(F)}$ hold for every finite subgroup $F\le Q$, then
$\CV\C H$ holds.
\item If $Q$ is torsion-free and $\De e{\ker p}$ and $\CV\C{\ker p}$ hold, then $\CV\C H$ holds.
\item Every torsion-free group in $\clT$ lies in $\clQ$.
\end{enumerate}
\end{theorem}

\begin{proof}\leavevmode
\paragraph{Selection on pulled-back trees.} Every $Q\in\clT$ transfers. For finite $Q$ and a
$p$-relative $K$, $\ker p$ has finite index, so it is a transfer subgroup of $H$ by
\cref{lem:coamenable}\ref{coam:coamenable}, and $K$ is a transfer subgroup of $\ker p$ by the
hypothesis applied to the inclusion of $\ker p$, so (ii) of the proof of
\cref{prop:relative-induction} applies; directed unions and tree actions are the quotient and tree
steps of that proof. Hence, if $Q$ acts on a tree with all stabilisers in $\clT$ and $H$ acts
through $p$, the vertex step with $K=\ker p$, which is relative for $\Stab Hx\to\Stab Qx$, shows
that selection over $\C$ in $\Stab Hx$ commutes with induction from $\Stab Hx\cap\Stab Hy$ for
adjacent $x,y$.

\paragraph{Induction on $Q$.} Let $P$ be a property of groups that is invariant under isomorphisms,
holds for a group that is the directed union of subgroups with $P$, and holds for a group with a
tree action whose stabilisers have $P$ whenever selection over $\C$ commutes with induction along
the edge inclusions. Then $P(H)$ holds as soon as $P(p^{-1}(F))$ holds for every finite $F\le Q$. We
prove this for all $H$ and $p$ by induction on $Q\in\clT$; it passes to isomorphic $Q$. For finite
$Q$ take $F=Q$. If $Q$ is the directed union of subgroups $S$ with the assertion, the
$p^{-1}(S)$ form a directed cover of $H$, and each has $P$ by the assertion for the restriction
$p^{-1}(S)\to S$, since a finite subgroup of $S$ is one of $Q$. If $Q$ acts on a tree with
stabilisers in $\clT$ satisfying the assertion, then $H$ acts through $p$ with stabilisers
$p^{-1}(\Stab Qx)$, which have $P$ for the same reason, and the selection hypothesis is the previous
paragraph.

\paragraph{The five assertions.} For (a) take $P=\De e{\cdot}$: the tree step under the selection
hypothesis is the proof of \cref{prop:discrete-tree}(a), which uses selection only along edge
inclusions; the converse is \cref{lem:facts}\ref{facts:injective}. For (c) take $P$ the conjunction
of $\De e{\cdot}$ and $\CV\C{\cdot}$, carried simultaneously: at a tree the common denominator $e$
of the stabilisers gives $\De eH$ as in (a) and, with $\CV\C{\cdot}$ on the stabilisers,
\cref{prop:discrete-tree}(b) for $k=\C$ gives $\CV\C H$. If $Q$ is torsion-free, every finite $F\le Q$ is
trivial and $p^{-1}(F)=\ker p$, so (a) and (c) give (b) and (d). For (e) take $p$ the identity of a
torsion-free $G\in\clT$ and $P$ membership in $\clQ$, which is closed under isomorphisms, directed
unions and all tree actions; the finite subgroups of $G$ are trivial, hence LI and in $\clQ$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:E}(3)}{Theorem E(3)}}\label{subsec:proof-E3}

Recall from the paragraph `Preimages of $\Lp$' of the proof of the first two assertions of
\cref{thm:C}(1) in \cref{sec:twist} the class $\mathcal P'$ of groups $V$ such that every
$f\colon F\to V$ with locally indicable kernel has $\vnr F$ maximal and the matrix identity for
every representation of $F$; the tree step of that proof shows, by \cref{thm:tree-comparison}(2) over
$\C$ for maximality and \cref{lem:tree-transfer}(c) for the pulled-back action for the matrix
identity, that a group with a tree action whose stabilisers lie in $\mathcal P'$ lies
in $\mathcal P'$.

\begin{proof}[Proof of \cref{thm:E}(3)]
Call $D\le G$ \emph{good} if $\De1D$ and $D\in\mathcal P'$, and say that $p\colon F\to G$
\emph{preserves good preimages} if every $p^{-1}(D)$ with $D$ good is good. This holds for composites,
injective maps and restrictions $p^{-1}(S)\to S$, and for maps injective on the stabilisers of a tree
action of $F$, by \cref{prop:discrete-tree}(a), \cref{lem:induction-selection} and the tree step of
the proof of the first two assertions of \cref{thm:C}(1) in \cref{sec:twist}, applied to $p^{-1}(D)$.
If $G$ permutes a set $\alpha$, the projection of
$\Free(\alpha)\rtimes G$ is such a map for the Cayley tree of $\Free(\alpha)$, with
$(w,g)x=w\,g(x)$ and stabilisers $\{(x\,g(x)^{-1},g)\}$; so is the fold $F*_HF\to F$, through the
injective $\theta$ of the proof of \cref{lem:induction-selection}. Let
\[
\begin{aligned}
\mathcal R=\bigl\{G:\ &\text{every }p\colon F\to G\text{ preserving good preimages gives }\De1F,\
\vnr F\text{ maximal on }\C[F]\\
&\text{and the matrix identity for every }\pi\colon F\to\GL_d(\C)\bigr\}.
\end{aligned}
\]
If $G\in\mathcal R$ and $p\colon F\to G$ preserves good preimages, then $F\in\mathcal R$, because a
composite of maps preserving good preimages preserves good preimages; so the defining conclusion of
$\mathcal R$ is available for every group mapping to $F$ by a map preserving good preimages. Below this
is used for a pulled-back vertex group $V$, which maps to the original vertex group by a restriction
of $p$, for its separating extension $E$ and for the double of $E$.

The class $\mathcal R$ contains the good groups, so the torsion-free VLI groups $H$ with $\De1H$,
and is closed under isomorphisms, subgroups, directed unions and, by
\cref{prop:relative-integrality}\ref{relint:kernel},\ref{relint:twist} and, for maximality,
\cref{prop:li-comparison}\ref{licomp:compare} with $E=\C$ and $r=\vnr F$, a dominating rank
agreeing with $r$ on $p^{-1}(K)$ by maximality there, extensions with LI quotient. For a tree action
with stabilisers in $\mathcal R$ pulled back to $F$, for a stabiliser $V$ and $J\le V$ put
$E=\Free(\N\times V/J)\rtimes V$, whose projection and fold of $E*_JE$ preserve good preimages. An
$x=(w,g)\notin J$ is missed by an injective endomorphism fixing $J$ and the projection: if $w\ne1$,
shift all first indices beyond those in $w$; otherwise $g\notin J$: shift by one and conjugate by the
letter $(0,J)$, as killing the letters of positive index would identify $(0,J)$ with $(0,gJ)$. With
\cref{lem:reflection}(b) over $\C$ for $E*_JE$, the arguments of \cref{lem:induction-selection} and
\cref{lem:tree-transfer}(c) show that selection and twisted selection in $V$ commute with induction,
and \cref{prop:discrete-tree}(a), \cref{thm:tree-comparison}(1) and \cref{lem:tree-transfer}(b) give
the three properties. So $\clC\subseteq\mathcal R$; take $p$ the identity.
\end{proof}

\section{Three approximation theorems from one limit rank}\label{sec:limits}


This section proves the limit in \cref{thm:C}(1) and (2), (3). Its main principle is
\cref{cor:common-target}(1): when the von Neumann rank on the group ring of the image of $q$ is
maximal, every family of marked homomorphisms, commuting actions or tracial representations that
satisfies its test for $q$ converges to $q$; the limits in \cref{thm:C} and
\cref{cor:common-target}(2) are applications of it, and the relative statements rest on
\cref{prop:relative-induction}. In
each model the ranks along an ultrafilter converge to a Sylvester matrix rank on $\C[F]$; it
descends to the image of $q$ because it vanishes on each $g-1$ with $q(g)=1$, and one test column
per row shows that it dominates the von Neumann rank there.

In \cref{def:marked,def:commuting,def:tracial}, $F$ and $G$ are groups, $q\colon F\to G$, and $l$ is
a filter, possibly improper, on a set $I$.

\begin{definition}\label{def:marked}
Homomorphisms $p_i\colon F\to Q_i$ ($i\in I$) \emph{converge in rank} to $q$ along $l$ if
$\vnr{Q_i}(p_iA)\to\vnr G(qA)$ along $l$ for all $m,n$ and $A\in\Mat mn{\C[F]}$.
\end{definition}

\begin{definition}\label{def:commuting}
A \emph{commuting action} $X$ of $F$ consists of a group $H$ acting on a set $W$,
$n\ge1$, $s_0,\dots,s_{n-1}\in W$, a bijection $e\colon\{0,\dots,n-1\}\times H\to W$ with
$e(j,h)=h^{-1}s_j$, and a homomorphism $p\colon F\to\Perm(W)$ with $p(g)(hx)=h\,p(g)x$. For
$A\in\Mat{m}{m'}{\C[F]}$ let $X(A)\in\C[H]^{(\{0,\dots,m-1\}\times\{0,\dots,n-1\})\times(\{0,\dots,m'-1\}\times\{0,\dots,n-1\})}$
have entry $\sum_g A_{ij}(g)\,\ind{t=a}\,h$ at $((i,a),(j,b))$, where
$(t,h)=e^{-1}(p(g)s_b)$, and put $b_X(A)=\vnr H(X(A))/n$. Restriction along
$\iota\colon L\to F$ replaces $p$ by $p\iota$. A family $(X_i)_{i\in I}$ satisfies
\emph{test~(X)} for $q$ along $l$ if for every finite $S\subseteq F$ and $\epsilon>0$, eventually
along $l$ some $P\subseteq\{0,\dots,n_i-1\}$ with $\card P\ge(1-\epsilon)n_i$ satisfies
$p_i(g)s_j=s_j\iff q(g)=1$ for all $j\in P$ and $g\in S$.
\end{definition}

\begin{definition}\label{def:tracial}
A \emph{tracial representation} $Y$ of $F$ consists of a complex Hilbert space $E$, with inner
product linear in the second variable, a unit vector $\xi$, a set $S$ of bounded operators on $E$
closed under adjoints such that $\ip{\xi}{ab\xi}=\ip{\xi}{ba\xi}$ for all bounded $a,b$ commuting
with every element of $S$, and a unital homomorphism $\pi$ from $F$ to the monoid of bounded
operators on $E$ commuting with every element of $S$, with $\pi(g)^*=\pi(g^{-1})$. Extend $\pi$
linearly to $\C[F]$, let $\pi(A)\colon E^{n}\to E^{m}$ act by
$(\pi(A)x)_i=\sum_j\pi(A_{ij})x_j$ on Hilbert sums, and put
$b_Y(A)=\sum_{i<m}\nrm{\proj{\cl{\ran\pi(A)}}(\xi e_i)}^2$, where $\xi e_i$ has $\xi$ at coordinate
$i$ and $0$ elsewhere. Restriction along $\iota\colon L\to F$ replaces $\pi$ by $\pi\iota$. A
family $(Y_i)_{i\in I}$ satisfies \emph{test~(Y)} for $q$ along $l$ if
$\ip{\xi_i}{\pi_i(g)\xi_i}\to\ind{q(g)=1}$ for all $g\in F$ and $b_{Y_i}(g-1)\to0$ for all
$g\in\ker q$, with $g-1$ read as a $1\times1$ matrix, both along $l$. For a family of
commuting actions or of tracial representations, with $b_i=b_{X_i}$ or $b_i=b_{Y_i}$, the family
\emph{converges} to $q$ along $l$ if
\begin{equation*}\label{eq:L}
b_i(A)\longrightarrow\vnr G(qA)\ \text{along }l\qquad\text{for all }m,n\text{ and }A\in\Mat mn{\C[F]}.\tag{L}
\end{equation*}
\end{definition}

For $q\colon F\to G$ we write $q$ also for the ring map $\C[F]\to\C[G]$ and for its entrywise
action on matrices. For $x\in\C[F]^n$ let $u_q(x)\in\ltwo{\{0,\dots,n-1\}\times G}$ have
coordinate $(j,g)$ the coefficient of $q(x_j)$ at $g$; then $\conv{qA}u_q(x)=u_q(Ax)$, and these
vectors are dense if $q$ is surjective. Put $\phi(v,y)=2\,\mathrm{Re}\ip vy-\nrm y^2$. For $y$ in a
subspace $V$, $\phi(v,y)\le\nrm{\proj{\cl V}v}^2$ since $\nrm{\proj{\cl V}v-y}^2\ge0$, and by
continuity the supremum over $y\in V$ is $\nrm{\proj{\cl V}v}^2$. With $v_j=\delta_{j,1}$ put
$\Phi_q(C)=\sum_{j<m}\phi(v_j,u_q(C_{\cdot j}))$ for $C\in\Mat mm{\C[F]}$, $C_{\cdot j}$ its $j$th
column.

\begin{proof}[Proof of the limit in \cref{thm:C}(1) and of \cref{thm:C}(2) and (3)]\leavevmode
\paragraph{Three limit ranks.} Let $q$ be surjective and let a family satisfy its test for $q$
along $l$. To $i\in I$ we attach a Sylvester matrix rank $s_i$ on $\C[F]$. (M) In
the marked case $s_i(A)=\vnr{Q_i}(p_iA)$, by \cref{lem:facts}\ref{facts:sylvester}. (X) As $p(g)$ commutes with
$H$ and $e(a,h)=h^{-1}s_a$, $e^{-1}p(g)e(a,h)=(t,\gamma h)$ when $e^{-1}p(g)s_a=(t,\gamma)$. So the
matrix $\beta(g)\in\Mat nn{\C[H]}$ with single entry $\gamma$ in row $t$ of each column $a$ satisfies
$\beta(gg')=\beta(g)\beta(g')$, $\beta$ extends to a ring map with $X(A)=(\beta(A_{ij}))_{i,j}$, and
$s_i=b_{X_i}$ is $\vnr H/n$ on block matrices composed with $\beta$. (Y) $s_i=b_{Y_i}$. For
$V\subseteq E^n$ put $\dim V=\sum_j\nrm{\proj{\cl V}(\xi e_j)}^2$, so $\dim V+\dim V^\perp=n$. The
operators $\pi(A)$ commute with the diagonal action of $S$, and since $S$ is closed under adjoints so
do adjoints, composites, the inverses of $T^*T+\epsilon$ and range projections of such operators.
Their entries lie in the commutant of $S$, so the trace property of $\xi$ gives
$\mathrm{tr}(TU)=\mathrm{tr}(UT)$ for $\mathrm{tr}(V)=\sum_j\ip{\xi e_j}{V\xi e_j}$. As
$R_\ell(T)=T^*T(T^*T+\frac1{\ell+1})^{-1}$ tends strongly to the projection onto $(\ker T)^\perp$,
$\mathrm{tr}R_\ell(T^*)=\mathrm{tr}R_\ell(T)$ and $\cl{\ran T}=(\ker T^*)^\perp$ give
$\dim\ran T+\dim\ker T=n$. This yields $s_i(AB)\le s_i(B)$; $s_i(AB)\le s_i(A)$ and additivity are
clear, and for $U=\pi\bigl(\begin{smallmatrix}A&C\\0&B\end{smallmatrix}\bigr)$ the operator $T$,
$\proj{\cl{\ran U}}$ followed by the projection to the last block, has $\ran T\supseteq\ran\pi(B)$
and $\ker T\supseteq(\ran U)^\perp+\ran\pi(A)$, so
$s_i(A)+s_i(B)\le s_i\bigl(\begin{smallmatrix}A&C\\0&B\end{smallmatrix}\bigr)$.

For the remainder of the proof assume that $l$ is proper, the other case being immediate.
For an ultrafilter $\omega$ finer than $l$ and $A\in\Mat mn{\C[F]}$, $0\le s_i(A)\le s_i(I_n)=n$, so $s=\lim_\omega s_i$
exists and is a Sylvester matrix rank. Next, $s(A)=s(B)$ when $qA=qB$. Since $s(A)\le s(A-B)+s(B)$
and $s(D)=0$ when $s$ vanishes on all entries of $D$, it suffices that $s(x)=0$ for $q(x)=0$. As
$s(x-y)=0$ is a ring congruence ($xz-yw=(x-y)z+y(z-w)$), this follows from $s(g-1)=0$ for
$g\in\ker q$, which (Y) gives by its second test: then $q(g)=q(g')$ makes $g=(gg'^{-1})g'$
congruent to $g'$, so each $x$ is congruent to the image of $q(x)$ under the linear extension of a
fixed set-theoretic section of $q$. In (X) call $a$ good if $p(g)s_a=s_a\iff q(g)=1$ for $g\in\Sigma^{-1}\Sigma$,
$\Sigma$ the support of $x$. At a good $a$, elements of $\Sigma$ move $(a,1)$ to the same point
exactly when they have the same image, so column $a$ of $\beta(x)$ carries the coefficients of
$q(x)=0$; thus $s_i(x)$ is at most the proportion of other representatives, eventually below any
$\epsilon$. In (M) the test on $\Sigma^{-1}\Sigma$ gives $p_i(x)=0$ eventually. Lifting through
$q$ defines a Sylvester matrix rank $\bar s$ on $\C[G]$ with $\bar s(qA)=s(A)$.

Finally $\vnr G(qA)=\sum_{j<m}\nrm{\Pi v_j}^2$, $\Pi$ the projection onto $\cl{\ran\conv{qA}}$, is at
most $s(A)$. Given $\epsilon>0$ choose one column $x_j\in\C[F]^n$ for each row with
$\phi(v_j,u_q(Ax_j))>\nrm{\Pi v_j}^2-\epsilon/(m+1)$. In (M), the test on quotients of support elements
gives $\ip{u_{p_i}(x)}{u_{p_i}(y)}=\ip{u_q(x)}{u_q(y)}$ eventually, and for the unit column $e_j$
the vectors $u_{p_i}(e_j)$ and $u_q(e_j)=v_j$ are the corresponding identity basis vectors of their
spaces; as $u_{p_i}(Ax_j)=\conv{p_iA}u_{p_i}(x_j)$, eventually
$s_i(A)>\vnr G(qA)-\epsilon$. In (X) and (Y) let $B$ have columns $x_j$; then
$\Phi_q(AB)>\vnr G(qA)-\epsilon$ and $s(AB)\le s(A)$, so it suffices that $\Phi_q(C)\le s(C)$. In
(X), if $a$ is good for $\Sigma^{-1}\Sigma$ with $\Sigma\ni1$ containing the supports of $C$, the
column $\conv{X(C)}\delta_{(j,a),1}$ has the coordinates of $u_q(C_{\cdot j})$, identified
isometrically on the finite support,
and at $((j,a),1)$ the coefficient of $q(C_{jj})$ at $1$. So
$\phi(\delta_{(j,a),1},\conv{X(C)}\delta_{(j,a),1})=\phi(v_j,u_q(C_{\cdot j}))$; summing these lower
bounds of the projection terms over $j$ and a set $P$ of good $a$, the other terms being
nonnegative, $\card P\,\Phi_q(C)\le\vnr H(X(C))$, and $\card P\ge(1-\epsilon)n_i$ eventually, which
suffices when $\Phi_q(C)>0$. In (Y),
$\ip{\pi(g)\xi}{\pi(h)\xi}=\ip\xi{\pi(g^{-1}h)\xi}\to\ind{q(g)=q(h)}$ by the first test, so
$\phi(\xi e_j,\pi(C)\xi e_j)\to\phi(v_j,u_q(C_{\cdot j}))$, each term bounding the $j$th term of
$s_i(C)$ from below.

For arbitrary $q$ apply this to the corestriction $\bar q\colon F\to q(F)$; the tests are
unchanged and $\vnr{q(F)}(\bar qA)=\vnr G(qA)$ by \cref{lem:facts}\ref{facts:injective}. Thus for
every ultrafilter $\omega$ finer than $l$ some Sylvester matrix rank $\bar s\ge\vnr{q(F)}$ on
$\C[q(F)]$ satisfies $b_i(A)\to\bar s(\bar qA)$ along $\omega$ for all matrices $A$ over $\C[F]$,
where $b_i$ denotes the model ranks.

\paragraph{Maximality on the image.} If $\vnr{q(F)}$ is maximal, each $\bar s$ equals it, so
$b_i(A)\to\vnr G(qA)$ along every ultrafilter finer than $l$, hence along $l$ (otherwise an
ultrafilter finer than $l$ contains the complement of a neighbourhood of the limit). By the
paragraph `Preimages of $\Lp$' of the proof of the first two assertions of \cref{thm:C}(1), $\Pre\C$ holds on $\Lp$; it passes
along maps with LI kernel, so in \cref{thm:C}(1) to $H$ and to $q(F)\le H$, and in (2), (3) from $G$ to
$q(F)\le G$; thus $\vnr{q(F)}$ is maximal.

For the relative equivalences let $H\in\clB$, $f\colon G\to H$ and $\iota$ the inclusion of
$F_0=q^{-1}(\ker f)$. The restricted family has $b_i(D)$ equal to the original $b_i(\iota D)$, so
convergence restricts. Conversely, for $\omega$ finer than $l$ and $g=f|_{q(F)}$, $q$ maps $F_0$
onto $\ker g$, so with $q_0\colon F_0\to\ker g$ the restriction of $q$ and $j$ the inclusion of
$\ker g$ in $q(F)$, each matrix over $\C[\ker g]$ is $q_0D$ with $D$ over $\C[F_0]$ lifted
entrywise, and $\bar s(jq_0D)=\bar s(\bar q\iota D)=\lim_\omega b_i(\iota D)=\vnr G(q\iota D)=\vnr{\ker g}(q_0D)$ by
\cref{lem:facts}\ref{facts:injective}. As $\ker g$ is $g$-relative ($r^{-1}(\ker g)=L$ when $gr=1$)
and $H$ transfers (\cref{prop:relative-induction}(a)), $\ker g$ is a transfer subgroup of $q(F)$, so
$\bar s=\vnr{q(F)}$ and convergence follows as above.
\end{proof}

The same arguments on other targets give two corollaries; in them $F$, $I$ and the $Q_i$ lie in
arbitrary universes.

\begin{corollary}\label{cor:relative-comparison}
Let $G$ be a group and $k\subseteq\C$ a subfield.
\begin{enumerate}[label=(\arabic*)]
\item If $f\colon G\to H$ with $H\in\clB$, then $\tauk k$ is relatively maximal over $\ker f$.
\item If $K\lhd G$ and $G/K\in\clB$, then $\tauk k$ is relatively maximal over $K$.
\item Let $f\colon G\to H$ with $H\in\clB$, and let $q\colon F\to G$, $p_i\colon F\to Q_i$
($i\in I$) and a filter $l$ on $I$ satisfy: for every $x\in F$, eventually along $l$,
$p_i(x)=1\iff q(x)=1$. With $\iota$ the inclusion of $q^{-1}(\ker f)$, $(p_i)$ converges in rank to
$q$ along $l$ if and only if $(p_i\iota)$ converges in rank to $q\iota$ along $l$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) $\ker f$ is $(f,k)$-relative, as $r^{-1}(\ker f)=L$ when $fr=1$ and $\tauk k$ is trivially
relatively maximal over $L$; apply
\cref{prop:relative-induction}(a). (2) is (1) for $G\to G/K$. (3) is the relative argument of the
proof of \cref{thm:C} for model (M), with the transfer subgroup $\ker(f|_{q(F)})$.
\end{proof}

\begin{corollary}\label{cor:common-target}
Let $q\colon F\to G$ be a homomorphism and $l$ a filter on a set $I$; the $Q_i$, commuting actions
and tracial representations below lie in one universe.
\begin{enumerate}[label=(\arabic*)]
\item If $\vnr{q(F)}$ is maximal on $\C[q(F)]$, then every family $p_i\colon F\to Q_i$ with
$p_i(x)=1\iff q(x)=1$ eventually along $l$ for each $x\in F$ converges in rank to $q$ along $l$, and
every family of commuting actions satisfying test~(X), or of tracial representations satisfying
test~(Y), for $q$ along $l$ converges to $q$ along $l$.
\item If $f\colon G\to H$ with $H\in\clQ$ and $\ker f\in\clC$, then $\vnr K$ is maximal on $\C[K]$
for every $K\le G$; in particular the conclusions of (1) hold.
\item If $f\colon G\to H$ with $H\in\clQ$ and $\De1{\ker f}$, then for $(p_i)$ as in (1) and
$\iota$ the inclusion of $q^{-1}(\ker f)$, $(p_i)$ converges in rank to $q$ along $l$ if and only if
$(p_i\iota)$ converges in rank to $q\iota$ along $l$. Likewise,
commuting actions satisfying test~(X), or tracial representations satisfying test~(Y), for $q$ along $l$
converge to $q$ along $l$ if and only if their restrictions along $\iota$ converge to $q\iota$ along $l$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) is the paragraph `Maximality on the image' of the proof of \cref{thm:C}. (2) For $g=f|_K$,
$\ker g\le\ker f$ lies in $\clC$, so satisfies $\De1{\ker g}$ and has maximal $\vnr{\ker g}$ by \cref{thm:E}(3), and is
integrally $g$-relative, hence a transfer subgroup of $K$ by \cref{prop:relative-induction}(b); a
rank dominating $\vnr K$ thus agrees with $\vnr{\ker g}$ on $\C[\ker g]$ and equals $\vnr K$. (3) is the proof of
\cref{cor:relative-comparison}(3) with \cref{prop:relative-induction}(b) for $f|_{q(F)}$, whose
kernel $\ker f\cap q(F)$ satisfies $\De1{\ker f\cap q(F)}$ by \cref{lem:facts}\ref{facts:injective}; for tests (X) and (Y) the relative argument of the
proof of \cref{thm:C} applies with \cref{prop:relative-induction}(b) for $f|_{q(F)}$ in place of (a).
\end{proof}

\section{Products of trees and the Higman group}\label{sec:groups}


\begin{definition}\label{def:examples}
The \emph{Higman group} $\Hig$ is the group with generators $a_0,a_1,a_2,a_3$ and relators
$a_i^{-1}a_{i+1}a_ia_{i+1}^{-2}$ for $i\in\Z/4$, in the smallest universe. For a field $k$,
$\PGL_2(k)=\GL_2(k)/Z(\GL_2(k))$.
\end{definition}

\begin{proof}[Proof of \cref{thm:E}(5) and (6)]
For a group $Q$ let $E(Q)$ say that every homomorphism $\varphi\colon G\to Q$ with $\ker\varphi\in\clQ$
has $G\in\clQ$. If $H\le Q$ satisfies $E(H)$ and $\ker\varphi\in\clQ$, then $\varphi^{-1}(H)\in\clQ$, as
$\varphi^{-1}(H)\to H$ has kernel $\ker\varphi$. $E$ holds for trivial groups, where $\ker\varphi\cong
G$, and composition shows that it passes to isomorphic groups and to subgroups. If $Q$ is the directed
union of subgroups $H$ with $E(H)$, the groups $\varphi^{-1}(H)$ lie in $\clQ$ and form a directed cover
of $G$. If $Q$ has a tree action with stabilisers $Q_x$ satisfying $E$, then $G$ acts on the same tree
through $\varphi$ with stabilisers $\varphi^{-1}(Q_x)\in\clQ$. If $N\lhd Q$ satisfies $E(N)$ and $Q/N$
is LI, then $M=\varphi^{-1}(N)$ is a normal subgroup in $\clQ$ and $G/M$ embeds in $Q/N$, so it is LI.
Hence $E$ holds on $\clQ$, and $G\to G/K$ gives (5). For (6) induct on $n$. For $n=0$ the joint
stabiliser is $G$, which is LI and an extension of the trivial group. For $n+1$ trees use tree closure
for $T_0$: restricted to $\Stab Gx$, the actions $T_1,\dots,T_n$ have joint stabilisers embedding in
those of $T_0,\dots,T_n$, hence LI, and induction applies.
\end{proof}

\begin{corollary}\label{cor:projective}
Let $n,n'\in\N$, let $k_0,\dots,k_{n-1}$ and $k'_0,\dots,k'_{n'-1}$ be fields of positive
characteristic, and let $H$ be a torsion-free subgroup of
$\prod_{i<n}\GL_2(k_i)\times\prod_{j<n'}\PGL_2(k'_j)$. Then $H\in\clQ$.
\end{corollary}

\begin{proof}\leavevmode
\paragraph{Finite joint stabilisers.} Let $k$ be a field of positive characteristic $p$ and
$L\le\PGL_2(k)$ finitely generated. Then $L$ has finitely many tree actions whose joint vertex
stabilisers are finite. Let $s\subseteq k$ be the finite set of entries of chosen lifts in $\GL_2(k)$
of the elements of a finite generating set of $L$ and of the inverses of these lifts, and let
$S=\mathbb F_p[s]$, the subring of $k$ generated by $s$. Products of the chosen lifts and their
inverses give lifts $f(a)\in\GL_2(k)$ of all $a\in L$ such that $f(a)^{\pm1}$ have entries in $S$.

First, $S$ has valuations $v_1,\dots,v_N$ with values in $\{0\}\cup e^{\Z}$ such that
$\{z\in S:v_i(z)\le b_i\ \forall i\}$ is finite for all $b_i$. By Noether normalisation $S$ contains a
polynomial ring $P=\mathbb F_p[X_1,\dots,X_\ell]$ over which it is a finite module. Set $v(0)=0$ and
$v(x)=e^{\deg x}$ for nonzero $x\in P$, $\deg$ the total degree, and extend $v$ to $K=\Frac P$ by
division; $\{x\in P:v(x)\le b\}$ is finite for every $b$, also for $\ell=0$, where $P=\mathbb F_p$ and
$v$ is trivial on $P\setminus\{0\}$. Let $\Omega$ be the normal closure of $\Frac S$ over $K$,
$r=[\Omega:K]$, and $u$ an extension of $v$ to $\Omega$. For $x\in\Omega$ some power $u(x)^n$ with
$1\le n\le r$ is a value of $u$ on $K$, by comparing the values of the terms of the minimal
polynomial of $x$ over $K$; as $n$ divides $r!$, $u(x)^{r!}=u(y)$ for some $y\in K$, and $w(x)=v(y)$
defines a valuation $w$ of $\Omega$ with values in $\{0\}\cup e^{\Z}$ and $w=v^{r!}$ on $K$. Take the
valuations $w\circ\sigma$ of $S\subseteq\Omega$, $\sigma\in\mathrm{Aut}(\Omega/K)$. Let $z\in S$ satisfy
$w(\sigma(z))\le b$ for all $\sigma$, where we may take $b\ge1$. As $z$ is integral over $P$ and $P$ is
integrally closed, the minimal polynomial of $z$ over $K$ is monic in $P[X]$ of degree at most $r$; it
splits over $\Omega$, and each of its roots is some $\sigma(z)$, as $\Omega$ is normal over $K$. So each
coefficient $c$ satisfies $v(c)^{r!}=w(c)\le b^r$; the coefficients lie in a finite subset of $P$, and
only finitely many $z$ occur.

Second, for a valuation $v$ of a commutative ring $R$ and $A,B\in\GL_2(R)$ let $\mu_{ij}(A,B)=\det(A_{\cdot i},B_{\cdot
j})$, $e^{m(A,B)}=\max_{i,j}v(\mu_{ij}(A,B))$ and $D(A,B)=2m(A,B)-m(A,A)-m(B,B)$. The Plücker identity
$\mu_{ij}(A,B)\mu_{kl}(C,C')=\mu_{ik}(A,C)\mu_{jl}(B,C')-\mu_{il}(A,C')\mu_{jk}(B,C)$ gives
$D(A,B)+D(C,C')\le\max(D(A,C)+D(B,C'),D(A,C')+D(B,C))$, and $\mu(XA,XB)=\det X\cdot\mu(A,B)$ gives
$e^{D(A,B)}=\max_{i,j}v((A^{-1}B)_{ij})\max_{k,l}v((B^{-1}A)_{kl})$, the largest value of a product
$(A^{-1}B)_{ij}(B^{-1}A)_{kl}$. Scalars cancel in them, so $d(a,b)=D(f(a),f(b))$ is a symmetric
left-invariant integer function on $L$ with zero diagonal and the same four-point inequality.

Third, the vertices of a tree are the $h\colon L\to\Z$ of constant parity with
$2d(x,y)\le h(x)+h(y)$ for all $x,y$ such that each $x$ has a \emph{tight partner}, a $y$ with
$2d(x,y)=h(x)+h(y)$; $h,h'$ are adjacent if $\abs{h(x)-h'(x)}=1$ for all $x$, and
$(gh)(x)=h(g^{-1}x)$. Then $h\ge0$, and $2d(\cdot,1)$ is the only vertex with $h(1)=0$. Let $h(1)>0$
and $A=\{x:2d(x,1)=h(x)+h(1)\}$, so that $1\notin A$. If $x,y\notin A$, then
$2d(x,y)+2\le h(x)+h(y)$: apply the four-point inequality to $x,y,1,a$ for a tight partner $a$ of $1$,
and use $2d(x,1)\le h(x)+h(1)-2$, $2d(y,1)\le h(y)+h(1)-2$, which hold by parity. Let $h'=h+1$ on $A$
and $h'=h-1$ off $A$. By this estimate $h'$ satisfies all the inequalities; a point of $A$ has the
tight partner $1$ for $h'$, and a tight partner for $h$ of a point outside $A$ lies in $A$, again by
the estimate, and remains a tight partner for $h'$. So $h'$ is a vertex adjacent to $h$ with
$h'(1)=h(1)-1$. It is the only such neighbour: if $h''$ is adjacent to $h$ with $h''(1)<h(1)$, the
inequality with $1$ forces $h''=h+1$ on $A$, and for $x\notin A$ a tight partner $y$ of $x$ for $h''$
forces $h''(x)=h(x)-1$, through $h''(y)=h(y)+1$ if $y\in A$ and through the estimate if $y\notin A$.
Unique descent gives a tree, parity of $h(1)$ excludes inversions, and $gh=h$ gives
$d(g,1)\le h(1)$. For one tree per $v_i$, a subgroup $J$ fixing a vertex in each has the products
$f(g)_{ir}(f(g)^{-1})_{tj}$, $g\in J$, bounded under all $v_i$, hence finitely many; they determine the
conjugation by $f(g)$, hence $g$.

\paragraph{The product.} As $H$ is the directed union of its finitely generated subgroups, it
suffices to prove $L\in\clQ$ for finitely generated $L\le H$. For each of the $n+n'$ factors let
$q_a$ be the coordinate map of $L$, followed for the factors $\GL_2(k_i)$ by the quotient by the
centre, so that $q_a$ takes values in $\PGL_2(k_i)$ or $\PGL_2(k'_j)$. If $q_a(g)=1$ for all $a$, then every coordinate of $g$
is central or trivial, so $g$ is central in $L$. Each $q_a(L)$ is finitely generated; let $L$ act
through $q_a$ on the trees that the paragraph `Finite joint stabilisers' gives for $q_a(L)$. A subgroup
of $L$ fixing a vertex of each of these finitely many trees has finite image under every $q_a$, so by
\cref{thm:E}(6) it remains to show that a torsion-free group $M$ with a homomorphism $q$ to a finite
group whose kernel is central is LI. We may take $q\colon M\to F$ surjective. Choose a section $\theta$
of $q$ and put $c_a(g)=\theta(a)\,g\,\theta(a\,q(g))^{-1}\in\ker q$ for $a\in F$. Then
$c_a(gh)=c_a(g)\,c_{a q(g)}(h)$, and since $a\mapsto a\,q(g)$ permutes $F$ and the $c_a$ are
central, $t(g)=\prod_{a\in F}c_a(g)$ is a homomorphism from $M$ to its centre, with
$t(g)=g^{\card F}$ for $g\in\ker q$. If $t(g)=1$, then $g^{\card F}\in\ker q$ and
$g^{\card F^2}=t(g^{\card F})=t(g)^{\card F}=1$, so $g=1$. Thus $M$ embeds in a torsion-free abelian group, whose
nontrivial finitely generated subgroups are infinite and map onto $\Z$; hence $M$ is LI.
\end{proof}

For a global field $K$ of positive characteristic, Fisher, Larsen, Spatzier and Stover state that a
finitely generated group with a faithful representation into $\PGL_2(K)$ has a discrete and faithful
representation into the automorphism group of a product of finite-valence trees
\cite[Theorem~3, p.~2]{fl}, and Guentner, Tessera and Yu state that finitely generated fields are
strongly discretely embeddable \cite[Remark~5.1.3 and Proposition~5.1.7]{gt}.

\begin{corollary}\label{cor:higman}
The group $\Hig$ lies in the class $\clT$ formed in the smallest universe, and $\De1{\Hig}$ holds.
\end{corollary}

\begin{proof}
Let $B=\langle x,y\mid x^{-1}yx=y^2\rangle$ with $p\colon B\to\Z$, $p(x)=1$, $p(y)=0$; $y\colon t\mapsto
t+1$, $x\colon t\mapsto t/2$ on $\Q$ show that $y$ has infinite order. As $y=(xyx^{-1})^2$, induction on
words makes $\ker p$ the increasing union of the cyclic groups $\langle x^myx^{-m}\rangle$; $B$ acts on
a line through $p$ with stabilisers $\ker p$, and elements of finite order fix vertices of tree actions,
so $B$ is a torsion-free member of $\clT$. For injective $\varphi_0,\varphi_1\colon C\to P$ let
$\Gamma$ be the amalgam of two copies $P_0,P_1$ of $P$ along them. Its Bass--Serre graph has the left
cosets $xP_0$ and $xP_1$ as vertices and, for each left coset $xC$, an edge joining $xP_0$ and $xP_1$.
It is connected: for $g\in P_0$ the vertices $yP_0$ and $ygP_0$ coincide, and for $g\in P_1$ they are
joined through $yP_1=ygP_1$ by the edges $yC$ and $ygC$, so by induction on words $P_0$ is joined to
every $xP_0$, and $xP_1$ is adjacent to $xP_0$. Let $\Free$ be the free group on the
letters $\ell_{yC}$, $yC\in\Gamma/C$, with $\Gamma$ acting by $x\cdot\ell_{yC}=\ell_{xyC}$. The maps
$x\mapsto(1,x)$ on $P_0$ and $x\mapsto(\ell_C\ell_{xC}^{-1},x)$ on $P_1$ into $\Free\rtimes\Gamma$
agree on $C$ and define $\theta\colon\Gamma\to\Free\rtimes\Gamma$ with second component the identity.
With $w(x)$ the first component of $\theta(x)$, the function $xP_0\mapsto w(x)$,
$xP_1\mapsto w(x)\ell_{xC}$ is well defined and changes across the edge $xC$ by right multiplication
with $\ell_{xC}$, so the
exponent sum of a fixed letter changes across its edge and across no other; every edge is a bridge and
the graph is a tree, with vertex stabilisers conjugate to $P_0$ and $P_1$. As elements of finite order
fix vertices, $\clT$ and torsion-freeness pass to the amalgam. Amalgamating two copies of $B$ along
$y=x$ gives $A=\langle a,b,c\mid
a^{-1}ba=b^2,\ b^{-1}cb=c^2\rangle$. Exponent maps and the infinite order of $y$ keep $a^m,c^m$,
$m\ne0$, outside the amalgamated subgroups, so by normal forms $\langle a\rangle*\langle c\rangle\to A$
is injective. Let $Y$ be the amalgam of two copies of $A$ along $\langle a\rangle*\langle c\rangle$,
with $a$, $c$ interchanged in the second copy; put $a_0=a$, $a_1=b$ in the first and $a_2=a$, $a_3=b$ in
the second. The maps between $\Hig$ and $Y$ defined on generators are mutually inverse, so $\Hig\cong Y$
is a torsion-free member of $\clT$, and \cref{thm:B}(1) with $d=1$ and $k=\C$ gives $\De1{\Hig}$.
\end{proof}

Fisher, Gardam and Sánchez-Peralta state that $K[\Hig]$ embeds in a division ring for every field $K$
\cite[Theorem~1.6]{fg}; \cref{cor:higman} concerns the von Neumann rank and the class $\clT$.

\begin{corollary}\label{cor:Q-ranks}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For a homomorphism $f\colon G\to H$ to a group $H\in\clQ$ in the universe of $G$, $\De1G$ holds if
and only if $\De1{\ker f}$ holds.
\item Every $G\in\clQ$ satisfies $\De1G$, maximality of $\tauk k$ on $k[G]$ and $\CV kG$ for every subfield
$k\subseteq\C$, and both identities \eqref{eq:T} for every $\pi\colon G\to\GL_d(\C)$, $d\in\N$.
\item The conclusions of (b) hold for every group $G$ with tree actions $T_0,\dots,T_{n-1}$, $n\in\N$, such
that $\bigcap_{i<n}\Stab G{x_i}$ is LI for all vertices $x_i$ of $T_i$, for every group $H$ of
\cref{cor:projective}, and for $\Hig$, which lies in $\clQ$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) follows from \cref{lem:facts}\ref{facts:injective} and from \cref{thm:E}(4) with $K=\ker f$, as
$G/\ker f\cong f(G)\in\clQ$. (b) follows from \cref{thm:E}(4) with $K=1$, as every Sylvester matrix rank on
$k[1]=k$ is the rank over the field $k$, from \cref{thm:E}(1), and from \cref{thm:D} with $K=1$. (c) The
first two groups lie in $\clQ$ by \cref{thm:E}(6) and \cref{cor:projective}, and $\Hig$ is torsion-free by
\cref{cor:higman} and \cref{thm:E}(1) and therefore lies in $\clQ$ by \cref{thm:preimages}(e).
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Do the two equivalences in \cref{thm:C}(2) and (3), between convergence for all matrices and
convergence after restriction to $q^{-1}(\ker f)$, hold for every homomorphism $f\colon G\to H$
with $H\in\Lp$ in place of $H\in\clB$? The same question arises for homomorphisms
$p_i\colon F\to Q_i$ with $p_i(x)=1\iff q(x)=1$ eventually along $l$ for every $x\in F$, with
convergence in rank (\cref{def:marked}) in place of convergence; for $H\in\clB$ this equivalence is
\cref{cor:relative-comparison}(3).
\item For which groups $G$ and representations $\pi\colon G\to\GL_d(\C)$ does the matrix identity
$\vnr G(\tw A\pi)=d\,\vnr G(A)$ of \eqref{eq:T} hold for all complex group-ring matrices $A$? (Compare \cite[Question~0.1, p.~1]{lu} and \cite[Conjecture~2, p.~1]{bj}.)
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:A,thm:B,thm:C,thm:D,thm:E} and for
\cref{thm:preimages,cor:projective,cor:higman} they are declarations of batch \texttt{B0194} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake project
\texttt{papers/P0072/lean} of \cite{li2026math}; for the numbered statements whose rows name a file
of that Lake project they are also declarations of that project; for all other numbered statements
they are declarations of batch \texttt{B0194}. A path such as \texttt{B0194/Statements/Main.lean}
denotes the file \path{batches/B0194/B0194/Statements/Main.lean} of \cite{clarelab2026math} at
commit \href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of
the tag \texttt{B0194}, and the names in it are relative to the namespace \texttt{B0194}. A path
such as \texttt{P0072/Theorems.lean} denotes the file \path{papers/P0072/lean/P0072/Theorems.lean}
of \cite{li2026math}, and the names in it are relative to the namespace \texttt{P0072}. The Lake
project \texttt{papers/P0072/lean} requires Mathlib and batch \texttt{B0194}; Mathlib is the only
dependency of batch \texttt{B0194}.

\input{leanmap}

\end{document}